%% file: main.tex
\documentclass[11pt,a4paper]{article}
\input{preamble.tex}
\begin{document}
\input{00-front.tex}
\input{01-section.tex}
\input{02-section.tex}
\input{03-section.tex}
\input{04-section.tex}
\input{05-section.tex}
\input{06-section.tex}
\input{07-section.tex}
\input{08-section.tex}
\input{09-section.tex}
\input{10-section.tex}
\input{11-section.tex}

\input{references.tex}
\end{document}

%% file: preamble.tex
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=26mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,longtable,array}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\usepackage{graphicx}
\allowdisplaybreaks[2]
\usepackage{fancyhdr}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{leftmargin=2em,itemsep=0.25em,topsep=0.4em,parsep=0pt}
\hypersetup{pdfauthor={Chunqing Liu, Chuyu Liu},pdftitle={Intrinsic Supports and Persistent Arithmetic Cycle Obstructions in Integral Composition Tensor Networks},pdfkeywords={Arithmetic tensor geometry, composition tensor networks, integral genus, holonomy, intrinsic support, reduced norm}}
\newtheoremstyle{paper}{0.65em}{0.55em}{\normalfont}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{paper}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}

\title{Intrinsic Supports and Persistent Arithmetic Cycle Obstructions in Integral Composition Tensor Networks}
\author{Chunqing Liu\qquad Chuyu Liu}
\date{}

%% file: 00-front.tex
\maketitle
\begin{abstract}
We classify rational composition networks on finite tripartite triangle complexes and construct their integral descent diagrams with arbitrary cross-edge lattice gluing. The intrinsic support is obtained by splitting disconnected links and merging equal links; the original first homology can change without changing the integer tensor. Integral idempotents give a necessary and sufficient condition for coherent rectangular amplification. After projecting the actual simultaneous stabilizer through the adjoint radicals, one finite configuration of locally free class sets, reduced norms and scalar characters determines every legal intrinsically marked observation and every joint fibre. A finite comparison construction accounts for new rank symmetries and additional noncentral frames. The character quotient is the universal stable quotient of the whole marked amplification system: a single sufficiently divisible uniform repetition has precisely this quotient as its image. For flag networks a common residue congruence gives a closed formula, with vertex coordinates multiplied by the amplification and holonomy unchanged. Every finite abelian group occurs as permanent arithmetic holonomy, with either finite or torsion-free first homology and no vertex symmetries. An annulus exhibits both a non-equivariant splitting and loss of joint recovery upon forgetting labels. Exact certificates accompany the intrinsic, arithmetic and symmetry examples. The classical inputs and the distinct contribution of the network construction are identified explicitly.
\end{abstract}

%% file: 01-section.tex
\section{Introduction and statements of the results}
\label{sec:introduction}

An integral tensor contains more than its rational multilinear law.
Even when all finite local comparisons exist, their rational realizations
need not fit into one integral comparison. Matrix amplification can remove
some of this discrepancy. For a network of multiplication tensors there
is a further issue: the drawing used to specify the network may contain
vertices and cycles which the tensor itself does not remember.
We determine the structure on which the arithmetic descent problem must
be based, and then separate the information lost under amplification
from a topological arithmetic quotient that amplification preserves.

Let $\Delta$ be a finite simplicial complex with vertices in three
ordered colours $I,J,K$, and triangles in $I\times J\times K$.
Let $A$ be a finite-dimensional separable unital $\mathbb Q$-algebra.
Give each vertex a positive integer $n_v$ and put
\begin{equation}\label{p10-display-1-1}
 V_{ab}=\bigoplus_{uv\in E_{ab}(\Delta)}
                 \operatorname{Mat}_{n_u,n_v}(A).
\end{equation}
The rational tensor and its integral models are
\begin{equation}\label{eq:intro-tensor}
 T_\Delta(x,y)_{ik}=\sum_{j:\,ijk\in\Delta}x_{ij}y_{jk},
 \qquad L_{12}\times L_{23}\longrightarrow L_{13},
 \qquad T_\Delta(L_{12},L_{23})\subseteq L_{13}.
\end{equation}
Every $L_{ab}$ is a full $\mathbb Z$-lattice in $V_{ab}$.
In particular, a site lattice may impose congruences between different
edges, components or simple coefficient factors. We impose no
projectivity assumption on an edge lattice, and do not replace a
site lattice by the sum of its intersections with the edge spaces.
Tensor isomorphisms preserve the ordered sites.

The genus of a model consists of its integral isomorphism classes
within the prescribed rational and finite local isomorphism types.
It matters which markings those comparisons preserve. An intrinsic
vertex marking fixes the simple factors in the semisimple quotients of
the three adjoint algebras, and fixes their centres. A frame is stronger:
it chooses actual idempotents acting on the sites. Unmarked comparisons
may permute intrinsic vertices and coefficient factors. These three
problems agree for neither rational isomorphisms nor integral descent.

\subsection{The intrinsic support}

Write $A=\prod_\alpha\operatorname{Mat}_{a_\alpha}(D_\alpha)$ with
division algebras $D_\alpha$. Expand the network into one support copy
per factor, with vertex weight $a_\alpha n_v$ over $D_\alpha$.
Delete unused edges, recording their three null dimensions.
Split each remaining vertex along the connected components of its
link. Finally merge same-colour vertices with identical links, adding
their weights. The resulting division-labelled weighted complex is
denoted $\Delta^r$.

\begin{theorem}[Intrinsic support and scalar quotient]\label{thm:intro-intrinsic}
The reduced weighted complex, its division labels up to algebra
isomorphism, and the three null dimensions completely classify
\eqref{eq:intro-tensor} over $\mathbb Q$. The same statement holds
over every completion with the corresponding local division factors.
After taking the concise quotient, the reduced vertices are the
primitive central factors of the semisimple quotients of its three
intrinsic adjoint algebras.
The full adjoints, including their radicals, are endomorphism algebras
of explicit link representations.

For a connected reduced component with centre $F$, let $G^\#$ fix
the reduced vertices and $F$, and let $U$ be the subgroup generated
by the three adjoint unit groups. Then
\begin{equation}\label{p10-display-1-2}
                    G^\#/U\simeq
 H^1(\Delta^r,F^\times)
       =\operatorname{Hom}(H_1(\Delta^r,\mathbb Z),F^\times).
\end{equation}
For each simple coefficient factor, let $\Delta_0$ be its support
after deleting unused edges, before splitting or merging, and let
$\Delta_0^r$ be its reduction. There is an exact sequence
\begin{equation}\label{p10-display-1-3}
 0\longrightarrow H^1(B_{\Delta_0},M)
 \longrightarrow H^1(\Delta_0,M)
 \longrightarrow H^1(\Delta_0^r,M)\longrightarrow0
\end{equation}
for every abelian coefficient group $M$, naturally in coefficients
and under coloured support isomorphisms. The graph $B_{\Delta_0}$ records
the original vertices, the connected components after link splitting,
and the split vertex copies joining them. Equivalently, take the
disjoint union of the expanded pure supports throughout this sequence.
\end{theorem}

The proof is in Section~\ref{int-section}. There is a particularly
small obstruction to recovering the original drawing: a disk made of
five triangles and the same disk with two same-colour boundary vertices
identified give isomorphic integer tensors of site dimensions
$(4,3,4)$. Their first homology groups are $0$ and $\mathbb Z$.
Thus original vertex counts or original first homology cannot be
declared intrinsic without a reconstruction hypothesis. Radical
adjoints present a separate issue: even a reduced support may have
nontrivial shears moving the particular vertex projections.

\subsection{Arithmetic configurations and legal observations}

An amplification repeats a vertex $m_v$ times and contracts the
middle copy index. For glued site lattices this prescription needs an
integral definition. We require the synchronized copy matrix units,
in both directions, to preserve the incident lattices and require the
first-copy corners to recover the original model. These requirements
specify the usual rectangular amplification on one triangle.

Let $S_c$ be the rational adjoint at colour $c$, let
$J_c=\operatorname{rad}S_c$, let $E_c$ be the order preserving the
two actual incident site lattices, and put
$R_c=\operatorname{im}(E_c\to S_c/J_c)$.
Central characteristic idempotents belonging to $R_c$ form a Boolean
algebra of subsets of the intrinsic vertices. Its atoms are called
the integral blocks. They can join vertices that belong to different
components of the rational support.

\begin{theorem}[Coherent arithmetic configuration]\label{thm:intro-config}
A positive profile on the intrinsic reduced vertices gives a well-defined coherent amplification on
intrinsically marked classes if and only if it is constant on every
integral block. In a specified frame the actual threshold projectors
must belong to $E_c$. Integral lifts of the same central block system
give isomorphic amplified models. All legal profiles compose by
componentwise multiplication.

For a fixed genus there are finite locally free class sets $X_C$,
finite abelian reduced-norm groups $B_C$, surjections
$\nu_C:X_C\to B_C$, a finite abelian character class group $H$,
and one finite effective action $\Omega$ such that the marked genus is
\begin{equation}\label{p10-display-1-4}
 \bigl(H\times\prod_C X_C\bigr)/\Omega.
\end{equation}
For each legal profile $m$, replace $X_C$ by $B_C$ when $m_C>1$.
The amplified genus is the corresponding orbit set; its observation
map keeps $H$, keeps $X_C$ when $m_C=1$, and sends
$x_C$ to $m_C\nu_C(x_C)$ otherwise. The translation contributed by
the common stabilizer on that norm coordinate is multiplied by the
same $m_C$. All joint fibres are the intersections of these orbit
relations, modulo the original common action.
\end{theorem}

The topology factor used in coordinates can be coupled to the vertex
factors by $\Omega$. The canonical quotient which is permanently
retained is
\begin{equation}\label{eq:intro-holonomy}
 \mathcal H(T)=
 \frac{\prod_Q\operatorname{Hom}(H_1(Q,\mathbb Z),
                         \mathbb A_{F_Q,f}^{\times})}
 {\prod_Q\operatorname{Hom}(H_1(Q,\mathbb Z),F_Q^\times)
                     \operatorname{hol}(\mathcal K_T)}.
\end{equation}
Here $Q$ runs over the connected reduced components and
$\mathcal K_T$ is the actual simultaneous adelic stabilizer.
The denominator uses its character image, rather than independent
edge or vertex stabilizers. The scalar character is intrinsic after
passing to the quotient by adjoint units. A spanning forest merely
chooses coordinates for it.
In particular, this quotient is taken after forming the actual character
group on the reduced support and then projecting the simultaneous
stabilizer. It is not obtained by first taking independent coefficient
quotients and then taking characters; these operations need not commute
(see the torsion example in Section~\ref{flag-section}).

\begin{theorem}[Universal stable quotient]\label{thm:intro-stable}
Let $q\ge2$ be divisible by the exponents of every $B_C$ in the
configuration. Uniform repetition by $q$ has image canonically
identified with $\mathcal H(T)$. Every subsequent legal marked
amplification is injective on this image. For two members of the
original marked genus the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item their images in $\mathcal H(T)$ agree;
\item one common legal amplification identifies them;
\item uniform repetition by this single $q$ identifies them.
\end{enumerate}
Moreover the directed colimit, over divisibility of legal profiles,
of the complete marked amplified genera is canonically
$\mathcal H(T)$. In particular it has the universal property of the
stable quotient of the entire amplification system.
\end{theorem}

Indeed repetition by $q$ sends every vertex coordinate to zero and
every stabilizer norm translation to zero. The remaining orbit
relation is exactly the character translation image of the common
stabilizer. This also applies starting from any amplified genus.
The construction therefore characterizes the group without choosing
a spanning tree or a simultaneous product decomposition of the genus.
The reference model supplies its zero. Replacing that reference
translates the class map; without a chosen reference the stable
classes form a torsor under the same group.

The norm maps in this theorem retain the rank-one class sets wherever
strong approximation does not justify their removal. The exceptional
simple factors are totally definite quaternion division algebras at
rank one. No determinant argument is extended to that case by a
formal substitution of reduced norms. For the remaining rank-one
factors, and after every repetition of size at least two, the
classical norm classification applies.

For unmarked observations the target can acquire additional vertex
permutations when multiplied ranks become equal. One must use the
target ranks and the actual comparison arrows. A fixed numerical
profile need not define a map on bare unmarked classes at all.
The comparison and descent constructions below give the exact
condition for this map to exist, and then its complete fibres.
For coherent semilinear descent, the arithmetic automorphism groups
remain part of the invariant: a finite permutation action on classes
does not determine whether comparison arrows can be chosen to satisfy
the group law.

There is nevertheless a single normalization for stable unmarked
comparison. In a finite source atlas put $d_C=\gcd_{v\in C}r_v$,
$D=\operatorname{lcm}_{w,C}d_C$, and choose $q\ge2$ divisible by all
norm exponents. Repeating block $C$ by $qD/d_C$ tests whether two
objects admit any unmarked comparison after independently chosen
legal repetitions. Equivalently their stable holonomies agree in
the finite affine groupoid which matches primitive block rank
vectors and the actual local types. For two objects in the same
sector this is also the criterion for one common profile to identify
them. The normalized outputs can lie in different target genera;
the theorem does not presume an unmarked directed system with one
fixed target. The precise statement is Theorem~\ref{ar-stable-unmarked}.

\subsection{Permanent arithmetic holonomy}

The following family exhibits an independent contribution of topology.
Let $P$ be a finite connected pure two-dimensional simplicial complex
whose vertex links are connected. The colours of
$\Delta=\operatorname{sd}P$ are the vertices $V$, edges $E$ and
triangles $D$ of $P$. Its tensor is indexed by flags $v\in e\subset t$.
Let $p$ be an odd prime. At scalar ranks over $\mathbb Q$ take
\begin{equation}\label{p10-display-1-5}
 L_{VE}=\mathbb Z^{VE},\qquad L_{ED}=p\mathbb Z^{ED},\qquad
 L_{VD}=\{z\in\mathbb Z^{VD}:z_{vt}\equiv u\pmod p
                         \text{ for one common }u\}.
\end{equation}
Every product lies in $p\mathbb Z^{VD}$, so this is an integral tensor.
Put $C_p=\mathbb F_p^\times/\{\pm1\}$ and $R=H_1(P,\mathbb Z)$.

\begin{theorem}[Arithmetic holonomy and realization]\label{thm:intro-holonomy}
The marked genus of this model has coordinates
\begin{equation}\label{p10-display-1-6}
 (C_p^V/\operatorname{diag}C_p)\times
 (C_p^D/\operatorname{diag}C_p)\times
 \frac{\operatorname{Hom}(R,\mathbb F_p^\times)}
      {\operatorname{Hom}(R,\{\pm1\})}.
\end{equation}
Legal endpoint multiplicities are constant on $V$ and on $D$;
middle multiplicities are independent. Multipliers $a,c$ on the two
endpoint colours act by
\begin{equation}\label{p10-display-1-7}
                         (x,y,h)\longmapsto(ax,cy,h).
\end{equation}
The final factor is a canonical quotient, although a product coordinate
system uses a spanning tree. It can distinguish models with the same
vertex orders and trivial vertex classes.

Every finite abelian group occurs as this permanent quotient for a
network with finite first homology and trivial simplicial symmetry
group. One proper amplification kills every vertex coordinate and
has image canonically identified with that quotient. Every subsequent
legal amplification is injective on that image, including after
forgetting vertex labels.
\end{theorem}

Section~\ref{flag-section} proves the theorem and a central simple
version with finite ray class groups and residue roots of unity.
The barycentric subdivision of a six-triangle annulus gives
$C_2^{10}\times C_2$ at $p=5$: the last coordinate survives every
legal observation. A degree-three Moore complex at $p=7$ gives a
persistent $C_3$ even though
$\operatorname{Hom}(H_1(P,\mathbb Z),\mathbb Q^\times)=1$.
This separates rational scalar characters from their finite local
arithmetic obstruction.

Allowing residue congruences on several edge blocks gives a second
realization theorem: every finite abelian group occurs even when
$H_1(P,\mathbb Z)$ is free. The obstruction is the image of actual
simplicial characters in a finite-residue specialization of an
integer gluing matrix, modulo global unit characters. Theorem~\ref{part-free}
gives the construction. Proposition~\ref{pair-comparison} further
shows that equal vertex orders and equal permanent character
quotients need not give the same finite observation diagram.

\subsection{Antecedents and the scope of the contribution}

Balanced adjoints, their unit actions, Morita corners and
Skolem--Noether arguments for bilinear maps are established tools
\cite{Wilson}. Multiplicative first cohomology in automorphism groups
of incidence algebras is classical, from Stanley through
Drozd--Kolesnik and Khripchenko
\cite{Stanley,DrozdKolesnik,Khripchenko}. Neither the existence of
this cohomology nor its interpretation as scalar characters is a
novelty claim here. Picard groups and Morita invariance for structural
matrix algebras over fields were studied by Haefner and Holcomb
\cite{HaefnerHolcomb}. The arithmetic inputs are the usual adelic genus
description, locally free classes, reduced norms and strong
approximation \cite{Borel,Jacobinski,Platonov,PlatonovAddendum,Yu}.

Our contribution concerns their precise interaction for a single
three-site composition network with arbitrary integral gluing:
the intrinsic reduction of its support and the exact loss of the
original scalar cohomology; the integral idempotent criterion for
repetition; the common finite configuration governing all legal
observations; and the permanent arithmetic holonomy quotient with
its realization theorem. The incidence case supplies explicit closed formulae, while the general
configuration retains the nonabelian orbit information needed outside
that case. The one-triangle arithmetic configuration and its rectangular
observations are already treated in \cite[Theorems~1.3--1.6]{LiuLiuP9}. The new issues here are the intrinsic support,
radical adjoints, cross-edge integral gluing, the character quotient
of the actual simultaneous stabilizer, and the new rank comparisons.
We work throughout with the ordered three-site composition law on
finite tripartite triangle complexes; none of the reconstruction or
classification statements is meant for arbitrary tensor networks.

This is an exact integral comparison problem within arithmetic
tensor geometry. The adelic comparison framework
\cite{OpenAI} and the exact catalytic examples of \cite{LiuLiu}
motivate the distinction between local witnesses and a single
global comparison. Our genus fibres do not replace asymptotic or
approximate tensor conversion by integral isomorphism.
Section~\ref{sec:baseline-specializations} identifies the one-triangle
specialization with the previously established descent configuration
and recovers its commutative and projective subcases. These one-triangle specializations are rederived rather than used to assume
the network theorem.

%% file: 02-section.tex
\section{What the tensor remembers about its support}\label{int-section}

We keep the tensor sites ordered. Let $k_0$ be a field of characteristic
zero, in particular $\mathbb Q$ or a completion. For one simple factor
write $A=\operatorname{Mat}_a(D)$, with $D$ a division algebra of
centre $F$ finite over $k_0$. Give vertex $v$ the weight $r_v=an_v$ and
put $V_v=D^{r_v}$ as a right module,
$M_{uv}=\operatorname{Hom}_D(V_v,V_u)$. Pair the output with its dual by
the reduced trace followed by the field trace, abbreviated $\tau$.
In the cyclic order $I,J,K$ the resulting trilinear form is
\begin{equation}\label{int-trace}
 t(x,y,z)=\sum_{ijk\in\Delta}\tau(x_{ij}y_{jk}z_{ki}).
\end{equation}
A change in the output acts contragrediently on the last argument.
For a product of simple factors take disjoint copies of the complex,
one per factor, with these weights and division-algebra labels.
Terms from distinct factors do not interact. Upon localization perform
the same expansion using the local simple factors and capacities.

First assume that the complex is pure, so that every edge and vertex lies
in a face. The form is concise, meaning that the null space in each slot
is zero. Given a nonzero edge coordinate, test on the other two edges
of one incident triangle. Rectangular products span the needed matrix
space and the trace pairing is perfect. For a nonpure complex first
discard the isolated vertices and the edges outside triangles. The
removed edge spaces are exactly the three null spaces, by the same
test. Their dimensions over $k_0$ are all the additional data in the
unrestricted rational classification. In splittings of the three slots,
the additional maps are arbitrary isomorphisms on the null spaces and
arbitrary linear shears from the concise slots into their null spaces.
The original output convention dualizes this description.

\subsection{Splitting and merging}\label{int-reduction}

Two operations on the support preserve \eqref{int-trace}. First replace
each vertex $v$ by a copy of weight $r_v$ for each connected component
of its link graph. An edge $vw$ determines the component of
$\operatorname{lk}(v)$ containing $w$, and likewise at its other end.
This assigns a unique new edge to every old one. Each triangle lifts
uniquely as well. In the link of a new vertex each old neighbour has
merely been relabelled, since every triangle on an edge makes the same
choice at both ends. The resulting complex $\Delta^s$ has connected
links and the same edge and triangle sets under this identification.

Next identify vertices of one colour with identical links, adding
their weights. Do this in every colour. The old faces are a union of
full products of three classes, since membership is unchanged under
replacement within any one class. The same holds for edges by purity.
The old edge arrays consequently become precisely the blocks of the
new rectangular arrays. The sum over the middle colour is ordinary
block multiplication. Links remain connected as images of connected
links. Two different links cannot become equal, since an edge
distinguishing them still does so by the full-product property.
Denote the result by $\Delta^r$ and call it the reduced complex.

\begin{theorem}[Intrinsic rational classification]\label{int-class}
Two networks of the stated form are isomorphic over $k_0$ if and only
if their reduced complexes, expanded over the division factors, are
isomorphic preserving colours, weights and division-algebra labels up
to $k_0$-algebra isomorphism, and their three null dimensions agree.
On the concise quotient the reduced vertices are intrinsic as primitive
central idempotents of the semisimple quotients of the three adjoint
algebras. Lifting them
recovers the edge spaces up to simultaneous conjugacy by radical units.
\end{theorem}

The use of balanced adjoints and their unit actions is classical
\cite{Wilson}. We compute these algebras here. The connected
representations with zero or identity arrows below are elementary
instances of thin quiver representations \cite{Ringel}.

\subsection{An exact local test on links}

For colour $I$ put one arrow $j\to k$ for each opposite edge $jk$.
Let $P_i$ be the representation over right $D$-modules with a copy
of $D$ at each neighbour of $i$ and zero elsewhere. Its arrows are the
identity on the link of $i$ and zero elsewhere. Write
\begin{equation}\label{p10-display-2-1}
 P=\bigoplus_{i\in I}P_i^{r_i},\qquad B_{jk}:W_j\longrightarrow W_k
\end{equation}
for the sum and its arrow maps. Define
$S_I=\{(a,c):t(ax,y,z)=t(x,y,cz)\}$ with opposite multiplication
on the second coordinate. Write $S_J,S_K$ cyclically.

\begin{lemma}[Link adjoints]\label{int-link}
There is an isomorphism $S_I=\operatorname{End}(P)$ in the category
of these quiver representations. For a block $u\leftarrow h$ consider
the common graph of the two links $L_u,L_h$, including all common
nodes. A connected component contributes a free
$r_u$-by-$r_h$ matrix over $D$ exactly when
\begin{equation}\label{int-neighbours}
 L_u(j)\subseteq L_h(j)\quad\text{for all its $j$},\qquad
 L_h(k)\subseteq L_u(k)\quad\text{for all its $k$},
\end{equation}
where $L_i(q)$ denotes the neighbours of $q$ in the link.
Otherwise the component contributes zero. The other two adjoints use
the cyclically oriented opposite graphs.
\end{lemma}

\begin{proof}
Initially the maps are only $k_0$-linear. A block of $a$ from $hj$
to $uj'$ with $j\ne j'$ vanishes upon testing with $y_{j'k'},z_{k'u}$
on one triangle $uj'k'$. The right side is zero while the left side
detects the block. Thus $a$ preserves $j$, and similarly $c$ preserves
$k$. For the remaining maps
\begin{equation}\label{p10-display-2-2}
 A_j:M_{hj}\longrightarrow M_{uj},\qquad C_k:M_{ku}\longrightarrow M_{kh}
\end{equation}
the nondegenerate trace pairing in $y_{jk}$ gives
\begin{equation}\label{int-block}
 {\bf1}_{ujk}\,z A_j(x)={\bf1}_{hjk}\,C_k(z)x
\end{equation}
for arbitrary $x\in M_{hj}$ and $z\in M_{ku}$, with nonexistent
blocks zero. If one indicator alone is one, the corresponding map
vanishes. If both are one there is a single $D$-linear matrix $L$
such that $A_j(x)=Lx$, $C_k(z)=zL$. Indeed take $x$ in one column and
$z$ in one row. Their images are supported on the same column and
row, respectively, by testing arbitrary rows and columns on the other
side. The identity reduces to $w f_b(v)=g_d(w)v$ for every column $v$,
row $w$ and pair of indices $b,d$. For a scalar $a\in D$, the same identity
applied to $va$ gives $w f_b(va)=g_d(w)va=(wf_b(v))a$ for every $w$.
Nondegeneracy of row testing gives $f_b(va)=f_b(v)a$. Thus these maps
are right $D$-linear. Coordinate rows determine the same matrix for all
$f_b$, and arbitrary columns give $g_d(w)=wL$.
Purity tests every possible nonzero block. The common arrows require
equal coefficients at their two ends. An unmatched arrow forces zero
exactly in the two directions excluded by \eqref{int-neighbours}.
These equations are exactly the quiver relations $B_{jk}a_j=c_kB_{jk}$
on the node maps. They imply the original balance identity in return.
For disjoint simple factors the argument isolating a single triangle
also kills all maps between different factors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{int-class}]
Use the reduced models. Each $P_i$ has endomorphism ring $D$ since
its nonzero arrows are identities along a connected link. It is
indecomposable. Two different $P_i$ are nonisomorphic because their
nonzero nodes and arrows are preserved by an isomorphism.
The space $J_I$ of off-diagonal blocks in $S_I$ is a nilpotent ideal.
Indeed expand compositions into paths through individual thin
summands. A nonzero subproduct returning to its initial link type would
be invertible in $D$. Its first map into a different indecomposable
would then be a split monomorphism, which is impossible. All such
subproducts vanish. This proves the ideal property and $J_I^{|I|}=0$.
The diagonal blocks give an algebra section of the semisimple quotient
\begin{equation}\label{int-rad}
 J_I=\operatorname{rad}S_I,\qquad
 S_I/J_I=\prod_{i\in I}\operatorname{Mat}_{r_i}(D).
\end{equation}
The other colours are identical.

A tensor isomorphism conjugates these intrinsic algebras and their
semisimple quotients. It therefore matches the reduced vertices, with
their weights and division labels by the simple Artinian classification.
Complete systems $(e_v),(f_v)$ of block idempotents lifting the same
central idempotents modulo $J_c$ are conjugate by
$s=\sum_v f_v e_v$, since $s\equiv1\bmod J_c$ and $s e_v=f_v s$.
An adjoint unit acts by its outgoing operator and the inverse of its
incoming mate, a genuine isomorphism of the trilinear form. Adjacent
adjoints commute on the shared slot, as one sees by balancing them
to the other two slots in either order and using concision. Thus one
can apply the three corrections simultaneously. With the projectors
aligned, the image of the two endpoint idempotents on a slot recovers
its edge space. Nonzero restrictions to the three indicated corners
recover exactly the triangles. Conversely every compatible coloured
isomorphism acts by reindexing and applying the chosen division
isomorphisms on entries. The two operations of
Section~\ref{int-reduction} and the null-space description complete
both directions.
\end{proof}

If $J_c=0$ the vertex idempotents in that colour are literally
intrinsic as an unordered set. Conversely every nonzero
$a\in e_u J_c e_v$, $u\ne v$, has square zero and $1+a$ conjugates
$e_v$ to $e_v+a$. A sum of vertex projectors is central in $S_c$
exactly when its subset is a union of components of the undirected
graph joining vertices with a nonzero off-diagonal block in either
direction. This follows by commuting with each block in turn.
Thus, for repetition numbers $m_v$, all balanced units preserve the
actual projectors $\sum_{m_v\ge b}e_v$ at every threshold $b$ exactly
when $m_v$ is constant on each such component. This criterion
concerns a fixed system of projections. An operation on marked
isomorphism classes can also use a correcting radical unit to align
two different lifts.

\subsection{All isomorphisms and the scalar quotient}

On the concise reduced form let $G$ be the automorphism group and
$G^\#$ the subgroup fixing every reduced vertex and each component
centre pointwise. The vertices here are the factors in
\eqref{int-rad}. Write $\mathcal I$ for the image of $\prod_c S_c^\times$
by the balanced actions. If $C$ ranges over connected components of
$\Delta^r$, write $F_C$ for the corresponding centre. In cyclic
coordinates a scalar cocycle satisfies
$\lambda_{ij}\lambda_{jk}\lambda_{ki}=1$, equivalently
$\lambda_{ij}\lambda_{jk}=\lambda_{ik}$ in the original output
convention. Coboundaries are the ratios of vertex scalars.

\begin{theorem}[Scalar quotient]\label{int-scalar}
There are exact sequences of groups of $k_0$-points
\begin{align}
 1&\longrightarrow\prod_C F_C^\times
 \longrightarrow\prod_c S_c^\times
 \longrightarrow\mathcal I\longrightarrow1,\label{int-inner}\\
 1&\longrightarrow\mathcal I\longrightarrow G^\#
 \longrightarrow\prod_C H^1(C,F_C^\times)\longrightarrow1,
 \label{int-top}\\
 1&\longrightarrow G^\#\longrightarrow G\longrightarrow\Pi
 \longrightarrow1.\label{int-outer}
\end{align}
The finite group $\Pi$ consists of coloured weight-preserving
symmetries equipped with component-centre maps extending to
isomorphisms of the corresponding division algebras over $k_0$.
A spanning tree per component splits \eqref{int-top}. No splitting
of \eqref{int-outer} is presumed.
\end{theorem}
\begin{proof}
Each balanced unit action is normal by conjugacy of adjoints.
Correct an element of $G^\#$ first by radical units to fix the
standard vertex projectors. Its actions on the diagonal corners now
preserve their centres, so they are inner by Skolem--Noether. Correct
them by vertex matrices. Each remaining edge map commutes with both
endpoint matrix algebras and is therefore a central scalar. For example,
elementary matrix units isolate an entry and identify its coefficient
map across the entries. Left and right $D$-linearity force that map to
be multiplication by a central element. The triangle restrictions
give precisely the cocycle condition.

If a product of balanced units acts by edge scalars, it commutes with
all vertex projectors and their diagonal corners. The other colours
already commute with these operations, so the producing unit of each
colour commutes with its own block idempotents and diagonal matrices.
It is block diagonal with central entries on each block.
Thus the intersection of $\mathcal I$ with the scalar cocycles equals
the coboundaries. The product acts trivially exactly when the vertex
scalars agree along all edges. A scalar cocycle has a unique
representative in its class equal to one on a chosen spanning tree,
giving the multiplicative section. This proves \eqref{int-inner}
and \eqref{int-top}.

For the last sequence, after alignment on idempotents, the two centre
maps at any nonzero edge agree since the central actions on the edge
bimodule agree. Thus one centre map occurs per component. The induced
matrix-algebra isomorphism yields a compatible division-algebra
isomorphism by restriction to a rank-one corner. Conversely the
allowed symmetries lift by the division-algebra maps on entries and
reindexing. This proves \eqref{int-outer}.
\end{proof}

The centroid of the concise tensor is $\prod_C F_C$. Indeed its
actions commute with the balanced adjoints, by moving them to the
remaining slots and using concision. They must therefore be scalar on
each edge. The three scalars on every triangle agree, and triangle
adjacency through edges connects each component because each link is
connected. Thus fixing a given global coefficient centre may still
permit permutations of several components.

The group $N_u=\prod_c(1+J_c)$ acts faithfully by \eqref{int-inner}.
It is normal, since the radicals are intrinsic. The diagonal vertex
matrices and the scalar cocycles normalize this group and commute with
one another. Let $D_v$ denote the division algebra at $v$. After
choosing block lifts and spanning trees one has
\begin{equation}\label{int-structure}
 G^\#\simeq N_u\rtimes
 \left[
 \left(\prod_v\operatorname{GL}_{r_v}(D_v)\Big/\prod_C F_C^\times\right)
 \times\prod_C H^1(C,F_C^\times)
 \right].
\end{equation}
Indeed the diagonal section in \eqref{int-rad} splits the adjoint
units modulo $1+J_c$, and a radical unit in the remaining factors
would commute with every vertex idempotent, making it trivial.
The last factor includes any roots of unity contributed by torsion in
$H_1(C,\mathbb Z)$.

\subsection{The loss of topology in a presentation}

The scalar factor in \eqref{int-top} is taken on the reduced support.
The following formula measures the loss from the originally displayed
pure complex. For one coefficient factor form a bipartite multigraph
$B_\Delta$ with parts $V(\Delta)$ and $\pi_0(\Delta^s)$. Every split
vertex gives one edge from its original vertex to its split component.
Parallel edges are essential.

\begin{proposition}\label{int-loss}
For every abelian group $M$ there is an exact sequence, natural in
$M$ and under coloured isomorphisms,
\begin{equation}\label{int-h1}
 0\longrightarrow H^1(B_\Delta,M)\longrightarrow H^1(\Delta,M)
 \longrightarrow H^1(\Delta^r,M)\longrightarrow0.
\end{equation}
For $M=F^\times$ the last map is precisely the original scalar action
modulo the balanced units in \eqref{int-top}. For nontrivial $M$ it
is injective exactly when $B_\Delta$ is a forest.
\end{proposition}
\begin{proof}
Write $s:\Delta^s\to\Delta$ for the splitting projection and
$q:\Delta^s\to\Delta^r$ for the quotient by equal links. Orient each
edge of $B_\Delta$ from its original vertex to its split component.
For an integral cycle $z$ on $\Delta$ regard its edge chain as a
chain on $\Delta^s$. Use the coefficients of its boundary
$\partial^s z$ at the split vertices as edge coefficients on
$B_\Delta$. Their sum at each original vertex is zero since $z$ is
a cycle. Their sum at each component is zero since they form a
boundary. Face boundaries give zero. This defines $\beta$ in
\begin{equation}\label{p10-display-2-3}
 0\longrightarrow H_1(\Delta^s,\mathbb Z)
 \xrightarrow{s_*} H_1(\Delta,\mathbb Z)
 \xrightarrow{\beta}H_1(B_\Delta,\mathbb Z)\longrightarrow0.
\end{equation}
The edge and face sets are unchanged, including the face boundary
map. This proves injectivity on the left and exactness in the middle.
For surjectivity, a graph cycle gives coefficients at the split
vertices summing to zero on each component. Join vertices by paths
within each component to realize these coefficients as a boundary.
The original vertex sums ensure that the resulting chain projects
to a cycle on $\Delta$. The last term is free, so applying
$\operatorname{Hom}(-,M)$ is exact. The degree-one universal
coefficient isomorphism is natural since $H_0$ is free.

To collapse a vertex $u$ to its twin $v$, delete $u$ and its incident
faces. The old complex was obtained by attaching the cone $u*L$ on
their connected common link $L$. The inclusion of $L$ into the
remaining complex factors through $v*L$. Mayer--Vietoris then shows
that inclusion of the remaining complex induces an isomorphism on
$H_1$. The collapse induces its inverse, so pullback on $H^1(-,M)$
is an isomorphism. Successive twin collapses preserve connected links
by the full-product argument. Thus the last arrow in
\eqref{int-h1} is $(q^*)^{-1}s^*$. Neither map in that sequence uses
a choice of splitting of the integral sequence.
Every cocycle on $\Delta^s$ is now the
pullback of a reduced cocycle times a coboundary, in multiplicative
notation. The latter acts by diagonal vertex units inside the merged
blocks. Equation~\eqref{int-top} proves the claim on the actual
scalar action. The last assertion follows from the cohomology of a
graph.
\end{proof}

\begin{example}[Same integral tensor, different first homology]\label{int-pinch}
Colour the vertices $0,\ldots,6$ modulo three and take the five faces
$\{q,q+1,q+2\}$ for $0\le q\le4$. These form a disk by successive
attachments along boundary edges with one new vertex. Identify the
same-colour vertices $0$ and $6$. Their neighbour sets $\{1,2\}$ and
$\{4,5\}$ are disjoint. No two edges and no two triangles are identified.
The standard integer tensors agree after relabelling. Yet the new
complex is a disk with two points identified and has first homology
$\mathbb Z$, whereas the disk has first homology zero. Link splitting
undoes that identification.

With lexicographic order in each cyclic slot the dimensions are
$(4,3,4)$. In zero-based notation the permutations from the old
indices to the new ones and the signs on the new slots are
\begin{equation}\label{p10-display-2-4}
\begin{array}{c|ccc}
 & IJ&JK&KI\\ \hline
 \text{permutation}&(0,2,3,1)&(0,1,2)&(0,1,3,2)\\
 \text{signs}&(1,-1,1,1)&(1,1,1)&(1,1,-1,1).
\end{array}
\end{equation}
The signs have period $-1$ on $0,1,2,3,4,5,0$.
They act by the integral adjoint involution
$1-2p$, where $p$ projects onto the star of the old vertex $6$.
Thus the extra class is absorbed already by integral adjoint units.
The accompanying exact certificate checks the 48 coefficients and
the two integral homology calculations by spanning trees and
determinant-one minors of the face boundary maps.
\end{example}

Identical links give a second obstruction. The scalar faces
$(i_1,j,k),(i_2,j,k)$ give exactly a single matrix triangle of sizes
$(2,1,1)$ with its standard lattices. Naming the two original
summands requires a frame. If all weights are known in advance to be
one and all links connected, the size of each twin class can be
read from its recovered weight.

\subsection{Two three-colour annuli}\label{int-annulus}

Take vertices $(s,r)\in\mathbb Z/3\times\{0,1,2\}$ of colour
$s+r\bmod3$. For $r=0,1$ take the faces
\begin{equation}\label{p10-display-2-5}
 \{(s,r),(s+1,r),(s+1,r+1)\},\qquad
 \{(s,r),(s,r+1),(s+1,r+1)\}.
\end{equation}
This cylinder has nine vertices, twenty-one edges and twelve faces.
The links are boundary paths of length three and interior cycles of
length six. If two same-colour links shared adjacent edges, the link
of the middle vertex would contain a four-cycle. Every nontrivial
common link component is therefore a single opposite edge $jk$.
Passing \eqref{int-neighbours} for $u\leftarrow h$ requires $uj$
and $hk$ both to be boundary edges. But every interior edge $jk$
has an interior endpoint. Thus all adjoints are diagonal vertex
products at every positive weight.

Every colour-preserving symmetry has degree $+1$ on the first
homology $\mathbb Z$, since it maps a horizontal boundary cycle to
a horizontal boundary cycle in the same order of colours.
At equal weights the only such symmetries are the identity and
$(s,r)\mapsto(s+1-r,2-r)$. Indeed the image of a boundary component
determines its three vertex images by colour, hence the adjacent
triangles, and one propagates across the connected triangle adjacency
graph. The displayed exchange preserves the faces and the colours.
In particular the permutation group can grow under amplification.
With standard edge lattices over $\mathbb Z$, use weight one on the
lower and middle levels and weight two on the upper level. The
exchange first fails to preserve the weights and becomes available
after doubling the lower level.

Using only $r=0,1$ for vertices and $r=0$ for faces gives the one-layer
annulus. The two triangles on a square's diagonal contain a lower and
an upper boundary edge at opposite ends of the diagonal, so one
direction in \eqref{int-neighbours} permits a shear. At scalar weights
the three adjoint dimensions are $4,4,4$, each with two radical
dimensions. For the two-layer annulus they are $3,3,3$, with zero
radicals. In zero-based lexicographic edge coordinates using vertex
indices $s+3r$, one balanced pair for the thin annulus is
$A=E_{0,2}$, $C=E_{3,2}$. The action $(1+A,1,1-C)$ on the three
trilinear slots preserves all 64 coefficients and moves the projector
at vertex $5$. These finite checks solve the balance equations directly.
Each equation identifies two entries or sets an entry to zero,
because a pair of incident edges determines at most one face.
The free equality classes yield integral bases.

For a single triangle the radical and $H^1$ both vanish. In that
case \eqref{int-inner}--\eqref{int-structure} give precisely the
vertex groups and common-centre kernel of \cite{LiuLiuP9}.

%% file: 03-section.tex
\section{Coherent rectangular amplification and arithmetic descent}
\label{ar-section}

\subsection{Lattices, integral blocks and the configuration theorem}
\label{ar-sec-1}

All isomorphisms preserve the three tensor sites. Replace the output by its
trace-dual as in the rational reconstruction theorem. At the integral level use the
actual dual lattice \(L_{13}^{\vee}\), taken with respect to the trace pairing, in
the third slot. Integral trilinearity then means precisely \(L_{12}L_{23}\subset
L_{13}\), including the specified sum over all incident triangles. Dualizing back
interchanges the row and column indices on that slot. The operations below commute
with this passage.

Null spaces contribute three ranks in the unmarked problem. Indeed, each lattice
intersects its rational null space in a saturated sublattice, so the resulting
sequence of free abelian groups splits. The form factors through the three quotients,
and any isomorphism of quotient forms extends by choosing splittings and isomorphisms
on the null lattices. The same proof works over \(\mathbb Z_p\). We therefore work on
the concise quotient. A specified amplification of a null summand requires its
additional rank data. An unmarked null lattice has no intrinsic subdivision into the
edges that once gave rise to it.

Use the reduced coloured complex \(P\) of the rational reconstruction theorem of
Section~\ref{int-section}. Each connected component \(\ell\) has coefficient division
algebra \(D_\ell\) with centre \(F_\ell\) and each vertex \(v\) has rank \(r_v>0\)
over that division algebra. The reduction first separates simple factors, then splits
disconnected links, then amalgamates equal links. A rank profile intrinsic to \(P\)
assigns one positive integer \(m_v\) to each reduced vertex. To repeat one original
vertex as a whole, impose equalities along all its surviving copies. Distinct weights
on amalgamated twins require the additional data of the original splitting. They
belong to a framed problem. Unless a frame is specified explicitly,
all legal formats here are intrinsic profiles on the reduced vertices.
Extra noncentral integral projectors subdividing a reduced vertex require
additional data.

Write \(S_c\) for the rational balanced adjoint algebra at colour \(c\) in a
convention in which the outgoing action is on the left and the incoming action is on
the right. Put
\begin{equation}\label{p10-display-3-1}
 J_c=\operatorname{rad}S_c,\qquad
 A_c=S_c/J_c=\prod_{v\in c}\operatorname{Mat}_{r_v}(D_{\ell(v)}).
\end{equation}
The rational model supplies a diagonal splitting. Adjoints of different colours
commute on their common slot by balancing twice and using concision. For the three
actual site lattices \(L\) define the orders
\begin{equation}\label{p10-display-3-2}
 E_c=\{s\in S_c:\text{both actions of }s\text{ preserve their incident lattices}\},
 \qquad R_c=\operatorname{im}(E_c\longrightarrow A_c).
\end{equation}
Here preservation by an element means inclusion. These are full orders, as follows by
clearing denominators. They localize because finitely many rational linear equations
and lattice inclusions define them. The kernels \(I_c=E_c\cap J_c\) are nilpotent. No
assumption of projectivity, invertibility or splitting is made about a site lattice.

For a set \(B\) of vertices of a colour write \(\epsilon_B\) for its central
characteristic idempotent in \(A_c\). The sets with \(\epsilon_B\in R_c\) form a
Boolean algebra by the formulas for complements and products of central idempotents.
Write \(C\) for its atoms, \(R_C=\epsilon_C R_c\), \(A_C=\epsilon_C A_c\). A single
atom can contain vertices from several components. These atoms are the integral
blocks of Theorem~\ref{thm:intro-config}.

\begin{theorem}[Arithmetic descent for glued lattices]\label{ar-configuration}
For the matrix-unit and corner convention of Section~\ref{ar-sec-2} the following assertions hold.

\begin{enumerate}
\item A positive intrinsic profile admits coherent amplification of a marked class if and only
if it is constant on each atom \(C\). In a fixed frame use the corresponding actual
threshold projections in \(E_c\). The amplified lattice is forced, up to the change
of integral lifts stated below. The atoms remain the same, and the profiles compose
by componentwise multiplication.
\item There are finite sets \(X_C\), finite abelian groups \(B_C,H\), surjections
\(\nu_C:X_C\to B_C\), and a common finite action \(\Omega\) on \(H\times\prod_C
X_C\). They are constructed below from the same tensor. The marked genus and every
marked amplified genus are the orbit sets of
\begin{equation}\label{p10-display-3-3}
 X=H\times\prod_C X_C,\qquad
 Y_m=H\times\prod_{C:m_C=1}X_C\times\prod_{C:m_C>1}B_C.
\end{equation}
Define \(p_m:X\to Y_m\) to keep \(H\) and the untouched \(X_C\) and to apply
\(m_C\nu_C\) on the other coordinates. The action on the abelian coordinates of the
target is by the same translations as at the source, multiplied by \(m_C\) on the
changed coordinates only. The induced maps on orbits are exactly the amplification
maps. In particular the complete obstruction to recovery by a family is the
intersection of these orbit relations. The finite marked diagram handles every
positive legal profile simultaneously.
\item With the frame or the markings forgotten, admissibility and comparison are
distinct issues. A finite collection of rank equalities, coprime row and column
ratios, and the same marked configurations at finitely many base formats determines
all unmarked comparisons among the images. A finite refinement also handles the full
target genera. No invariance of the outer permutation group under change of format is
needed. Section~\ref{ar-sec-7} gives precise descent conditions on classes and
formulas for the joint fibres.

\item The quotient \(\mathcal H(L)\) of~\eqref{ar-eq-7} is the \emph{universal
invariant of marked classes preserved by all coherent amplifications}. Two marked
source classes have equal images at some common legal profile if and only if they
have the same \(\mathcal H(L)\)-value. A single uniform amplification by any
\(q\ge2\) divisible by all \(\exp B_C\) identifies precisely those classes. Its image
is canonically a copy of \(\mathcal H(L)\), and every further legal amplification is
injective on that image. The same statement holds from each higher level. The colimit
of the full marked genera, including classes outside all previous images, is
\(\mathcal H(L)\). This assertion and its unmarked boundary are proved in
Section~\ref{ar-sec-7-5}.
\end{enumerate}
\end{theorem}

The proof of Theorem~\ref{ar-configuration} occupies
Sections~\ref{ar-sec-2}--\ref{ar-sec-7-5}. The choices in the construction give
coordinates on an intrinsic diagram of class sets. Its holonomy group uses the chosen
base lattice as origin. If the base lattice is replaced within its marked genus by
one represented by \(g_0\), the projected stabilizer is conjugated, and its image in
the abelian character group is unchanged. The same classes acquire holonomies
translated by \(-[\operatorname{pr}_T(g_0)]\), since representatives become \(g
g_0^{-1}\). Thus the unpointed colimit is naturally a torsor. The assertion of
canonicity concerns this diagram with its comparison relations. In general its
auxiliary factors have no preferred simultaneous trivialization.

\subsection{Existence and uniqueness of rectangular amplification}
\label{ar-sec-2}

In a rational vertex frame form the network with ranks \(m_v r_v\), displaying
\(m_v\) copies at \(v\). At colour \(c\) use the simultaneous partial matrix units
\begin{equation}\label{p10-display-3-4}
 U^c_{ab}=\sum_{v\in c:\,m_v\ge\max(a,b)} E_{ab}^{v}\otimes1_{r_v},
 \qquad 1\le a,b\le\max_{v\in c}m_v .
\end{equation}
They are rational balanced adjoints. A coherent integral amplification in this frame
is a lattice triple stable on the two incident slots under each of these simultaneous
operations and whose first-copy corners are exactly \(L\). Stability under full
independent units at every vertex would impose a different condition, even at
constant weights. Here all vertices of the colour with the indicated copies are
operated on together. The convention specializes to ordinary rectangular matrix
amplification at one triangle and to ordinary sitewise matrix amplification when the
weights are constant on colours.

Let \(P_{c,a}\) be the rational vertex projector onto the vertices with \(m_v\ge a\)
in the original frame. In a more general rational Peirce frame the same formula uses
the corresponding lifts. On the first-copy corner \(U^c_{1a} U^c_{a1}\) is
\(P_{c,a}\). Consequently all \(P_{c,a}\) must lie in \(E_c\). This proves the
fixed-frame necessity. Passing to \(A_c\) proves the intrinsic necessity that \(m\)
be constant on each \(C\).

Conversely, lift the complete family \((\epsilon_C)_C\) in \(R_c\) to orthogonal
idempotents \((e_C)_C\) in \(E_c\). For one idempotent any lift \(u\) satisfies
\(u^2-u\in I_c\). The polynomial \(3u^2-2u^3\) has the same image and error in
\(I_c^2\), so iteration proves existence. Induct in the complementary corner and use
the remaining complement for the last idempotent. If \((f_C)\) is another family with
the same images, then
\begin{equation}\label{p10-display-3-5}
 w=\sum_C f_Ce_C\in1+I_c,\qquad we_C=f_Cw .
\end{equation}
This is an integral unit. Acting on the outgoing slot by \(w\) and on the incoming
slot by \(w^{-1}\) gives an integral automorphism of the form. Such corrections at
different colours commute. The rational version of the same calculation aligns the
family with standard rational projectors. It therefore really comes from a rational
vertex frame.

In the fixed-frame case with specified integral threshold projectors one may perform
the lifts inside their successive difference corners, so that each given threshold is
the sum of the indicated \(e_C\). For an incident pair of colours set
\begin{equation}\label{ar-eq-1}
 L_{CD}=e_C L_{cd} e_D,\qquad
 L_{cd}^{m}=\bigoplus_{C\subset c,\,D\subset d}
              \operatorname{Mat}_{m_C,m_D}(L_{CD}).
\end{equation}
These are actual direct summands since the commuting projectors are integral and sum
to one. All cross-edge congruences inside a summand remain in force.
Formula~\eqref{ar-eq-1} satisfies the integral trilinear condition. A typical
contribution is the original form restricted to \(L_{CD},L_{DB},L_{BC}\), hence
integral. Other combinations vanish by balancing against orthogonal idempotents. In
bilinear notation this is ordinary matrix contraction over the middle copies with
summation over the middle blocks.

For uniqueness, \(U^c_{aa},U^d_{bb}\) isolate the \((a,b)\) slice. Transporting this
slice to the first corner by partial units gives a sublattice of
\(P_{c,a}L_{cd}P_{d,b}\). Transport back every element of that projected lattice to
get the reverse inclusion. The slice is therefore forced. Summing all slices
gives~\eqref{ar-eq-1}. This argument uses only the simultaneous units in the
definition.

A \emph{marked} arrow fixes all rational vertex labels in the semisimple quotients
and the component centres. It transports a chosen integral family to one with the
correct images in the target orders. A correction by the preceding \(w\)'s aligns the
two families, after which the arrow restricts to the \(L_{CD}\) and repeats block by
block. Any two choices of lifts give isomorphic targets. This proves a well-defined
operation on coarse marked classes and on the category with chosen projectors and
arrows preserving them. We spell out three levels of functoriality.

\begin{enumerate}
\item A fixed vertex frame uses its actual projectors at every multiplicity
threshold. For arbitrary unreduced input a valid narrower category of framed maps
uses the vertex basis changes and scalar edge cocycles, with the prescribed original
edges retained. In this category take the diagonal adjoint algebra
\(\prod_v\operatorname{Mat}_{r_v}(D)\), set its radical to zero and apply the
arguments with those actions. If the links are disconnected, this choice explicitly
ties together the copies of a vertex. Its scalar quotient and common kernel use that
framed complex.
\item For the undecorated \emph{arrow} groupoid the particular rule of repeating
every arrow without making a correction requires preservation of the weight
projectors themselves. In the standard vertex frame an adjoint can mix two vertices
through a nonzero radical corner \(e_vJ_ce_w\). Such a mix preserves every threshold
precisely when the two weights agree. If they differ, a nonzero element \(a\) of this
corner has \(a^2=0\). Clearing denominators makes \(1+na\) an integral unit moving a
threshold. Conversely equality across all such corners makes every threshold central
in \(S_c\). It is then invariant under marked arrows, since a central idempotent has
a unique central lift modulo a nilpotent ideal. This additional equality is
unnecessary for the coarse marked statement.
\item With unmarked arrows one must also transport profiles along the allowed outer
identifications for the direct arrow rule. Section~\ref{ar-sec-7} gives the exact
potentially weaker condition on coarse classes.
\end{enumerate}

\begin{example}[Failure of projection to unequal copies]\label{ar-ragged-obstruction}
Take two disjoint scalar triangles and \(M=\{(x,y)\in\mathbb Z^2:x\equiv y\bmod 2\}\)
at each of the three bilinear sites, with coordinatewise multiplication. The tensor
is integral. The rings \(S_c=\mathbb Q^2\) have zero radical and \(R_c=M\). Doubling
only the first middle vertex would require \((1,0)\) to act on \(M\), which fails on
\((1,1)\). Allowing the extra input row and column to contain arbitrary projections
of \(M\) would yield the product \((1,0)\) outside the output. Allowing only entries
supported on that first vertex would force even coefficients and violate the
partial-unit requirement. Both obstructions concern the actual lattices. Other
prescriptions that change the corner or the copy operations would define different
problems.
\end{example}

\begin{example}[Two integral splittings of a merged vertex]
\label{int-noncentral-example}
Let $F=\mathbb Q(\sqrt{-5})$, $O=\mathbb Z[\sqrt{-5}]$ and
$I=(2,1+\sqrt{-5})$. The ideal $I$ has index two and is
nonprincipal, since $x^2+5y^2=2$ has no integral solution.
Moreover $I^2=(2)$. Indeed $I^2\subseteq (2)$ by the generators,
and the two ideals have the same norm. Consider
\begin{equation}\label{p10-display-3-6}
 (O\oplus I)\times O\longrightarrow O\oplus I,\qquad
 ((x_1,x_2),y)\longmapsto(x_1y,x_2y).
\end{equation}
The two scalar first-colour vertices share their entire link.
They merge into one rank-two vertex whose rational adjoint is
$\operatorname{Mat}_2(F)$. Its summand projections are integral
noncentral idempotents. In the specified decomposition one can
double either summand. The resulting first and output lattices are,
respectively,
\begin{equation}\label{p10-display-3-7}
 P=O\oplus O\oplus I,\qquad Q=O\oplus I\oplus I .
\end{equation}
Both operations satisfy the synchronized matrix-unit and first-corner
conditions, since the extra copy exchanges with precisely the
designated direct summand on both slots. Equivalently use the same
ordered repetition numbers $(2,1)$ on the two ordered splittings
$(O,I)$ and $(I,O)$ of the original lattice.

The resulting rank-three tensors are locally isomorphic at every
finite prime. Each localized invertible ideal is free of rank one,
and one can use the same change of basis on the first and output
slots while fixing the middle slot. Globally an unmarked isomorphism
would identify the centroids, giving a field automorphism $\sigma$
of $F$. Its first-slot map would be $\sigma$-semilinear, because it
intertwines these centroid actions. Since $\sigma(O)=O$, taking third
exterior powers over $O$ would give $\sigma(I)\simeq I^2$ as
$O$-modules. The left side is nonprincipal and the right side is
principal, a contradiction. Thus even the unmarked output depends on
the choice of the summand. The intrinsic profile theorem assigns
one repetition number to the entire merged vertex. Distinct
repetitions inside it require the additional projector data.
\end{example}

\subsection{Amplified adjoints and local cancellation}
\label{ar-sec-3}

Choose the rational frame aligning the \(e_C\)'s. For a ring \(D_0=S_c\) or \(E_c\) set
\begin{equation}\label{ar-eq-2}
 \mathcal M_m(D_0)=
 \left[\operatorname{Mat}_{m_C,m_D}(e_C D_0 e_D)\right]_{C,D\subset c}.
\end{equation}
\begin{lemma}[Block endomorphism rings]\label{ar-block-rings}
The amplified rational and integral adjoints are respectively
\(\mathcal M_m(S_c)\) and \(\mathcal M_m(E_c)\). Their semisimple
quotients over \(\mathbb Q\) and integral images are obtained by
ordinary matrix extension on each integral block.
\end{lemma}
\begin{proof}
Any adjoint at \(c\) commutes on its two slots with all copy matrix units at the
other colours, including the separate units of each block. This forces it to respect
the other endpoint blocks and to act identically over each such endpoint's copies.
The pair of entries belonging to a fixed map \((D,b)\to(C,a)\) and its opposite mate
is tested by taking first copies at the other colours. The balancing identity for
this pair is precisely the original balancing identity with source and target
projections, giving \(e_C S_c e_D\). Conversely it suffices to check the balancing
identity for single supported entries, which is that same original identity. In the
integral case one supported entry preserves the two lattices exactly when the
corresponding supported original pair preserves its lattices. Thus its corner is
\(e_C E_c e_D\), and sums give~\eqref{ar-eq-2}.

The kernel of reduction entrywise modulo \(J_c\) is nilpotent, with nilpotence index
bounded by that of \(J_c\). The quotient over \(\mathbb Q\) is semisimple. The
integral image and rational quotient are
\begin{equation}\label{ar-eq-3}
 R_{c,m}=\prod_{C\subset c}\operatorname{Mat}_{m_C}(R_C),
 \qquad A_{c,m}=\prod_{C\subset c}\operatorname{Mat}_{m_C}(A_C).
\end{equation}
The criterion on central characteristic idempotents is unchanged, by checking any
diagonal entry. The atoms persist. Nested copies in~\eqref{ar-eq-1} can be flattened
by their ordered pair of indices. Consequently \((L^m)^n\simeq L^{mn}\), with the
same atoms, compatibly with the first corners.
\end{proof}

\begin{lemma}[Local cancellation with unequal blocks]\label{ar-local-cancel}
An isomorphism of two repeated lattices over \(\mathbb Z_p\)
with matched block shadows and the same repetition numbers on matched
blocks exists with a given outer label if and only if the same
comparison exists on the original lattices with that label.
\end{lemma}
\begin{proof}
Work over \(\mathbb Z_p\). Suppose two amplified lattices with matched blocks and
common repetition numbers \(t_C\) are identified by an isomorphism carrying the
indicated central block idempotents in the rational semisimple quotients. An integral
radical correction first aligns their full block projectors, even if an individual
block splits further locally. In each block the transported copy units and the
standard ones are two complete systems of size \(t_C\) in
\begin{equation}\label{p10-display-3-8}
 \operatorname{Mat}_{t_C}(e_C E_{c,p} e_C).
\end{equation}
They are conjugate by a unit of that ring. Indeed, for a semilocal ring \(D_0\) each
system decomposes \(D_0^{t_C}\) into \(t_C\) isomorphic finite projective right
modules \(P\). Write \(J_0=\operatorname{rad}D_0\). In the semisimple artinian
category, cancellation in \((P/PJ_0)^{t_C}\simeq(D_0/J_0)^{t_C}\)
gives \(P/PJ_0\simeq D_0/J_0\). Lift a generator to get
a surjection \(D_0\to P\) by Nakayama. It splits, and the finite complementary
summand has zero reduction, so is zero. A generator of one summand transported by the
matrix units gives a basis exhibiting conjugacy. Finite \(\mathbb Z_p\)-orders are
semilocal, since \(pD_0\) lies in their Jacobson radical and reduction is finite. The
argument also applies over a field to finite-dimensional algebras.

Make these corrections independently in all colours. The corrected map now
intertwines all matched copy units and restricts to an integral isomorphism on the
first-copy corners. The restricted map induces the same matching of vertex and
coefficient labels, by restricting the matched semisimple matrix factors to their
first corners. Conversely any such corner isomorphism is corrected at its block
projectors and repeated to give a comparison upstairs. In particular the marked local
genus is reflected by every legal profile. The proof uses semilocal cancellation only
locally. A global assertion of the same kind would lose precisely the arithmetic
obstructions studied below.
\end{proof}

\subsection{Projection of the actual simultaneous stabilizer}
\label{ar-sec-4}

Write \(\mathbb A_f\) for the finite adeles over \(\mathbb Q\). Within this
arithmetic construction \(T\) denotes the character group, and \(G\) a covering group
of the marked isomorphisms. For rational points, a completion, or finite adeles, put
\begin{equation}\label{p10-display-3-9}
 T(k)=\prod_{\ell}\operatorname{Hom}
       \bigl(H_1(P_\ell,\mathbb Z),(F_\ell\otimes_{\mathbb Q} k)^\times\bigr).
\end{equation}
For finite adeles the unit groups in this formula are idele groups. Fix one spanning
tree in each component. The edge cocycle representing an element of \(T\) has value
one on those trees, by the elementary vertex gauge normalization. Equivalently,
evaluate on the cycle given by each off-tree edge and its return path in the tree.
This commutes with passage to completions. The finite torsion of \(H_1\) contributes
groups of roots of unity, which must be kept.

By rational reconstruction a covering group of the marked isomorphisms is
\begin{equation}\label{ar-eq-4}
 G=(\prod_c S_c^\times)\rtimes T,\qquad
 \bar G=(\prod_c A_c^\times)\times T,\qquad
 \pi:G\longrightarrow\bar G .
\end{equation}
The action of \(T\) normalizes the adjoint algebras and commutes with the diagonal
rational splittings, so it acts trivially on the semisimple quotients. The kernel of
the action of \(G\) on the tensor is the common scalar centre on each component. It
acts trivially on all lattices. The kernel of \(\pi\) is \(N=\prod_c(1+J_c)\). Keep
these different kernels separate. Write a subscript \(f\) for finite adelic points.
Define
\begin{equation}\label{p10-display-3-10}
 K=\{g\in G_f:g\widehat L=\widehat L\},\qquad
 \bar K=\pi(K).
\end{equation}
The group \(K\) is open and contains the common scalar ideles. The projection
in~\eqref{ar-eq-4} has a continuous section, so \(\bar K\) is open.

\begin{proposition}[Radical projection]\label{ar-radical-projection}
The marked genus is naturally identified with either double quotient
\begin{equation}\label{ar-eq-5}
 G(\mathbb Q)\backslash G_f/K
 \ \simeq\
 \bar G(\mathbb Q)\backslash\bar G_f/\bar K .
\end{equation}
\end{proposition}
\begin{proof}
For the first description intersect each transformed completed lattice with its
rational vector space. This reconstructs the local lattices, by the Chinese remainder
theorem after bounding them between two integer rescalings of a reference lattice.
Integrality of the form can be checked at every prime, and comparing two
reconstructions is exactly rational left multiplication followed by right
stabilization. Conversely a rationally marked member in the genus has the original
localized lattices almost everywhere after rational identification. Choose the
identity there and local lifts of the prescribed isomorphisms at the remaining
primes. This gives a representative in \(G_f\).

For the second description \(N(\mathbb Q)\) is dense in \(N_f\), by additive
approximation in the vector spaces \(J_c\) and the homeomorphisms \(j\mapsto 1+j\).
If two projected representatives are equivalent, lift their rational and stabilizer
factors. After these changes the representatives are \(g\) and \(ug\), \(u\in N_f\).
The group \(K\) is open in the finite adelic covering group, since it
preserves three full lattices. Hence \(gKg^{-1}\cap N_f\) is open in \(N_f\).
The open coset \(u(gKg^{-1}\cap N_f)\) contains a rational point of \(N\);
if it is \(n=u g k g^{-1}\), then \(ug=ngk^{-1}\).
This proves injectivity. Surjectivity follows from the splitting. In particular the radical
disappears from adelic comparison only after projecting the stabilizer of the
original lattices.
\end{proof}

Define
\begin{equation}\label{p10-display-3-11}
 U_C=\widehat R_C^{\,\times},\qquad
 W=\{t\in T_f:(1,t)\in\bar K\}.
\end{equation}
The group \(\prod_C U_C\) lies in \(\bar K\) because units lift modulo nilpotent
ideals. Indeed, lift a unit and an inverse, whose products in both orders are \(1\)
modulo a nilpotent ideal, then use the finite geometric series to obtain an inverse.
The subgroup is normal in \(\bar K\) because the adjoint orders are intrinsic to the
lattices and \(T\) acts trivially on their rational semisimple quotients. The group
\(W\) is central and open in \(T_f\).

For compactness of \(W\), lift \((1,t)\) to \(u\lambda_t\in K\) with \(u\in N_f\). On
any one site take the filtration by powers of the ideal generated by the two incident
radical actions in the algebra generated by the incident adjoints. The actions
commute, so the ideal is nilpotent. The edge operator \(\lambda_t\) preserves this
filtration and \(u\) is trivial on each subquotient. The characteristic polynomials
of \(u\lambda_t\) and \(\lambda_t\) agree at each prime. The first preserves a
lattice in both directions, so all eigenvalues of the second are local units. On a
nonzero edge these eigenvalues include every conjugate of its central multiplier.
Accordingly \(t\) lies in the product of local unit groups in tree coordinates. This
product, restricted by the cocycle equations, is compact. An open subgroup is closed,
so \(W\) is compact.

The finite abelian group
\begin{equation}\label{ar-eq-6}
 H=T(\mathbb Q)\backslash T_f/W
\end{equation}
is obtained by integral Smith normal form on \(H_1\). A free summand gives a number
field idele group modulo rational points and a compact open subgroup, hence a finite
quotient by the ordinary ideal class theorem and finite unit congruences. A finite
cyclic summand gives a product of finite groups of roots of unity, already compact,
and its quotient by any open subgroup is finite. For mixed subgroups take a product
of sufficiently small open subgroups inside \(W\). The stable holonomy group
of~\eqref{eq:intro-holonomy} is
\begin{equation}\label{ar-eq-7}
 \mathcal H(L)=T_f/\bigl(T(\mathbb Q)\operatorname{pr}_{T}\bar K\bigr).
\end{equation}
A change of forest alters a normalized cocycle by a vertex coboundary and can change
its vertex coordinates. The projection to \(T\) in~\eqref{ar-eq-7} is the class of a
scalar cocycle modulo coboundaries, hence is independent of the forest. This
distinction avoids asserting a canonical direct product with a separate topological
class group.

\subsection{An identity of projected stabilizers}
\label{ar-sec-5}

From~\eqref{ar-eq-3} define \(\rho_m:\bar G_f\to\bar G_{m,f}\) by repeating each
vertex block \(m_C\) times and leaving \(T_f\) unchanged. The corresponding map on
rational points is defined in the same way. Use the tree normalization in rational
frames aligned with the integral projectors, both before and after amplification. Put
\(U_m=\prod_C\operatorname{GL}_{m_C}(\widehat R_C)\).
\begin{theorem}[Projected stabilizer identity]\label{ar-stabilizer}
For every legal profile the projected simultaneous stabilizer satisfies
\begin{equation}\label{ar-eq-8}
 \bar K_m=U_m\,\rho_m(\bar K).
\end{equation}

\end{theorem}
\begin{proof}
First \(U_m\subseteq\bar K_m\) by the unit-lifting argument applied
to~\eqref{ar-eq-2}. A lift \(k=(h,t)\in K\) carries every chosen \(e_C\) to a lift of
the same central characteristic idempotent. Integral radical corrections at the three
colours align the systems and leave \(\bar k\) unchanged. In an aligned rational
frame \(\lambda_t\) commutes with the standard block projectors. Thus the corrected
\(h_c\) commutes with each \(e_C\). Repeat its block restrictions over all copies,
and use the same scalar cocycle. This gives an element of \(K_m\) projecting to
\(\rho_m(\bar k)\).

Conversely, start with \(k_m\in K_m\). The integral radical corrections and semilocal
matrix-unit corrections of Section~\ref{ar-sec-3} align its conjugated systems with
all standard systems. These corrections have projection in \(U_m\). The adjusted
element restricts to an element of \(K\) in the first corner. More explicitly the
normalized edge cocycle already commutes with the standard units, so the remaining
adjoint factor commutes with all those units. The commutant inside~\eqref{ar-eq-2}
consists of identical diagonal repetitions of elements of \(e_C S_c e_C\),
independently for each block. Hence its projection is precisely the repetition of the
first-corner projection. Corrections at the primes assemble adelically, since all
come from localized integral adjoint units. This proves~\eqref{ar-eq-8}.

In particular \(W_m=W\). Indeed if \((1,t)=u_m\rho_m(h,t)\), then each
\(\operatorname{diag}_{m_C}(h_C)\) is in \(\operatorname{GL}_{m_C}(\widehat R_C)\),
whence \(h_C\in U_C\) by testing a diagonal entry and its inverse. Dividing it out of
\(\bar K\) gives \((1,t)\in\bar K\). The reverse inclusion is immediate. The stronger
equality \(\operatorname{pr}_T\bar K_m=\operatorname{pr}_T\bar K\) follows at once.
\end{proof}

For any representative of the marked genus we can use the diagonal section
of~\eqref{ar-eq-4} after~\eqref{ar-eq-5}. This section commutes with the chosen
integral block projectors in an aligned frame. It therefore transports them to
integral projectors of the reconstructed lattices, and the
construction~\eqref{ar-eq-1} is represented by \(\rho_m\) on~\eqref{ar-eq-5}. Other
integral lifts give the same class by Section~\ref{ar-sec-2}. Thus~\eqref{ar-eq-8} is
an actual identity for the arithmetic operation on tensors.

\subsection{Finite configurations, joint fibres and normalized faces}
\label{ar-sec-6}

Write \(Z_C=Z(A_C)\) and \(D_C=(Z_C\otimes\mathbb A_f)^\times\). Distinguish the
centre idele group \(D_C\) from the division coefficient \(D_\ell\). Put
\begin{equation}\label{ar-eq-9}
 \begin{split}
 X_C&= A_C^\times\backslash(A_C\otimes\mathbb A_f)^\times/U_C,\\
 B_C&= D_C/(\operatorname{nrd}(A_C^\times)\operatorname{nrd}(U_C)),\\
 \nu_C([g])&=[\operatorname{nrd}(g)].
 \end{split}
\end{equation}
The following classical inputs are exactly those used at a single triangle.
Finiteness of locally free classes of an order~\cite{Borel,Yu} gives finiteness of
\(X_C\). The reduced norm is surjective locally at finite places.
Hasse--Schilling--Maass~\cite{Yu,Voight} gives positivity at the ramified real places
in the rational reduced norm image. The norm image of
\(\operatorname{GL}_q(R_{C,p})\) is the norm image of \(R_{C,p}^{\times}\) for every
\(q\). Indeed a semilocal ring has stable range one, so elementary operations and
diagonal units generate the general linear group. For clarity, for a right unimodular
row choose coefficients modulo the Jacobson radical so that the first entry becomes a
unit after adding multiples of the others. In each matrix factor of the semisimple
quotient this follows by splitting the image of the first endomorphism and mapping
its kernel into a complement using the collective surjectivity of the row. Lift the
coefficients, as invertibility lifts modulo the Jacobson radical, and clear the first
row and column by elementary operations. Induct. The elementary factors have reduced
norm one.

For \(q\ge 2\) strong approximation for the simply connected reduced-norm-one group
of each \(\operatorname{Mat}_q(A_C)\) factor applies away from
infinity~\cite{Platonov,PlatonovAddendum,Yu}. Each factor has a noncompact
archimedean component, even when the original simple algebra is totally definite
quaternionic. Consequently
\begin{equation}\label{ar-eq-10}
 \operatorname{GL}_q(A_C)\backslash
 \operatorname{GL}_q(A_C\otimes\mathbb A_f)/
 \operatorname{GL}_q(\widehat R_C)\ \xrightarrow{\;\operatorname{nrd}\;}\ B_C
\end{equation}
is bijective. To see injectivity, use the rational and integral factors of equal norm
classes to get two representatives of exactly equal norm and approximate their
norm-one quotient by rational norm-one elements in the conjugate of the open
stabilizer. Surjectivity at all \(q\ge1\) follows from the local norm statement, with
unit lifts almost everywhere. For the stable locally free class calculation see
also~\cite{Jacobinski,Yu}. The map at \(q=1\) may have genuine exceptional fibres.
Formula~\eqref{ar-eq-9} retains all of them.

The effective image \(\Omega\) of \(\bar K\) on \(X=H\times\prod_C X_C\) is finite.
It acts by right multiplication on the \(X_C\) and by translations on \(H\).
Normality of \((\prod_C U_C)\times W\) makes this well-defined. If \(k\) represents
\(\omega\), let \(\delta_C(\omega)=[\operatorname{nrd}(k_C)]\) and
\(\delta_H(\omega)=[k_T]\). In additive notation
\begin{equation}\label{p10-display-3-12}
 \nu_C(x_C\omega)=\nu_C(x_C)+\delta_C(\omega).
\end{equation}
An element acting trivially on \(X\) has all these translations zero, so they are
well defined on the effective group.
Equations~\eqref{ar-eq-5},~\eqref{ar-eq-8},~\eqref{ar-eq-9} and~\eqref{ar-eq-10}
prove the marked assertion of the theorem, including the target action by
\(m_C\delta_C\) at every changed block and the unchanged translation \(\delta_H\).
The map on an already stabilized coordinate under a further repetition by \(n_C\) is
multiplication by \(n_C\), because the reduced norm of a repeated matrix is the
corresponding power.

\begin{corollary}[Joint observations]\label{ar-joint}
For any family \(\mathcal F\) and observed classes \(y_m\in Y_m/\Omega\) the exact joint fibre is
\begin{equation}\label{ar-eq-11}
 \left(\bigcap_{m\in\mathcal F}\{x\in X:p_m(x)\in y_m\}\right)\big/\Omega .
\end{equation}
\end{corollary}
The intersection is taken in \(X\) before quotienting. Equality of observed classes
permits different witnesses in \(\Omega\) for different \(m\). Complete recovery is
equivalent to the intersection of the pulled-back orbit relations on \(X\) being
exactly the original \(\Omega\)-orbit relation. The empty intersection is the
universal relation. If the tests in~\eqref{ar-eq-11} have empty intersection, there
is no simultaneous realization. Otherwise lift any survivor adelically and
reconstruct by the lattice intersections in~\eqref{ar-eq-5}. In particular the proof
is reversible.

The marked comparison relations for all profiles are a finite list. Record for each
\(C\) whether \(m_C=1\) and otherwise \(m_C\bmod\exp B_C\). The target \(Y_m\),
action and \(p_m\) depend only on this list. A finer description of recovery by all
proper profiles is useful. Group together coordinates required to have equal weights,
and denote the independently repeatable groups by \(i\). Write \(X_i,B_i,\nu_i\) for
the corresponding products. A normalized face at \(i\) repeats just that group by a
number \(q_i>1\) congruent to \(1\) modulo \(\exp B_i\). Every proper profile factors
as a map of class sets through each normalized face whose coordinate it changes.
Indeed on the already changed coordinate apply multiplication by the desired \(m_i\),
and on all other coordinates use the desired operation. This is a factorization of
observations, whether or not \(q_i\) divides \(m_i\).

\begin{proposition}[Joint fibres of normalized faces]\label{ar-face-fibres}
Set \(G_0=\ker(\delta_H,\delta_1,\ldots,\delta_d)\) in \(\Omega\). Fix a base value
\((h,b_1,\ldots,b_d)\) representing its translation orbit. The classes over this
orbit are exactly \(G_0\)-orbits in \(\prod_i Z_i\) with \(Z_i=\nu_i^{-1}(b_i)\). On
this fibre a normalized face simply forgets the \(i\)-th coordinate. Use the
associated left action, let \(G_i\) stabilize \(x_i\) in \(G_0\), and set
\begin{equation}\label{p10-display-3-13}
 H_i=\bigcap_{k\ne i}G_k,\qquad H_{ij}=\bigcap_{k\notin\{i,j\}}G_k .
\end{equation}
The fibre through \(x\) of one face is \(H_i\backslash Z_i\). For a family of at
least two faces with index set \(D\) and pivot \(i\in D\), it is the set of double
orbits
\begin{equation}\label{ar-eq-12}
 H_i\backslash\left(\bigcap_{j\in D\setminus\{i\}} H_{ij}G_i\right)/G_i .
\end{equation}
\end{proposition}
\begin{proof}
Indeed use the witness for face \(i\) to match every other coordinate with \(x\). For
face \(j\) the remaining value at \(i\) must equal \(g x_i\) for some \(g\in
H_{ij}\). Such representatives form \(H_{ij}G_i\), and the residual freedom on the
normalized tuple is \(H_i\). This proves~\eqref{ar-eq-12} including sufficiency.
Surviving elements outside the identity double orbit are exactly the obstruction
invisible to the indicated faces. With three groups this gives the single-triangle
face formula.
\end{proof}

The block corresponding to a single colour of one triangle over a separable \(A\) may
itself decompose according to integral central idempotents in its order. For the
original three-parameter formats keep all blocks of a colour at a common weight. The
product of their class sets, norm groups and norm maps is the class set, norm group
and norm map of that colour. There are no radical adjoint terms and \(H_1=0\).
Equations~\eqref{ar-eq-5},~\eqref{ar-eq-8} and~\eqref{ar-eq-9}--\eqref{ar-eq-12} are
then the single-triangle statement with the original common stabilizer, including the
exceptional norm fibres and the coupled integral orders. Ordinary determinant
configurations further specialize by taking a commutative coefficient algebra. No
cancellation of definite quaternion rank-one classes is inferred.

%% file: 04-section.tex
\section{Unmarked comparison and new rank coincidences}
\label{ar-sec-7}

\subsection{Actual local sectors and global arrows}
\label{ar-sec-7-1}

Fix the rational reduced network including ranks. Let \(\Gamma_{\mathbb Q}\) be its
finite group of colour-preserving support permutations with compatible division
coefficients, keeping the ranks and the chosen maps on the centres. Two
division-algebra identifications with the same centre map differ by an inner
automorphism. Thus these are exactly the outer labels modulo the marked group. Define
\(\Gamma_p\) in the analogous way on the \emph{locally split} support. A local simple
factor of capacity \(d_{\ell,p,\mathfrak p}\) over the local division algebra has
ranks \(d_{\ell,p,\mathfrak p}r_v\). Local permutations may separate different places
of one global component. In particular one should not substitute the image of
\(\Gamma_{\mathbb Q}\) for \(\Gamma_p\).

At each prime let \(\mathcal W_p\) be the orbit of the marked local isomorphism class
of \(L_p\) under \(\Gamma_p\). It is a finite transitive set, obtained by choosing
one lift of each label and identifying two transported lattices exactly when they
admit a marked local comparison. The choice of lift disappears because the marked
group is normal. Almost everywhere \(\mathcal W_p\) has one element. Indeed after
removing denominators, the primes of nonmaximal or ramified coefficients and of the
trace pairing, the site lattices are full standard arrays of local maximal orders.
Compatible local coefficient identifications may be chosen to carry maximal orders to
maximal orders, and permutations of such arrays give the required integral maps. The
same exceptional set suffices for all repetitions in a fixed aligned frame.

For each \(w\in\mathcal W=\prod_p\mathcal W_p\), patch representatives to a global
lattice \(L_w\) by rational intersection. All these representatives have the same
rational network. Let \(S_w\) denote its marked genus as in~\eqref{ar-eq-5}. The
disjoint union
\begin{equation}\label{ar-eq-13}
 \mathcal S=\coprod_w S_w
\end{equation}
has an action of \(\Gamma_{\mathbb Q}\) by transporting lattices. A different
rational lift acts identically on marked classes. Its orbit set is exactly the
unmarked genus. To see this, choose a rational identification of any member with the
model, record its local marked types and hence its component of~\eqref{ar-eq-13}.
Changing the identification is a rational isotopy and acts by its single global outer
label. Conversely, an equality after such a transport supplies a rational isomorphism
carrying the three lattices onto one another. The proof uses one global label at
every prime. Independent prime-by-prime matches suffice only in forming the local
sectors.

The atoms for a marked sector are well defined at the rational vertices. To test
membership of \(\epsilon_B\) in \(R_c\) one tests membership at every prime, and
marked local arrows preserve its image, including all its local primitive factors.
Thus the test is constant on that sector. Its result may vary from one sector to
another.

\subsection{Finite comparison lemma across two base formats}
\label{ar-sec-7-2}

\begin{lemma}[Finite comparison at primitive repetition numbers]\label{ar-comparison}
For two marked bases and one prescribed outer label, comparability
of their amplified classes is decided by the rank equalities,
a single pair of minimal local comparisons, and the affine maps on
the marked configurations described below.
\end{lemma}
\begin{proof}
Suppose \(P,P'\) are rational reduced networks with specified lattice triples and
compatible outer support label \(\sigma\), initially ignoring ranks. Write \(C,D\)
for their integral shadow atoms, \(r_v,r'_{v'}\) for their ranks and \(m_C,n_D\) for
legal positive repetition numbers. A global integral comparison inducing \(\sigma\)
requires
\begin{equation}\label{ar-eq-14}
 \sigma(C)=D\ \text{bijectively on atoms},\qquad
 r_v m_C=r'_{\sigma v} n_D\quad(v\in C).
\end{equation}
The first assertion follows because an integral comparison carries the integral
adjoint orders, their radicals and the rational central idempotents. Their atom
decompositions persist by~\eqref{ar-eq-3}. If the ratios \(r'_{\sigma v}/r_v\) are
constant on each atom \(C\), write the common ratio in lowest terms \(a_C/b_D\). The
rank condition is exactly
\begin{equation}\label{ar-eq-15}
 m_C=a_C t_C,\qquad n_D=b_D t_C,\qquad t_C\in\mathbb Z_{>0}.
\end{equation}
Discard a label if these requirements fail.

Compare the two minimally repeated bases \(L^a,(L')^b\) with equal rational ranks
under \(\sigma\). Choose a rational lift \(s\) matching their standard vertex frames.
It can use one coefficient isomorphism per component and direct reindexing of
entries. The necessary local condition is that \(sL^a\) and \((L')^b\) have the same
marked local classes at all primes. This condition is also the local test at every
pair~\eqref{ar-eq-15}. In one direction correct the block projectors and repeat
locally. In the other use Section~\ref{ar-sec-3} to cancel the common \(t_C\) on the
matched blocks. This applies even if those blocks split into more factors on
localization. It tests the induced local label of the \emph{specified} rational
\(s\).

If the condition holds choose \(u\in G'_f\) with
\begin{equation}\label{p10-display-4-1}
 s\widehat{L^a}=u\widehat{(L')^b}.
\end{equation}
At all but finitely many primes take the identity when the two lattices already
coincide. The transported block projectors may be aligned by integral radical
corrections on the right, keeping \(\bar u\) unchanged. In forests transported by
\(s\) the projected map between the two marked genera is the affine transport
\begin{equation}\label{ar-eq-16}
 [\bar g]\longmapsto[\sigma(\bar g)\bar u].
\end{equation}
Indeed \(s g s^{-1}u\) represents the transported lattice and \(\sigma(\bar K)=\bar
u\,\bar K'\bar u^{-1}\). The same conjugation transports the projected integral unit
subgroups and \(W\), by the corresponding adjoint orders and the centrality of \(T\)
in \(\bar G\).

Write \(A_C,A'_D\) for the original block algebras and
\begin{equation}\label{p10-display-4-2}
 \widetilde A_C=\operatorname{Mat}_{a_C}(A_C),\qquad
 \widetilde A'_D=\operatorname{Mat}_{b_D}(A'_D)
\end{equation}
for the two minimal base algebras. The repeated orders have the
same norm groups as their originals by~\eqref{ar-eq-9}--\eqref{ar-eq-10}.
For a repeated matched block with \(t_C=1\), use~\eqref{ar-eq-16} on its class set.
For \(t_C\ge2\) use
\begin{equation}\label{ar-eq-17}
 b\longmapsto \sigma_*b+t_C[\operatorname{nrd}_{\widetilde A'_D}(\bar u_D)]
 \qquad(b\in B_C^{\,a}),
\end{equation}
where \(B_C^{\,a}\) is the norm group of the indicated minimal base order
and \(\bar u_D\) is a unit of the finite adelic algebra of \(\widetilde A'_D\).
On the
topological group use \(h\mapsto\sigma_*h+[\bar u_T]\) for every \(t_C\). To prove
these formulas repeat the corrected \(u\) at each block, keeping its normalized
cocycle. It gives a transporter at the higher ranks by the same calculation
as~\eqref{ar-eq-8}. Conjugation by this transporter matches the target stabilizers,
and the norm of a repeated matrix is the indicated power. The formulas descend to the
effective orbit sets. The class set of a block already repeated in \(a\) or \(b\) is
its stable norm set, by~\eqref{ar-eq-10}, including when the residual repetition
\(t_C\) equals one. No formula here uses the norm as a test on an untreated
exceptional class set.

There is a minor coordinate issue in~\eqref{ar-eq-16}. Different labels may transport
different spanning forests. For a change of forest \(F\to F'\) factor the two
normalized cocycles at an actual representative \(\tau\in T_f\) as
\begin{equation}\label{p10-display-4-3}
 \lambda^F_\tau=(\partial d(\tau))\lambda^{F'}_\tau,
\end{equation}
with \(d\) fixed by prescribing one root value in every component. In the other
coordinates a vertex matrix is multiplied by \(d_v(\tau)\). View a central
tuple in a minimal base algebra by repeating it on the diagonal.
For a source block, the change on a stable norm coordinate is
\begin{equation}\label{p10-display-4-4}
 t_C[\operatorname{nrd}_{\widetilde A_C}(d_C(\tau))]
 =a_Ct_C[\operatorname{nrd}_{A_C}(d_C(\tau))].
\end{equation}
Indeed the reduced norm of a diagonal repetition is the corresponding
power. On a class set at \(t_C=1\) the change is by ordinary scalar
multiplication in the minimal base algebra. To implement the
change choose one actual \(\tau\) for each of the finitely many source \(H\)-classes.
The image is taken modulo the full target action. Although the two subgroups \(W\)
need not coincide, independence of every choice follows from~\eqref{ar-eq-5}, since
the formula represents the same adelic lattice. Thus changes of forest are finite
transitions with the same repetition rule. Equivalently evaluate~\eqref{ar-eq-16} in
a matched pair of forests separately for each label. In a fixed forest on each side
the actual formula is more explicitly
\begin{equation}\label{p10-display-4-5}
 g'_D=d_D(\sigma_*\tau)\,\sigma(g_C)\bar u_D,\qquad
 \tau'=(\sigma_*\tau)\bar u_T.
\end{equation}
Here \(d_D\) converts the transported source forest to the fixed target forest and
\(u\) is written in the latter. Put \(z_D=d_D(\sigma_*\tau)\).
The additional term on a stable target norm coordinate is
\begin{equation}\label{p10-display-4-6}
 t_C[\operatorname{nrd}_{\widetilde A'_D}(z_D)]
 =b_Dt_C[\operatorname{nrd}_{A'_D}(z_D)]
 =n_D[\operatorname{nrd}_{A'_D}(z_D)].
\end{equation}
Only the residual multiplicity \(t_C\) is applied to a norm already
taken at the minimal base. The transporter \(\bar u_D\) in~\eqref{ar-eq-17}
is given at that base and need not itself be a diagonal repetition.
Omitting the dependence on the
source character can give a false action even when the untransported base is fixed by
all support permutations.
\end{proof}

\begin{corollary}[Unmarked image comparisons]\label{ar-comparison-cor}
To decide equality of two repeated marked source classes after forgetting their
markings, test the finite set of possible rational labels. On each label
use~\eqref{ar-eq-14}--\eqref{ar-eq-15}, the marked local test at the minimal bases,
the two source-to-base maps of Section~\ref{ar-sec-6},
and~\eqref{ar-eq-16}--\eqref{ar-eq-17} followed by the target orbit comparison.
Necessity was proved by normalizing an actual comparison. Conversely success gives
equality of marked target classes after the rational transport, and~\eqref{ar-eq-5}
lifts that equality to an integral comparison. The only dependence on unbounded ranks
consists of the rank equalities and, for the residual \(t_C\), its equality to one or
otherwise its residue modulo the finitely many relevant norm exponents. The minimal
bases and all transporters are selected once for each label. In particular a
permutation that exchanged unequal ranks before amplification may be a legitimate
comparison afterwards.
\end{corollary}

\subsection{Finitely many base formats for all target genera}
\label{ar-sec-7-3}

\begin{theorem}[Finite description of all unmarked target genera]\label{ar-templates}
For a fixed lattice triple, finitely many base formats and marked
configurations determine the complete unmarked target genus at
every legal profile. The tests consist of linear rank equalities,
distinguishing whether a residual repetition equals one, and
congruences with fixed finite moduli.
\end{theorem}
\begin{proof}
The pairwise comparison lemma already handles all image collisions. Here is a
stronger version that includes marked sectors never reached from the source. Fix
\emph{one} starting lattice \(L\) and the target genus of \(L^m\) with positive legal
weights. Choose once a finite bad set \(\mathcal P\) as in Section~\ref{ar-sec-7-1}
in the frame aligned with the integral atoms. All good local sectors are singletons
for all \(m\).

Ignore ranks and list the finite possible support labels globally and at the primes
in \(\mathcal P\). A label is active at \(m\) precisely when the relevant vertex
ranks after repetition agree at all vertices under that label. Each equality has the
form
\begin{equation}\label{ar-eq-18}
 c_v m_{C(v)}=c'_{v'}m_{C(v')},
\end{equation}
where the constants are global ranks or local ranks including the corresponding
capacities. A local vertex here is a copy over a place of the centre. Its repetition
number is that of its underlying global vertex. Record the sets of active labels.
There are only finitely many such patterns. For a fixed realizable pattern put an
edge between the two repetition variables in every equality imposed by an active
label. Include isolated variables. In each connected component \(B\) of this graph
the positive solutions of the imposed equalities are
\begin{equation}\label{ar-eq-19}
 m_C=a_C t_B\quad(C\in B),
 \qquad \gcd_{C\in B}a_C=1,\qquad t_B\in\mathbb Z_{>0}.
\end{equation}
Indeed the ratios are fixed along edges, consistent around cycles, and a primitive
integral vector spans the rational line. Integrality of \(t_B\) follows by Bézout. In
evaluating a pattern retain also the requirement that every inactive label fail at
least one equality. At the minimal vector \(a\) an inactive label may accidentally
preserve ranks. Use \emph{only the selected active groups}, not every symmetry of
\(a\).

For this pattern form \(L^a\). At each bad prime use just the selected local group to
transport its marked local class, and at the other primes take the original standard
class. These finite local orbits are in bijection with the full local orbits at
\(m\). To prove the claim, each selected local label preserves the subset of local
vertices over each graph component \(B\), by construction. Its lift can be chosen by
reindexing and coefficient maps, and commutes with repeating by \(t_B\) on that
subset. The central characteristic projectors for the subsets are integral in the
shadow orders of \(L^a\), and therefore in those of the transported lattices.
Distinct labels yield equal marked classes after repetition exactly when they already
did at \(a\), by Section~\ref{ar-sec-3} applied to the common block projectors for
these subsets. This proves the bijection. No condition on unrecorded good-prime
permutations is needed since there the orbit is a singleton.

Patch all local choices at \(a\) as in~\eqref{ar-eq-13}, obtaining marked bases
\(L_{a,w}\). The rational subset projector for \(B\) in each colour belongs to every
localized \(R_c(L_{a,w})\), including at the good primes, and hence to the global
order. Thus \(t_B\) is a legal weight on \emph{every} such base. Local identification
just proved and the corner construction show that \(L_{a,w}^{\,t}\) runs over bases
for every marked sector of the full genus of \(L^m\), once each. In particular it is
unnecessary that the finer original atoms remain global atoms in all the patched
sectors.

The selected global group acts on these sectors at \(a\), because its local labels at
bad primes lie in the selected local groups and at good primes the orbit is a
singleton. It preserves every subset \(B\). Its arrows at \(m\) are the repetitions
of the corresponding transports at \(a\) in the sense
of~\eqref{ar-eq-16}--\eqref{ar-eq-17}. Indeed a rational reindexing at \(a\) repeats
to one at \(m\); the local matching at the two levels is equivalent by cancellation
with respect to the \(B\)-projectors. Build the marked configurations separately on
the \(L_{a,w}\), grouping all finer shadow atoms inside a common \(B\) when
repeating. Use~\eqref{ar-eq-16}--\eqref{ar-eq-17}, including forest changes, for this
fixed finite set of arrows. Taking the orbit set by the selected global group now
gives the full unmarked target genus.

This proves a finite construction even when new local or global permutations appear
after repetition. The varying data consist of~\eqref{ar-eq-18}, the indicators
\(t_B=1\) and the residues of the other \(t_B\) modulo fixed exponents attached to
the finitely many bases. All equalities, failed equalities and congruences can also
be treated by integer linear arithmetic if one wishes to discard infeasible patterns
in advance. This proof concerns the configuration as a diagram of finite sets with
labelled comparisons. Rational dimensions of course still grow with the repetition
numbers.
\end{proof}

\subsection{Exactly when the unmarked observation exists}
\label{ar-sec-7-4}

Let \(E_1\) be the equivalence relation of the global arrows on \(\mathcal S\). A
proposed observation is a profile on each marked sector \(w\) of the source. It may
be one common labelled profile if legal on all sectors. Require first that the
weights pass the atom test in every sector on which the observation is defined. For a
target specified to be one unmarked genus, require in addition that the images lie in
that genus. This means rational compatibility of the repeated ranks with the proposed
target and existence of an integral comparison at each bad prime after some allowed
local outer label. At a good prime a rationally compatible model has a standard local
comparison. At bad primes apply~\eqref{ar-eq-14}--\eqref{ar-eq-15} over the local
fields to the \emph{local} atoms and ranks, followed by local cancellation at the
minimal pair. Local atoms can refine the rational ones and are legitimate here
because the global projectors remain integral locally. This is a finite test.
Alternatively use the full target atlas of Section~\ref{ar-sec-7-3}.

Let \(E_m\) be equality after unmarked comparison of the repeated outputs on
\(\mathcal S\), as tested in Section~\ref{ar-sec-7-2}. The necessary and sufficient
condition for a map on source unmarked classes is
\begin{equation}\label{ar-eq-20}
 E_1\subseteq E_m .
\end{equation}
This is an effective criterion on the finite marked atlas, including all new global
labels. It follows directly by taking the quotient of the marked-source map. A
sufficient structural condition is transport of the profiles along all old global
arrows and all local identifications used in forming the source sectors. In that case
every old arrow can be corrected at its projectors and repeated, and the local target
tests follow as well. In the absence of invariance the class criterion
remains~\eqref{ar-eq-20}, since a new target arrow might supply a comparison. A
profile intended as an extra marking uses the subgroupoid carrying that marking.

When~\eqref{ar-eq-20} and the target tests hold, the realized image is \(\mathcal
S/E_m\). For a tuple of observed classes let \(\mathcal O_m\subseteq\mathcal S\) be
their individual inverse images, each either empty or one \(E_m\)-class. The complete
joint fibre is
\begin{equation}\label{ar-eq-21}
 \left(\bigcap_{m\in\mathcal F}\mathcal O_m\right)/E_1 ,
 \qquad
 \text{full recovery}\ \Longleftrightarrow\
 \bigcap_{m\in\mathcal F}E_m=E_1.
\end{equation}
Membership and reconstruction are given by the finite comparisons
and~\eqref{ar-eq-5}. If an observed class is not reached by any marked source, its
inverse image is empty. All tests in~\eqref{ar-eq-21} concern the source atlas even
when the different target genera have different numbers of sectors. They require a
single global outer label for each comparison. The labels for different observations
need not coincide.

\begin{example}[A new target permutation identifies distinct classes]\label{ar-new-permutation}
Let \(\mathcal O=\mathbb Z[\sqrt{-5}]\) in \(F=\mathbb Q(\sqrt{-5})\). The prime
ideal \(\mathfrak q=(2,1+\sqrt{-5})\) has index two and is nonprincipal, since
\(x^2+5y^2=2\) has no integer solution. Take two disjoint triangles with vertex ranks
\((1,1,1)\) and \((2,1,1)\) over \(F\). On a triangle of ranks \((r,1,1)\) use the
three bilinear lattices
\begin{equation}\label{p10-display-4-7}
 ((J^{-1})^r,\ J,\ \mathcal O^r),\qquad J=\mathcal O\ \text{or }\mathfrak q .
\end{equation}
Multiplication is integral. The two choices are locally identified by a change of
generator of the locally principal ideal \(J\). Compare the member with \(\mathfrak
q\) on just the first triangle with the one with \(\mathfrak q\) on just the second.
Before amplification the components cannot be swapped because their first ranks
differ. The one-dimensional middle-to-last edge carries \(\mathfrak q\) or \(\mathcal
O\), and no scalar times a field automorphism carries a nonprincipal ideal to a
principal one. Thus the two unmarked classes differ. Repeat only the first vertex of
the rank-one triangle twice. The two resulting networks are now identified by
swapping the triangles. The weight assignment is determined by the old ranks, so it
transports along all old rational and local arrows. The extra identification is real
and would be missed by reusing the source permutation group.
\end{example}

\subsection{The universal stable holonomy quotient}
\label{ar-sec-7-5}

\begin{theorem}[Stable holonomy]\label{ar-stable}
For every starting level the image of a uniform repetition
\(q\ge 2\) divisible by all \(\exp B_C\) is canonically
\(\mathcal H(L)\). This group is the colimit of the full marked
genera under repetition. In particular it detects equality after
some common legal amplification.
\end{theorem}
\begin{proof}
At every marked level,~\eqref{ar-eq-7} gives
\begin{equation}\label{p10-display-4-8}
 \mathcal H(L)= H/\delta_H(\Omega).
\end{equation}
Indeed the map \(\bar K\to\Omega\) is onto by definition, and its composition with
\(\delta_H\) is precisely the projection of \(\operatorname{pr}_T\bar K\) to \(H\).
Elements removed on passing to the effective action already act trivially by
translation on \(H\). By~\eqref{ar-eq-8} the same image occurs at every level.

Fix any \(q\ge2\) divisible by all the finite exponents \(\exp B_C\), with empty
product interpreted as one. From any level, repeat every block by \(q\). Each
untouched vertex coordinate is now replaced by \(q\nu_C\), each already stable one by
multiplication by \(q\). All become zero. The target action has zero shift on these
coordinates as well, so the image consists precisely of \(\Omega\)-classes of
\((h,0,\ldots,0)\). These are canonically indexed by \(\mathcal H(L)\). Every further
legal repetition keeps all these zeros and the same character orbit, hence is
injective on this image. Equality somewhere implies equality of holonomy
by~\eqref{ar-eq-7}--\eqref{ar-eq-8}, and equality of holonomy implies equality after
this one uniform repetition. This proves both implications without a choice of
section of the character quotient.

Regard the legal positive profiles as a directed set under coordinatewise
divisibility. Include the \emph{full marked genus} at each profile and the repetition
maps under divisibility. Then
\begin{equation}\label{ar-eq-22}
 \underset{m}{\operatorname{colim}}\ \operatorname{Gen}^{\#}(L^m)
 \ \simeq\ \mathcal H(L).
\end{equation}
The projection of each level to~\eqref{ar-eq-7} is surjective and is unchanged by
further repetition. Given two classes with the same projection, repeat them to a
common multiple. Adjust one representative by \(\Omega\) so that the
\(H\)-coordinates coincide. Now repeat every block a common number \(q\ge2\)
divisible by all \(\exp B_C\). Every vertex coordinate becomes zero in its stable
norm group. Thus the two images are equal. This proves~\eqref{ar-eq-22} and its
universal property for all compatible invariants of these class sets. Any family of
maps from the full levels to a fixed set compatible with all legal repetitions
factors uniquely through this quotient, since classes meeting at a higher level must
have equal images and each projection is surjective.
\end{proof}

\begin{remark}[Uniform repetition without markings]\label{ar-uniform-unmarked}
For unmarked \emph{uniform} repetition the same proof on~\eqref{ar-eq-13} gives the
colimit of the disjoint union of the groups \(H_{{\rm surv},w}\) modulo the global
affine transports from~\eqref{ar-eq-16}. Indeed uniform repetition preserves all
rational and local rank equalities, the local sectors correspond by
Section~\ref{ar-sec-3}, and the projected transporters on the topological quotients
are independent of the common repetition number. A general unmarked family need not
form such a directed diagram, since an extra target permutation may not preserve a
subsequent nonuniform choice of profiles.
Equations~\eqref{ar-eq-20}--\eqref{ar-eq-21} apply without presuming a directed
structure there.
To realize the entire unmarked colimit by one uniform repetition,
choose its multiplicity divisible by the norm exponents of every
atom in every local marking sector of the atlas. The exponents
from a single chosen sector need not suffice.
\end{remark}

\subsection{A single rank normalization for stable unmarked comparison}
\label{ar-sec-7-6}

There is a stronger criterion for the existential question about unmarked
comparisons. Consider a finite collection of marked genera, for instance the sectors
in~\eqref{ar-eq-13}. In the next theorem the weight on each integral block is free to
vary independently. Extra requirements tying weights on different blocks are treated
by~\eqref{ar-eq-14}--\eqref{ar-eq-21}.

\begin{theorem}[Stable unmarked comparison]\label{ar-stable-unmarked}
For every block \(C\) of every sector \(w\) put
\begin{equation}\label{ar-eq-28}
 d_C=\gcd_{v\in C}r_v,\qquad
 D=\operatorname{lcm}_{w,C}d_C,\qquad
 m^0_C=D/d_C,\qquad m^*_C=qD/d_C ,
\end{equation}
where \(q\ge2\) is divisible by every \(\exp B_C\) in these sectors. For two marked
classes \(x,y\) in sectors \(w,w'\), the following are equivalent.

\begin{enumerate}
\item There exist legal positive profiles \(m,n\), possibly different, for which the
amplified tensors are unmarked integrally isomorphic.
\item The unmarked tensors obtained with the prescribed profiles \(m^*(w)\) and
\(m^*(w')\) are integrally isomorphic.
\item Their stable holonomies are in the same orbit under the following finite
groupoid. Its objects are the sectors. An arrow \(w\to w'\) is a rational outer label
matching the supports, coefficients, integral blocks and \emph{primitive rank
vectors} \((r_v/d_C)_{v\in C}\), for which the two \(m^0\)-repeated base lattices
match locally with this label. It acts on the holonomy quotients by the projected
affine transport of~\eqref{ar-eq-16}.
\end{enumerate}

For two members of the same sector this also tests whether \emph{one common profile}
identifies them after forgetting the markings.
\end{theorem}

\begin{proof}
An actual comparison matches the integral blocks by~\eqref{ar-eq-14}. On each matched
pair \(C,C'\), taking the greatest common divisor of the rank equalities yields \(m_C
d_C=n_{C'}d_{C'}\). Dividing gives exactly the equality of primitive rank vectors.
In~\eqref{ar-eq-15} the two primitive repetition numbers are therefore
\begin{equation}\label{p10-display-4-9}
 a_C=d_{C'}/g,\quad b_{C'}=d_C/g,\qquad g=\gcd(d_C,d_{C'}).
\end{equation}
The residual repetition at \(m^0\) is \(D/\operatorname{lcm}(d_C,d_{C'})\). Local
cancellation to the primitive pair followed by this repetition gives all required
local comparisons at \(m^0\). Conversely the same local test at \(m^0\) implies the
primitive local test. Composition and inversion of the matched local comparisons at
\(m^0\) show that the outer labels form a finite groupoid. They act by the projected
affine transports, since the character translation is independent of further
repetition and changes of lift are killed in~\eqref{ar-eq-7}. Composition follows
from composing the rational transports on lattices. Thus every comparison in the
first assertion yields the third assertion.

Given an arrow in the third assertion, transport the class of \(x\) at \(m^0(w)\) to
the marked genus at \(m^0(w')\). By hypothesis this transported class and the
repeated class of \(y\) have equal stable holonomies. Uniform repetition by \(q\)
identifies them in that marked genus by Section~\ref{ar-sec-7-5}. The rational outer
transport itself repeats uniformly, which gives precisely the isomorphism in the
second assertion. The second assertion implies the first by construction. When
\(w=w'\) the two prescribed profiles agree, proving the last statement.
\end{proof}

For an unmarked source atlas the original rational comparisons
transport~\eqref{ar-eq-28}, since they preserve ranks and the corresponding integral
blocks. Thus the normalized output always defines a map on unmarked classes into a
disjoint union of unmarked genera. Its image identifies with the orbit set of the
finite groupoid on the disjoint union of the stable holonomy groups. Surjectivity
onto that orbit set follows from surjectivity onto each holonomy group. The orbit set
need not carry a group structure. If a \emph{single target genus} is required, the
extra test of Section~\ref{ar-sec-7-4} remains essential.

\begin{example}[Different target genera after rank normalization]\label{ar-different-genera}
Use three disjoint rational scalar-coefficient triangles of ranks
\((1,1,1),(2,1,1),(2,1,1)\). At the first and the output sites take the sublattice of
\(\mathbb Z\oplus\mathbb Z^2\oplus\mathbb Z^2\) in which the scalar agrees modulo six
with the first entry of the second component. At the middle-to-last site require the
first two entries of \(\mathbb Z^3\) to agree modulo six. These are integral for the
componentwise products. A second triple uses these same conditions modulo two, but
modulo three ties the first component to the third one in place of the second. This
is in the same unmarked genus by swapping the two equal-rank triangles at three only.
At the first colour the original blocks are \(\{1,2\},\{3\}\), whereas the second
triple has the single block \(\{1,2,3\}\). Indeed the adjoints are diagonal by
components, and acting by a characteristic projector on the all-ones vector forces
equal membership of each pair tied at any prime. These conditions also suffice. The
first-colour primitive ranks are \((1,2,1)\) and \((1,2,2)\) respectively. All other
primitive ranks are one. The normalized first input therefore has dimensions
\(4qD\cdot qD\) and \(5qD\cdot qD\), which differ. The two normalized triples do not
even have the same rational format. The theorem is a criterion for stable comparisons
of objects, and it does not postulate a directed system of arbitrary unmarked
observations with a fixed target genus.
\end{example}

%% file: 05-section.tex
\section{Effective arithmetic operations}
\label{ar-sec-8}

\begin{proposition}[Effectivity]\label{ar-effectivity}
For exact rational network input and rational bases of the site
lattices, the marked configurations, projected common stabilizers
at finite level, finite rank tests and comparison arrows on class
sets can all be computed by terminating procedures.
\end{proposition}
We give a termination argument. It claims no complexity bound. The input is the
rational network with its coefficient algebra given by exact arithmetic and the three
lattices by rational bases. Equivalently a rational identification with such a model
can be supplied. The procedure does not require finding an integral splitting of the
individual edges. The classical number-theoretic routines used below are arithmetic
of number fields and their completions, orders, ordinary and ray class groups with
signs, units, and the ideal classes of maximal orders in totally definite quaternion
algebras. An explicit alternative for the last step is given in
Section~\ref{ar-sec-8-4}. These are separate from the new computations of the actual
coupled stabilizer and transports.

\subsection{Algebraic preprocessing}
\label{ar-sec-8-1}

One may start with the rational Wedderburn decomposition and the local decompositions
at the finitely many bad primes. Here is also a route from structure constants. The
centre is computed by linear equations and decomposed by factoring a separating
element. In each simple component of degree \(d\) over its number field find the
index by the classical local-global index theorem for central simple algebras over
number fields. It is the least common multiple of the local indices. Only finitely
many primes enter. An integral order is obtained by clearing denominators in a basis
containing one. Outside the primes where that order fails to be locally free over the
centre or where its multiplication map to the endomorphisms via left and right
multiplication fails to be an isomorphism, it is Azumaya. Over a complete discrete
valuation ring with finite residue field an Azumaya algebra splits. Equivalently the
reduction is a central simple algebra over a finite field and hence split, and matrix
units lift. The excluded primes are obtained from finite lattice indices. Include all
real places.

At each local field the index is the minimal positive dimension of a right ideal
divided by \(d\). The possible dimensions can be tested by polynomial equations for a
subspace of the given dimension stable under a basis of right multiplications. One
possible classical decision procedure here is first-order decision for \(\mathbb
Q_p\) via quantifier elimination~\cite{Macintyre} and for real closed fields, using
coordinates to express finite extensions. With the global index known, rational
enumeration finds a minimal right ideal over the number field. Its endomorphisms
recover the division algebra and ordinary linear algebra recovers the matrix
presentation with the appropriate opposite convention. To test compatibility of two
candidate division coefficients over a prescribed field isomorphism, test whether
their tensor product with the opposite algebra splits and check the degrees. On
success an isomorphism is found by enumeration of exact field matrices. This also
gives the finite rational outer labels without an assumption about splitting of their
group extension.

For clarity, local coordinates can be taken to be algebraic over \(\mathbb Q\) inside
\(\mathbb Q_p\), recorded by isolating congruences. The local factorization of
polynomials with algebraic coefficients and the primitive idempotents of a finite
étale algebra have such coordinates. For matrix presentations of a local central
simple algebra one can enumerate full systems of matrix units of the known capacity
with such coordinates. Existence follows because the variety of full systems with
fixed equal corner ranks is smooth at any such system. Over a splitting field it is a
homogeneous space of a general linear group by the invertible commutant, and in
characteristic zero these groups are smooth. Near a smooth local point take étale
coordinates, approximate the free coordinates by algebraic ones and lift by the
implicit function theorem. The lifted coordinates are algebraic, since an étale fibre
is zero-dimensional locally. The same reasoning applies to the variety of
isomorphisms of two central simple algebras over a specified centre map, a torsor
under the projective unit group when nonempty. Thus exact lifts of the local outer
labels are available. Tests for isomorphisms of finite extensions of a local field
use roots of a primitive polynomial. Once the presentations are fixed all lattice
tests below can be done at finite precision.

The adjoint equations, \(E_c\), \(R_c\), all their central projectors and their
integral lifts are finite linear algebra, integral lattice arithmetic and the
nilpotent iteration of Section~\ref{ar-sec-2}. A maximal overorder of any order in a
rational semisimple algebra may be found by enumerating the finite interval up to its
trace dual, using the regular trace of left multiplication. Every overorder is
contained in that dual because the trace of left multiplication by each of its
elements is integral. The trace pairing is nondegenerate in characteristic zero. A
standard reference lattice at almost all primes now follows from the chosen matrix
presentations, maximal orders and the finite indices comparing the actual lattices
with their reference arrays. Include the primes of the trace-dual discrepancy. This
gives the finite exceptional sets used in Section~\ref{ar-sec-7}.

\subsection{A bounded local search for transporters and projected stabilizers}
\label{ar-sec-8-2}

Fix a prime and two triples to compare in one rational frame after a candidate local
outer lift. The remaining problem is to find marked \(g\) with \(gL=L'\). Decompose
the local coefficients and fix the standard array lattice \(M\) over the local
division maximal orders. Compute \(N_0\) so that every slot of both triples lies
between \(p^{N_0}M\) and \(p^{-N_0}M\). Thus all entries of the three site operators
and of their inverses are bounded as maps by \(p^{-2N_0}M\) on \(M\).

Write \(g=u(h,\lambda)\) where \(u\in N_p\), \(h\) denotes the semisimple diagonal
matrices in the rational model and \(\lambda\) the tree-normalized edge cocycle. On
each local connected component let \(\omega\) be the integral division valuation,
with \(\omega|_{F^\times}=d\,v_F\) for the local division degree \(d\). Set
\(A=2N_0\omega(p)\). Write \(a_v,b_v\) for the smallest and largest elementary
divisor exponents of the local matrix \(h_v\). The diagonal block of the site
operator at edge \(vw\) is exactly
\begin{equation}\label{p10-display-5-1}
 X\longmapsto\lambda_{vw}h_v Xh_w^{-1}.
\end{equation}
Indeed each incident radical action has zero diagonal between identical vertices, and
changing both endpoints cannot return the same edge. The same reasoning gives the
inverse diagonal block. Testing elementary matrices after integral row and column
reduction over the division valuation ring gives
\begin{equation}\label{ar-eq-23}
 a_v-b_w+\omega(\lambda_{vw})\ge -A,\qquad
 a_w-b_v-\omega(\lambda_{vw})\ge -A.
\end{equation}
The reduction used here follows by pivoting an entry of smallest valuation, clearing
its row and column by integral operations, and inducting. Thus \(b_v-a_v\le 2A\) at
every vertex and \(|a_v-a_w|\le A\) on every tree edge. Scale the whole component by
a common central element, which acts trivially, to put its root exponent in
\([0,d-1]\). Now every \(a_v,b_v\) has an explicit bound in terms of the tree length,
\(A,d\). Formula~\eqref{ar-eq-23} bounds the valuations of all the remaining
\(\lambda_{vw}\) and their inverses. These inequalities give effective bounds on
\(h_v,h_v^{-1}\) in any fixed coordinates.

The radical has an effective bound as well. Let \(R\) denote the representation on
the sum of the three sites. The matrices \(R(u)=R(g)R(h,\lambda)^{-1}\) are bounded
by the preceding estimates. The logarithm on this unipotent group is a polynomial of
bounded degree. The differential \(dR:\bigoplus J_c\to\operatorname{End}(\bigoplus
V_s)\) is injective. In fact \(dR(X)=0\) implies \(R(\exp X)=1\), and the action
kernel in~\eqref{ar-eq-4} intersects \(N_p\) trivially. In characteristic zero the
finite exponential and logarithm series satisfy \(\log R(u)=dR(\log u)\). This
follows directly by differentiating the one-parameter polynomial homomorphism
\(z\mapsto R(\exp(zX))\). Compute a linear left inverse to \(dR\) and apply it to
\(\log R(u)\). Exponentiating recovers a bound on all radical entries. This argument
handles any pattern of nonzero radical corners.

These are bounds on an actual transporter, modulo the common scalar centre only. To
turn them into a finite computation, choose additive coordinates on the radicals and
semisimple matrices. For the character part use Smith coordinates on \(H_1\), giving
independent local field units and powers of uniformizers in bounded ranges, together
with a finite list of roots of unity. The bounds on edge scalars imply bounds on
these independent coordinates since each is a fixed word in edge scalars. For a
matrix variable work in its bounded additive box, retaining just those matrices whose
inverses also lie in the computed box. This condition can be tested at finite
precision. Indeed, using a faithful regular matrix representation, a bound on the
inverse gives an upper bound on the determinant valuation. Discard determinants
exceeding that bound, and compute the inverse by cofactors on the remainder. Enlarge
all boxes by calculable fixed basis-change constants when necessary.

On the retained boxes the forward and inverse site operators are rational functions
whose denominators have bounded valuations. There is an effective congruence depth at
which the inclusions \(gL\subset L'\), \(g^{-1}L'\subset L\) are constant on every
residue box. To obtain it write the functions in the two lattice bases. If variables
have valuations at least \(-M_0\) and two values differ to depth \(n\), a monomial of
degree \(j\ge1\) changes to depth at least \(n-(j-1)M_0\), before its coefficient.
For inverses of denominators of valuation at most \(D_0\), subtract at most \(2D_0\)
from the depth of their differences. Applying these estimates to the finitely many
expressions and increasing \(n\) yields depth zero in all lattice entries. The
preliminary determinant and inverse bounds are handled by the same estimates,
checking the determinant bound first. The independent unit and torsion parameters are
enumerated directly. Thus no approximate solution of a nontrivial equation is
presumed to lift. The free coordinates give actual elements of \(G_p\) and the tested
conditions are open lattice conditions. A successful box supplies an exact
representative using its chosen free-coordinate lifts. Failure of every box proves
nonexistence.

The same argument at any higher desired precision computes the image of the
transporter in any of the open finite-level coset sets used below. This applies
equally to actual stabilizers \(L=L'\), to comparisons after a local outer label, and
to the local factors of the affine transports~\eqref{ar-eq-16}.

\subsection{Computing the character subgroup and the effective action}
\label{ar-sec-8-3}

At each bad prime choose a product \(V_p\) of sufficiently deep principal unit
subgroups in the free character coordinates, and the identity in the torsion
coordinates. Make it small enough for \(\lambda_t\) itself to preserve all three
lattices for \(t\in V_p\), by the same entry bounds. Then \(V_p\subseteq W_p\). To
compute \(W_p\) enumerate the finite quotient of unit characters by \(V_p\) and test
\(u\lambda_t\in K_p\) for some \(u\in N_p\) by the radical bound in
Section~\ref{ar-sec-8-2} with \(h=1\). Membership is independent of the
representative of \(tV_p\). Compactness in Section~\ref{ar-sec-4} proves that no
other characters need testing. At good primes \(W_p\) is the entire unit character
subgroup.

In fact even \(\operatorname{pr}_T\bar K\) is compact. For any \(u(h,\lambda)\in
K_p\) the same filtration as in Section~\ref{ar-sec-4} shows that \(R(h,\lambda)\)
has the characteristic polynomial of the original lattice automorphism. Every
eigenvalue is therefore a local unit. On each individual edge over a local centre
\(F\), taking the determinant after splitting the division algebra gives
\begin{equation}\label{p10-display-5-2}
 v_F(\lambda_{vw})+
 \frac{v_F(\operatorname{nrd}h_v)}{s_v}
 -\frac{v_F(\operatorname{nrd}h_w)}{s_w}=0 ,
\end{equation}
where \(s_v\) denotes the degree of the simple algebra at \(v\) over \(F\). Indeed
the determinant on the split rectangle is
\begin{equation}\label{p10-display-5-3}
 \lambda^{s_vs_w}\det(h_v)^{s_w}\det(h_w)^{-s_v}.
\end{equation}
The tree forces the two vertex
terms to agree throughout each component, hence all \(\lambda\)'s are units. The
projection contains the open subgroup \(W\) and so is closed. This proves compactness
and finiteness of \(\operatorname{pr}_T\bar K/W\).

Let \(Z_{\rm diag}\) be one common multiplicative centre per local connected
component acting on all its vertices. For the projected stabilizer compute finitely
many representatives of
\begin{equation}\label{ar-eq-24}
 \bar K_p\,/\,
 \bigl(Z_{{\rm diag},p}\,(\prod_C U_{C,p})\,V_p\bigr).
\end{equation}
The central group here is the kernel in the tensor representation, viewed in \(\bar
G_p\). After normalizing it as in~\eqref{ar-eq-23}, refine the residue boxes enough
that two semisimple representatives \(h,h'\) in the same box have \(h^{-1}h'\in\prod
U_{C,p}\). For example take a maximal overorder \(M_C\) and choose \(l\ge1\) with
\(p^l M_{C,p}\subseteq R_{C,p}\). The subgroup \(1+p^l M_{C,p}\) lies in \(U_{C,p}\),
and the inverse bounds in~\eqref{ar-eq-23} give a sufficient depth. Refine the
character boxes likewise for \(V_p\). The accepted boxes project to a finite covering
list for~\eqref{ar-eq-24}. Repetition in this list causes no problem. Together with
the indicated exact denominator subgroup it describes the whole projected stabilizer.
At good primes all local division factors of the coefficient are split,
\(d=1,N_0=0\). Equations~\eqref{ar-eq-23} give \(a_v=b_v=0\) after central
normalization and all characters units, so~\eqref{ar-eq-24} is trivial with
\(V_p=W_p\).

The common scalar ideles themselves act through a computable finite quotient. All
rational common scalars act trivially on the class sets because they are central. At
every bad prime the common central units sufficiently close to one lie in \(\prod
U_{C,p}\), and at every good prime all unit scalars do. Consequently ordinary ray
class groups of the component centres give a finite covering list for their action.
Combine their representatives with the finitely many local lists~\eqref{ar-eq-24},
inserted at their respective primes. Computing the permutations they induce on the
class sets in Section~\ref{ar-sec-8-4} and on \(H\) gives \(\Omega\) by finite
permutation-group generation. In particular this does not assume the covering
stabilizer is compact. The image of its character translation is exactly
\(\operatorname{pr}_T\bar K\) modulo \(W T(\mathbb Q)\), since the action on \(H\) is
by that translation. Passage to the effective permutation group cannot remove a
nonzero translation.

For \(H\) use the product of the \(V_p\) above with the full good unit subgroups. The
free coordinates give ordinary ray classes, the torsion coordinates give finite
products at bad primes modulo the rational roots, and the computed finite subgroup
\(W/\prod V_p\) imposes any additional coupled relations. Equation~\eqref{ar-eq-7}
follows by quotienting by the computed translations. All these computations allow an
actual idele representative of each class.

\subsection{Rank-one classes of a coupled order}
\label{ar-sec-8-4}

Let \(R=R_C\subset A=A_C\), choose a maximal overorder \(M=\prod_i M_i\) and a
product \(U^0=\prod_i U_i^0\subseteq \widehat R^\times\) normal in \(\widehat
M^\times\). Take full maximal units at good primes and \(1+p^l M_p\) at the remaining
primes with \(l\) as in Section~\ref{ar-sec-8-3}. The class set at \(U^0\) is the
product of the class sets for the simple factors. Taking the right quotient by the
finite group \(\widehat R^\times/U^0\) then gives exactly \(X_C\). This last quotient
preserves every coupling in the order. The finite group itself is computed in the
residue rings of \(M\) by testing membership of a unit and its inverse in \(R\).

The norm subgroup of \(U^0\) contains an effectively known product of deep central
congruence units. Indeed scalar units in \(1+p^l\mathcal O_F\) have norms their
\(s\)-th powers for a factor of degree \(s\). Every \(1+p^k\mathcal O_F\) with \(k\)
large enough consists of such powers by Hensel's lemma applied at one, for example
\(k>2v_p(s)+l\) in the \(p\)-power filtration. Thus norm images of \(U^0\) and
\(\widehat R^\times\) are computed by reduction to finite precision and the reduced
norm polynomial. At good primes maximal units have all unit norms. Ordinary signed
ray class arithmetic and the real sign restriction of Hasse--Schilling--Maass now
give~\eqref{ar-eq-9} and the analogous norm quotients at \(U^0\).

For a field factor the class set at \(U_i^0\) is its ordinary idele quotient. For a
noncommutative simple factor whose norm-one group has a noncompact archimedean factor
use strong approximation as in~\eqref{ar-eq-10}, now at \(U_i^0\). The norm classes
admit effective adelic representatives by prescribing the norms only modulo the
calculated open level and valuations. Finite-place norm surjectivity and density in
the open preimages justify a terminating search. The only remaining simple factors
are totally definite quaternion algebras over totally real fields. Their
maximal-order ideal-class algorithms are classical~\cite{Voight}. For completeness
the following finite, possibly inefficient, procedure suffices here.

Let \(A_i\) be totally definite quaternionic over \(F\), \(f=[F:\mathbb Q]\), \(M_i\)
a maximal order, and \(Q(x)=\operatorname{Tr}_{F/\mathbb Q}\operatorname{nrd}(x)\), a
positive definite form on dimension \(4f\). For a full fractional right ideal \(I\),
Minkowski's convex body theorem in the Euclidean norm \(Q^{1/2}\) gives \(0\ne x\in
I\) with
\begin{equation}\label{p10-display-5-4}
 Q(x)\le c_f\,\operatorname{vol}(I)^{1/(2f)} ,
\end{equation}
with an explicit constant, for example \(c_f=16f\) by using a cube in orthonormal
coordinates. Then \(xM_i\subset I\) and
\begin{equation}\label{p10-display-5-5}
 [I:xM_i]=
 \frac{|N_{F/\mathbb Q}(\operatorname{nrd}x)|^2\operatorname{vol}(M_i)}
      {\operatorname{vol}(I)}
 \le (c_f/f)^{2f}\operatorname{vol}(M_i).
\end{equation}
The determinant equality is the determinant of left multiplication on the quaternion
algebra. The inequality follows by the arithmetic-geometric mean at the real places.
Consequently each class contains an over-lattice \(x^{-1}I\supset M_i\) of explicitly
bounded additive index. Enumerate those finitely many lattices and test right
stability. Full local right ideals of a maximal local order are principal by division
valuation reduction and matrix units, so each such lattice provides a locally
principal class. Local generators can be found by testing all linear combinations of
an integral lattice basis modulo \(p\) and applying Nakayama, or by search and exact
lattice equality.

To compare \(I,J\), compute the fractional norm ideals generated by their reduced
norms, using the quaternion norm quadratic form on a lattice basis and its pairwise
polarizations. A necessary condition for \(xI=J\) is that their ratio be principal,
say \((\beta)\). Then \(\operatorname{nrd}x=\beta u\) for a unit \(u\) of \(F\).
Multiplying \(x\) by a central unit preserves the equality and changes its norm by a
unit square. Use finitely many unit representatives modulo squares. For each
admissible positive \(\beta u\), enumerate \(x\) in the full colon lattice
\(\{z:zI\subseteq J\}\) with \(Q(x)=\operatorname{Tr}(\beta u)\), a finite
positive-definite enumeration. Test \(xI=J\) directly. This both decides equality and
supplies a transporter. With \(J=I\) this computes the left order units modulo
central units and hence their finite congruence images using also the centre unit
generators.

Finally for a maximal-order adelic representative \(g_i\), the classes above it at \(U_i^0\) are
\begin{equation}\label{p10-display-5-6}
 \bigl(g_i^{-1} A_i^\times g_i\cap\widehat M_i^\times\bigr)
       \backslash \widehat M_i^\times/U_i^0 .
\end{equation}
The left group is the conjugated unit group of the left order of the corresponding
right ideal. Its finite image was computed in the preceding paragraph. This computes
the exceptional class sets at the required levels and recognizes the class of any
given representative, using the transporter to its maximal-order representative
first. Together with the finite quotient by \(\widehat R^\times/U^0\) it computes all
class sets, norm maps, stabilizer permutations and affine transports used above. No
general lattice-isomorphism algorithm restricted to split semisimple quotients is
invoked for division-algebra factors.

\subsection{Reconstruction and certificates}
\label{ar-sec-8-5}

Patch a finite list of local lattices by rational intersection after clearing
denominators, implemented by congruences in finite abelian groups. The result has the
prescribed localizations. To reconstruct a comparison once the finite certificate has
proved its existence, rational enumeration of matrices in the covering rational group
in the fixed outer label and direct testing of the three lattice equalities is a
terminating procedure. One may instead use the number-theoretic transporters when
available. The numerical example below is self-contained and invokes none of the
general-purpose algebraic decision routines.

%% file: 06-section.tex
\section{Repetitions inside an intrinsic vertex}
\label{ncf-section}

The intrinsic profiles repeat each reduced vertex as a whole.
A displayed network can also distinguish summands inside such a
vertex, for example the two summands in
Example~\ref{int-noncentral-example}. We give a finite comparison
procedure for this additional data. The comparison group changes
when the data are forgotten.

\subsection{Which parts of a displayed frame are needed?}

Work first on the concise tensor. In one colour let $(p_i)$ be a
specified finite orthogonal partition of $1$ in $S_c$ by rational
idempotents. An original vertex gives such a projector after
transport to the reduced tensor. It may combine several split
vertices and may cut across a merged one. Set
\begin{equation}\label{p10-display-6-1}
 \mathcal B_c=\{D:\textstyle\sum_{i\in D}p_i\in E_c\}.
\end{equation}
This is a Boolean algebra by taking products and complements.
For its atoms $b$ put $e_b=\sum_{i\in b}p_i$. The $e_b$ are
integral and need not be central even modulo $J_c$.
A positive tuple $(m_i)$ is legal in this displayed frame exactly
when it is constant on every $b$. Indeed the partial copy units force
the threshold sums $\sum_{m_i\ge t}p_i$ to be integral. These sums
are integral precisely under the asserted condition. Conversely write
$m_b$ for the common value on $b$. On each site the forced lattice is
\begin{equation}\label{ncf-lattice}
 L^m_{cd}=\bigoplus_{b\text{ in }c,\ b'\text{ in }d}
       \operatorname{Mat}_{m_b,m_{b'}}(e_b L_{cd} e_{b'}).
\end{equation}
The proof by extracting and inserting each copy slice in
Section~\ref{ar-sec-2} uses only orthogonality, integrality and
balancing, all of which hold here. In particular this test covers all
positive profiles on the displayed vertices. Given just a finite list
of legal profiles in one display, the common refinement of their
threshold partitions is also integral. More generally commuting
systems of integral idempotents admit their common refinement by
products.

There is a distinction between transporting a partition and using
the same matrices on every presentation. A fixed rational threshold
projector works on every marked rational translate precisely when it
is integral at the reference object and central in $S_c$. Indeed, if
$e$ is noncentral, take a nonzero $z$ in $eS_c(1-e)$ or $(1-e)S_ce$.
Then $z^2=0$ and conjugating by $1+tz$ produces $e\pm tz$. These
cannot all lie in the lattice $E_c$ for $t\in\mathbb Q$. Conversely
a central idempotent is determined by its image modulo the radical,
since commuting idempotents with nilpotent difference coincide.
Every marked comparison fixes this image, hence fixes the idempotent.
The same argument proves sufficiency throughout the marked genus
by localization.

From now on retain an ordered integral partition $e=(e_b)$ in each
colour. Comparisons fix the intrinsic marking and intertwine every
$e_b$. At the target retain the projector $e_b^{[m]}$ onto the
\emph{sum} of the $m_b$ copies. Requiring a comparison to preserve
each individual copy is a stronger condition.

\begin{theorem}[Arithmetic descent with a fixed partition]
\label{ncf-theorem}
Write $\bar e_b$ for the image of $e_b$ in $A_c$. Put
\begin{equation}\label{p10-display-6-2}
 S_{cb}=e_bS_ce_b,\quad E_{cb}=e_bE_ce_b,\quad
 A_{cb}=\bar e_b A_c\bar e_b,\quad R_{cb}=\bar e_b R_c\bar e_b .
\end{equation}
Let $d_{vb}$ be the division-space rank of $\bar e_b$ at $v$.
The underlying amplified support is the same reduced support with ranks
\begin{equation}\label{ncf-rank}
 r_v(m)=\sum_b m_b d_{vb}.
\end{equation}
The marked framed genera at all positive $(m_b)$ have the finite
configuration of Theorem~\ref{ar-configuration}, with one coordinate
for each pair $(c,b)$ formed from $R_{cb}\subset A_{cb}$ and with the
actual simultaneous stabilizer preserving $e$. The character group
$T$ and the common scalar kernel are those of the original reduced
support. The rule at $(c,b)$ is retention for $m_b=1$ and
$m_b\nu_{cb}$ for $m_b>1$.
\end{theorem}
\begin{proof}
Choose rational bases at the vertices to make the shadows standard
coordinate projectors. The radical conjugacy formula then aligns the
actual lifts with these projectors. Transport the lattices along with
this change. Now the tree scalar section commutes with all $e_b$.
The sum of the dimensions in the displayed blocks proves
\eqref{ncf-rank}. All these ranks are positive, so neither the
incidence nor the reduced link types change.

In the aligned frame the centralizer of the partition in $S_c$ is
$S_c^e=\prod_b S_{cb}$. The integral centralizer is $\prod_b E_{cb}$.
Sandwiching lifts proves that its image is $\prod_b R_{cb}$.
The radical of $S_{cb}$ is $e_bJ_c e_b$ since this ideal is
nilpotent and its quotient $A_{cb}$ is semisimple. The full marked
framed group is covered by
\begin{equation}\label{p10-display-6-3}
 G_e=\left(\prod_{c,b} S_{cb}^{\times}\right)\rtimes T .
\end{equation}
Indeed the other colours and the chosen scalar section already
commute with the partition in colour $c$, so the remaining factor
must centralize it. Conversely these centralizers act by framed
isomorphisms. The common scalar kernel of \eqref{int-inner} is
contained in this subgroup and remains the entire kernel.

Let $K_e=K\cap G_e(\mathbb A_f)$ in the aligned coordinates.
Projecting through the radicals gives
\begin{equation}\label{ncf-stabilizers}
 \bar K_e=\bar K\cap\bar G_e(\mathbb A_f),\qquad
 \bar K_{e^{[m]}}=
 \left(\prod_{c,b}\operatorname{GL}_{m_b}(\widehat R_{cb})\right)
                  \rho_m(\bar K_e).
\end{equation}
For the first equality, a lift of an element on the right conjugates
each $e_b$ to an integral idempotent with the same shadow. Correct all
these conjugates by integral radical units, leaving the projection
unchanged. For the second equality, the full amplified adjoint has
$(b,b')$ block
$\operatorname{Mat}_{m_b,m_{b'}}(e_b S_c e_{b'})$, and likewise
integrally. The proof of \eqref{ar-eq-2} by the balance test on
individual copy entries gives this before imposing any centrality.
The centralizer of the retained sum projectors therefore has factors
$\operatorname{Mat}_{m_b}(S_{cb})$ and, integrally,
$\operatorname{Mat}_{m_b}(E_{cb})$. Repeat any framed stabilizer
blockwise for one inclusion. Conversely straighten the transported
matrix units by integral units of these semilocal matrix rings at
each finite prime. The corrected element commutes with the copy
systems and restricts to a framed stabilizer in the first corners.
This proves the second equality exactly as in \eqref{ar-eq-8}.

The radical groups of the corners again have dense rational points
at the finite places. Thus \eqref{ar-eq-5} applies to $G_e,K_e$.
Using \eqref{ar-eq-9}--\eqref{ar-eq-10} on each $R_{cb}$ finishes
the classification, including any unstable norm fibres. For the
bounded local search one uses the same operator bounds, restricting
the radical and diagonal variables to their block centralizers,
which are linear conditions in the aligned bases. This proves
effectivity. Although the covering character group is unchanged,
the stabilizer used for its permanent quotient is the framed one.
\end{proof}

\subsection{Enumerating integral frame choices}

\begin{lemma}\label{ncf-density}
For a rational partition in a product
$A=\prod_v\operatorname{Mat}_{r_v}(D_v)$ write $H_0$ for the unit
group of its centralizer. For every $t\in A_f^\times$ there exists
$h\in H_0(\mathbb A_f)$ such that $t h^{-1}$ belongs to the closure
of the rational points of
$\prod_{r_v>1}\operatorname{SL}_{r_v}(D_v)$, with identity in the
remaining factors.
\end{lemma}
\begin{proof}
At $r_v=1$ take $h_v=t_v$ since the partition there is trivial.
At each finite place of a factor with $r_v>1$ use one nonzero
diagonal block of the partition to match the reduced norm of $t_v$.
Indeed, in local matrix coordinates over a division algebra,
Gaussian elimination writes the norm as the reduced norm of one
division-algebra element, which can be put in that block with ones
elsewhere on the diagonal. At almost all places the algebra splits
and the determinant is a unit, giving an integral choice. Now apply
strong approximation as in \eqref{ar-eq-10} to the remaining
norm-one components. Here $r_v>1$ ensures isotropy even for
totally definite quaternion coefficients.
\end{proof}

\begin{lemma}\label{ncf-enum}
At a fixed integral tensor, ordered complete systems of integral
adjoint idempotents with prescribed ranks $d_{vb}$ can be enumerated
effectively up to integral adjoint-unit conjugacy. Every tuple of
local types compatible with those ranks occurs globally.
\end{lemma}
\begin{proof}
Fix a colour, suppress $c$, and use $R\subset A=S/J$ for its
projected order and semisimple algebra. Unit lifting and conjugacy
of ordered lifts through $E\cap J$ reduce the problem to
$R^\times$-conjugacy in $R$. Equivalently the data are the isomorphism
types of the right summands $\bar e_bR$ of $R_R$. An ordered collection
of isomorphisms of the summands adds to an automorphism of $R_R$,
hence to left multiplication by a unit. Conversely a unit conjugating
the projections gives these isomorphisms.

Here is a direct finite computation of the global direct-sum condition.
Check that the prescribed ranks are nonnegative and sum to the
ambient rank at every simple factor. Fix standard rational projectors
$(f_b)$ of these ranks, set $U=\widehat R^\times$, and write $H_0$
for the unit group of the semisimple centralizer $\prod_b f_b A f_b$.
Locally list representatives $t_p\in A_p^\times$ such that
$(t_pf_bt_p^{-1})_b$ runs through the $R_p^\times$-orbits of integral
systems. There is one orbit at every good prime, where the order is
a product of full matrix orders and the standard $f_b$ are integral.

For the local list use $R_p/\operatorname{Jac}(R_p)$, computable
from $R_p/pR_p$. Its simple factors are matrix rings over finite
fields. Ordered partitions are classified there by the ranks in each
factor. They lift through the complete order because a power of its
Jacobson radical lies in $pR_p$. The polynomial correction for an
idempotent converges, and one continues in complementary corners.
Units lift, and two lifts of the same system are conjugate by the
sum-of-products formula, now a unit modulo the Jacobson radical.
On each local simple factor the reduced trace of an idempotent
is its local division-space rank times the local division degree.
Thus a finite precision distinguishes all possible ranks.
Multiply each prescribed global rank by the matrix capacity of
the corresponding localized division algebra before this check.
For each matching choice an exact $t_p$
can be found by dense search. Rational conjugacy over the local
algebra follows from these ranks, and membership in the specified
residue classes of $R_p$ is open.

For each resulting adelic tuple $t$, put
$U_t=H_0(\mathbb A_f)\cap t^{-1}Ut$.
The required classes of systems of this local type are the fibre over
the identity of
\begin{equation}\label{ncf-fibre}
 H_0(\mathbb Q)\backslash H_0(\mathbb A_f)/U_t
 \longrightarrow A^\times\backslash A_f^\times/U,
 \qquad [h]\longmapsto [h t^{-1}].
\end{equation}
Here $A_f=A\otimes\mathbb A_f$. Indeed the identity condition is
equivalent to $g=u t h^{-1}\in A^\times$ for some $u\in U$.
The required global system is $(gf_bg^{-1})_b$. Conversely every
global system of this type admits such a rational conjugator $g$.
Two choices $g,g'$ give conjugate systems exactly when
$g'=r g b$ with $r\in R^\times$ and $b\in H_0(\mathbb Q)$.
Substituting the two expressions in terms of $t$ gives exactly the
double-coset equivalence on $h$, using $A^\times\cap U=R^\times$.
Finally $U_t$ is the completed unit group of the order obtained by
intersecting $\prod_b f_b A f_b$ with $t^{-1}\widehat R t$.
In module terms, put $P_b=f_b A\cap f_b t^{-1}\widehat R$.
Its completions are projective summands up to isomorphism, by
left multiplication by $t$. The order just obtained is
$\prod_b\operatorname{End}_R(P_b)$, by computing the endomorphisms
in $f_b A f_b$ after completion. For $h=(h_b)$ the corresponding
local summands $h_b\widehat P_b$ have direct sum
$h t^{-1}\widehat R$. Its patched lattice is isomorphic to $R_R$
precisely in the identity fibre of \eqref{ncf-fibre}.
Thus both class sets and the map in \eqref{ncf-fibre} are computable
by Section~\ref{ar-sec-8-4}. A successful class supplies $g$ by
rational enumeration and the exact membership test.
In fact the identity fibre is nonempty for every listed $t$.
Apply Lemma~\ref{ncf-density} and choose a rational point in
the open neighbourhood $U t h^{-1}$ of $t h^{-1}$.
\end{proof}

\subsection{Forgetting the partitions}

\begin{theorem}[Finite families with extra frames]\label{ncf-compare}
For any prescribed finite family of framed repetitions one can
decide equivalence of the outputs after forgetting the frames,
decide whether the observations descend to the underlying source
classes, and compute their full joint fibres. The frame choices
may be supplied literally, or allowed to range over integral
partitions of prescribed ranks. For a simultaneous displayed
decomposition use its common refinement. For independently chosen
partitions one may retain the separate choices at each observation,
without additional simultaneous conjugacy constraints.
\end{theorem}
\begin{proof}
At every specified format first construct the framed classes by
Theorem~\ref{ncf-theorem}. Then pass to the full marked genus of
the underlying tensor at ranks \eqref{ncf-rank}. In the aligned
coordinates this map is induced by the block-diagonal inclusions
on the vertex groups and the identity on $T$. It is well defined
on the actual double quotients by the inclusion of the framed
stabilizer in the full stabilizer. Projection through the radicals
commutes with it by the corner calculation above.

This forgetful map on the \emph{whole} marked genera is surjective.
Given a projected representative $(t,\chi)$, apply
Lemma~\ref{ncf-density} at the actual vertex ranks in each colour.
The quotient $(t,\chi)(h,\chi)^{-1}=(t h^{-1},1)$ is in the
closure of the rational marked group. The open set
$(t,\chi)\bar K(h,\chi)^{-1}$ thus contains a rational point,
where $\bar K$ is the full projected stabilizer at this level.
This proves that $(h,\chi)$ represents the required class.
Surjectivity here concerns all framed classes at the level, without
restricting to the image of a previous amplification. Injectivity
can fail. The two ordered splittings in
Example~\ref{int-noncentral-example} are locally interchangeable by
choosing local generators, while a global framed comparison would
identify their unequal amplified outputs.

For comparisons between two resulting
tensors first match the full rational supports and then apply the
local and global comparisons of Sections~\ref{ar-sec-7-1} and
\ref{ar-sec-7-4} at the actual ranks. In particular, the target
comparison can mix summands of the former frames.

Use the finite list of underlying source classes and the chosen
decorations. When all integral choices of a given type are allowed,
apply Lemma~\ref{ncf-enum} at each source representative. Conjugacy
by an integral adjoint unit gives an isomorphism of the decorated
objects and repeats to one of the outputs. Thus a single representative
per such orbit suffices. If several observations use one common
partition, conjugate that partition once for all of them. If choices
commute with prescribed marginal ranks only, enumerate the
nonnegative common-refinement rank tables with those margins,
omitting zero parts. If choices
are independent, take the product of their lists over each source
class. This procedure compares outputs. It does not identify two
tuples of noncommuting partitions up to simultaneous conjugacy.

Denote the resulting finite set by $D$. Let $E_0$ be equality of
underlying source classes on $D$, and $E_j$ equality of the underlying
outputs at observation $j$ by the full comparison just described.
Check that every intended source class is represented. If a single
target genus is required, also check its rational and local types for
all outputs. Then descent is equivalent to $E_0\subseteq E_j$ for
every $j$. For specified underlying target classes $y_j$, the joint
fibre on the source classes is
\begin{equation}\label{p10-display-6-4}
 \{x\in D:\text{the output of }x\text{ at }j
                 \text{ is isomorphic to }y_j\text{ for every }j\}/E_0 .
\end{equation}
Indeed the descent test says precisely that each equality test is
constant on the $E_0$-classes. Full recovery is equivalent to
$\bigcap_j E_j=E_0$. Each surviving tuple reconstructs actual integral
lattices and comparisons by the preceding constructions.
\end{proof}

The finite configuration for a fixed retained partition works for
all its multiplicities. The last theorem compares any specified finite
family after forgetting partitions. It does not replace the full
unframed target calculation by a repeated-norm rule on the old vertex.
In particular \eqref{ncf-rank} can be a sum of independently weighted
ranks inside one simple factor. The rank ratios for intrinsic profiles
do not by themselves describe these comparisons.

If unused edges are retained in a displayed frame, perform the
threshold test on the actual three lattices before removing their
null spaces. The endpoint projectors preserve the null spaces by
balancing. They split each slot into integral corners, and the null
lattice in each corner is saturated. Choose a splitting there.
The form factors through the resulting concise quotients, and the
corner null ranks multiply by $m_bm_{b'}$. After forgetting all
projectors only their three total ranks remain. Thus the same finite
family comparison applies with these additional dimensions. A part
with zero image on the concise quotient contributes only its null
dimensions and is omitted from the concise configuration.

%% file: 07-section.tex
\section{Actual comparison arrows and coherent descent}
\label{sec:actual-arrows}

The finite configurations classify objects and comparisons up to
isomorphism. Coherence is a condition on the comparisons themselves.
We give its exact arithmetic formulation, including the distinction
between a legal operation on classes and one on a framed groupoid.

Choose representatives $L_x$ of the finitely many classes in a marked
atlas. Let $\widetilde G(\mathbb Q)$ be the actual rational tensor
isomorphism group, allowing the chosen outer labels, and let
$G^\#(\mathbb Q)$ be its marked subgroup. Define
\begin{equation}\label{p10-display-7-1}
 \operatorname{Iso}_{\gamma}(x,y)=
 \{a\in\widetilde G(\mathbb Q):aL_x=L_y,
                                     \operatorname{label}(a)=\gamma\}.
\end{equation}
The equality here means equality on all three site lattices. These
sets, with ordinary composition of rational site matrices, give an
arithmetic groupoid. They are independent up to equivalence of the
chosen representatives. If an arrow set is nonempty, either of its
marked endpoint automorphism groups acts simply transitively after fixing
one arrow. The finite comparison construction decides nonemptiness
and gives a way to reconstruct such an arrow. It does not discard the
arithmetic automorphisms of the endpoints.

In adelic coordinates the same arrow is a rational element $a$ for
which $a g_x\widehat L_w=g_y\widehat L_{w'}$, for the respective
local marking sectors $w,w'$. Thus it is an intersection of a rational
comparison coset with the product of the actual local transporter
sets. This description proves that a separate choice of a successful
outer label at each prime does not give a global arrow. One rational
label and one rational comparison must work at every prime.

\begin{proposition}[The arithmetic coherence criterion]
\label{prop:actual-coherence}
Let $\Gamma$ be a finite subgroup of the allowed rational outer
labels, and suppose that every $\gamma\in\Gamma$ fixes the marked
class of $L_x$. Then the group of its integral comparisons fits into
an exact sequence
\begin{equation}\label{eq:actual-extension}
 1\longrightarrow\operatorname{Aut}^{\#}_{\mathbb Z}(L_x)
 \longrightarrow\mathcal A_x
 \longrightarrow\Gamma\longrightarrow1,
\end{equation}
where
\begin{equation}\label{p10-display-7-2}
 \mathcal A_x=\{a\in\widetilde G(\mathbb Q):aL_x=L_x,
                                    \operatorname{label}(a)\in\Gamma\}.
\end{equation}
Integral comparisons realizing $\Gamma$ can be chosen compatibly
with multiplication if and only if this extension splits.
\end{proposition}
\begin{proof}
The kernel consists exactly of integral marked automorphisms.
For surjectivity choose a rational lift of $\gamma$ and compose it
with the marked integral comparison supplied by equality of the two
marked classes. This gives an element of $\mathcal A_x$ with the
desired label. A compatible family is precisely a homomorphism
$\Gamma\to\mathcal A_x$ right-inverse to the projection.
\end{proof}

There is also an explicit choice test. Choose integral lifts
$b_\gamma$ with $b_1=1$ and put
\begin{equation}\label{p10-display-7-3}
 c_{\gamma,\delta}=b_\gamma b_\delta b_{\gamma\delta}^{-1}
                      \in\operatorname{Aut}^{\#}_{\mathbb Z}(L_x).
\end{equation}
Writing $b'_\gamma=u_\gamma b_\gamma$, coherence is equivalent to
\begin{equation}\label{eq:actual-defect}
 u_\gamma\,\operatorname{Ad}(b_\gamma)(u_\delta)\,
 c_{\gamma,\delta}\,u_{\gamma\delta}^{-1}=1
                     \quad(\gamma,\delta\in\Gamma).
\end{equation}
This follows by multiplying the two proposed lifts. It proves both
directions of the criterion without assuming that the automorphism
kernel is abelian. When a strict rational reference action has been
specified, the same equation is the usual twisted cocycle equation
in the rational marked group relative to that action, with lattice
preservation imposed separately. A rational reference action need
not normalize the integral automorphism kernel. For descent along an additionally specified
base change, effectivity requires the corresponding base descent
hypotheses; the criterion here concerns actual integral comparison
arrows and their multiplication.

For a decorated model retain the integral block projectors and
require arrows to intertwine them and match the chosen copy numbers
on corresponding blocks. Repeating the corner maps then
defines a functor: the identities and composition laws follow
entry by entry from matrix contraction. It therefore carries an
actual coherent family to a coherent amplified family. Without these
projectors, central shadow preservation only permits an individual
integral radical correction for each arrow. Those corrections have
not been chosen compatibly with composition. Legal amplification on
coarse marked classes consequently gives no automatic section of
\eqref{eq:actual-extension}.

Conversely, suppose a coherent family has been specified after some
observations. To reconstruct a coherent family at the source, retain
the actual source arrow sets and require the recovered arrows to
map to the prescribed target arrows, using the decorated repetition
functors. Existence is exactly nonemptiness of these simultaneous
arrow fibres together with \eqref{eq:actual-defect}. Necessity follows
by applying the functors; sufficiency follows by composition in the
arithmetic groupoid. This is the complete replacement for testing
only the corresponding finite permutations of isomorphism classes.

\begin{proposition}[A class operation without an extension to all arrows]
\label{prop:no-arrow-functor}
There is a legal intrinsic amplification for which no functor on all
integral comparison arrows extends the prescribed entrywise
repetition on arrows preserving the chosen integral block projectors.
\end{proposition}
\begin{proof}
Take $I=K=\{1,2,3\}$, $J=\{b\}$ and faces $(i,b,k)$ with
$i+k\le4$, over $\mathbb Q$. Write the two inputs as $x,y$ and the
output as $(z_{ik})_{i+k\le4}$. Use the lattices
\begin{equation}\label{p10-display-7-4}
 X=\{x\in\mathbb Z^3:x_1\equiv x_3\pmod2\},\quad
 Y=2\mathbb Z\oplus\mathbb Z\oplus\mathbb Z,\quad
 Z=\{z\in\mathbb Z^6:z_{31}\in2\mathbb Z\}.
\end{equation}
They are compatible since $x_3y_1$ is even. The balance equations
give the lower triangular algebra as the first adjoint. Preservation
of $X,Z$ gives its integral order
\begin{equation}\label{p10-display-7-5}
 E_I=\left\{g\in\operatorname{Mat}_3(\mathbb Z):g\text{ lower triangular},
       \ g_{31},g_{32}\in2\mathbb Z,\quad
       g_{11}\equiv g_{33}\pmod2\right\}.
\end{equation}
On the first output column the lattice is
$\mathbb Z\oplus\mathbb Z\oplus2\mathbb Z$. Its preservation gives
$g_{31},g_{32}\in2\mathbb Z$ and $g_{11},g_{21},g_{22},g_{33}\in\mathbb Z$.
In particular, testing $(0,0,2)$ gives $2g_{33}\in2\mathbb Z$.
The other columns impose no further condition, and preservation of $X$
is then equivalent to the displayed diagonal congruence.
Thus the shadow atoms are $\{1,3\}$ and $\{2\}$,
and the profile $(2,1,2)$ is legal. Leave the other colours unchanged.

Let
\begin{equation}\label{p10-display-7-6}
 A=1+E_{21},\qquad B=1+2E_{32},\qquad W=1+2E_{31}.
\end{equation}
These matrices and their inverses are integral adjoint units and
give actual tensor automorphisms with the middle input fixed.
They satisfy $BA=WAB$. Let $s_1,s_3$ negate the first and third
coordinates respectively. They too are integral automorphisms.
The signs and $W$ preserve the chosen atom projectors, while
$A$ commutes with $s_3$ and $B$ commutes with $s_1$.

Suppose that the stated functor existed. Its restriction to the
automorphisms of this object would be a group homomorphism.
Write $T'$ for the amplified tensor and $u=(u_1,u_2,u_3)$ for its
first input, with block sizes $(2,1,2)$. Put
$\rho(u)=\operatorname{rank}_{\mathbb Q} T'(u,-)$. Since the output
columns are independent, for $u\ne0$ we have
\begin{equation}\label{p10-display-7-7}
 \rho(u)=4-\min\{i:u_i\ne0\}.
\end{equation}
Every tensor automorphism preserves this rank, since the maps on
the second input and the output are invertible. The loci
$\rho\le1$ and $\rho\le2$ are respectively $u_1=u_2=0$ and $u_1=0$.
Preservation of this flag forces the first-input map to be lower
block triangular. Commutation with the prescribed
repetitions of $s_3$ and $s_1$ forces the images of $A,B$ to be
\begin{equation}\label{p10-display-7-8}
 A'=\begin{pmatrix}A_1&0&0\\a&A_2&0\\0&0&A_3\end{pmatrix},\qquad
 B'=\begin{pmatrix}B_1&0&0\\0&B_2&0\\0&b&B_3\end{pmatrix}.
\end{equation}
All diagonal blocks are invertible. The required repetition of $W$
has $(3,1)$ block $2I_2$. Comparing that block in
$B'A'=W'A'B'$ gives $ba=2A_1B_1$. The left side factors through
a one-dimensional space and has rank at most one; the right side
has rank two. This contradiction proves the assertion.
\end{proof}

The proposition concerns an extension of the specified decorated
repetition. It does not contradict the coarse class map or the
functor on arrows intertwining the retained projectors.

\begin{proposition}[Descent of prescribed arrows]\label{prop:prescribed-arrows}
Fix integral block projectors on the source objects and a nonempty
family of profiles. Match the blocks by the required source label
and assume that the copy numbers agree on matched blocks in each
observation. Choose the displayed amplified objects, or transport
back to them by fixed identifications. A prescribed tuple of actual
amplified comparison arrows is the repetition of one decorated
source arrow if and only if
\begin{enumerate}
\item every arrow has the required induced label and intertwines,
on both incident sites, all matched block copy matrix units
$E^C_{ab}$ and $E^{\gamma C}_{ab}$;
\item the restrictions to the three first-copy corners coincide
across all observations.
\end{enumerate}
The source arrow is unique. If the prescribed arrows form a coherent
family under composition at each observation, their descended
arrows are automatically coherent.
\end{proposition}
\begin{proof}
Necessity follows from entrywise repetition. Conversely the sum of
the diagonal copy units with index one cuts out each original slot
together with the analogous projector at its other endpoint. The
matched units therefore restrict the prescribed arrow and its inverse
to mutually inverse integral maps on the first corners. The
restriction preserves the original form and intertwines the chosen
block projectors. Every other block entry is transported from that
corner by a pair of matched matrix units, so the entire arrow is
the repetition of its restriction. The second condition gives one
source arrow for all observations. Restriction commutes with
composition, proving the last assertion. This argument assumes
specified actual arrows. When only their classes or conjugacy
conditions are prescribed, one must still choose compatible
representatives and solve the comparison equations.
\end{proof}

The group extension and its splitting criterion are standard. Their
role here is to identify the data retained by the tensor descent
invariant after its coarse finite configuration has been computed.
No splitting is inferred from the reduced norms, from the character
group, or from the effectiveness of the finite action on classes.

%% file: 08-section.tex
\section{A thick three-colour annulus with two stable holonomy classes}
\label{ar-sec-9}

This example is independent of the barycentric flag example. It also gives a
connected, intrinsically reduced failure of arbitrary unequal repetitions within a
colour. It uses only \(\mathbb Q\).

\subsection{Support and rational adjoints}
\label{ar-sec-9-1}

Use vertices \((t,r)\) with \(t\in\mathbb Z/6\), \(r=0,1,2\), in colour \(t+2r\bmod
3\). For \(r=0,1\) the two faces in the cell at \((t,r)\) are
\begin{equation}\label{p10-display-8-1}
 (a,b,c),\quad (b,c,d),\qquad
 (a,b,c,d)=((t,r),(t+1,r),(t,r+1),(t+1,r+1)).
\end{equation}
Within each face order the vertices by colours \(I,J,K\). All vertex ranks are one.
This triangulates the cylinder, with 18 vertices, 42 edges, 24 faces and 14 edges of
each site type. Its first integral homology is \(\mathbb Z\), by deformation
retraction to a boundary circle.

The three rational adjoints are exactly \(\mathbb Q^6\). Here is a short
combinatorial proof. Boundary-vertex links are paths of three edges and
interior-vertex links are six-cycles. In particular they are connected and contain no
four-cycle. Two distinct vertices of one colour cannot have two adjacent link edges
in common, since the link at their common endpoint would then contain a four-cycle. A
nonzero off-diagonal balanced map would therefore have to be supported on one
isolated common link edge \(jk\). For completeness, in the link representation with
arrows \(j\to k\), the equation for an arrow is \(f_k A_{jk}=A'_{jk}f_j\). A nonzero
value at a \(j\) of the target link forces a common incident arrow, and the same
holds dually at \(k\) of the source link. On a common arrow the values coincide. For
an isolated common arrow with nonzero value all target-link arrows at \(j\) and all
source-link arrows at \(k\) must be common, hence these two respective degrees equal
one. In the surface these degrees say that the edge from \(j\) to the target vertex
and the edge from \(k\) to the source vertex are boundary edges. Both \(j,k\) are
boundary vertices. But \(jk\) lies in the two triangles with those distinct third
vertices, so it is interior, and every interior edge in this three-level cylinder has
at least one interior endpoint. This contradiction eliminates all off-diagonal
corners. Diagonal corners are scalars by link connectedness. In particular the
support is already reduced. The certificate also gives a separate exact rank proof by
testing all balanced equations.

\subsection{The full marked configuration}
\label{ar-sec-9-2}

Fix an odd prime \(p\), and write \(E_s\) for the edge set at site \(s\) in this
section only. In bilinear notation set
\begin{equation}\label{ar-eq-25}
 M_s=\mathbb Z\mathbf1+p\mathbb Z^{E_s},\qquad
 L_{12}=pM_{12},\quad L_{23}=M_{23},\quad L_{13}=M_{13}.
\end{equation}
Every product is integral and divisible by \(p\) on all output edges. The scale on
the first input ensures this even when output edges have different numbers of
incident triangles. Since each \(M_s\) projects onto \(\mathbb Z\) at every edge, a
diagonal integral multiplier is integral at each vertex. Acting on \(\mathbf1\) shows
that the values in a colour must all be congruent modulo \(p\). Conversely this
suffices on both slots. Thus
\begin{equation}\label{p10-display-8-2}
 E_c=R_c=\mathbb Z\mathbf1+p\mathbb Z^6,
\end{equation}
so the atoms are exactly the three colours. Unequal weights within a colour are
impossible even on coarse marked classes under the corner axiom.

Write \(R=\mathbb F_p^\times/\{\pm1\}\). The idele quotient for \(\mathbb Q\) allows
each vertex coordinate to be represented by units, uniquely up to a rational sign.
Quotient by the common residue unit in each colour gives
\(X_c=B_c=R^6/\operatorname{diag}R\simeq R^5\). Determine now the whole stabilizer.
Put
\begin{equation}\label{p10-display-8-3}
 d_{vw}=h_v\lambda_{vw}h_w^{-1}
\end{equation}
on each oriented bilinear edge. The three lattice equalities hold exactly when every
\(d_{vw}\) is a unit at every prime, and at \(p\) the \(d_{vw}\) have constant
residue on each site. This follows from the individual projections and the residue
lines in~\eqref{ar-eq-25}. Along the normalized tree all \(h_v\) have common
valuation at each prime. Remove a common idele to make them units. The three site
residues \(a_{12},a_{23},a_{13}\) satisfy \(a_{12}a_{23}=a_{13}\), since the
\(d_{vw}\) are a cocycle. They are the coboundary of three colour values. Therefore
\(\lambda\) reduces to a coboundary at \(p\). It is normalized to one on the tree, so
every one of its residues is one. Connectedness now forces the residues of the
\(h_v\)'s to be constant within each colour. Conversely these conditions suffice.
Hence \(K\) is the product of the common scalar ideles, the three \(U_c\)'s, and
\(W\), with \(W\) consisting of the unit characters trivial modulo \(p\). All common
scalar ideles have trivial action since \(\mathbb Q\) has trivial ideal class group
and a common scalar unit is already in the three \(U_c\)'s. We have proved
\begin{equation}\label{ar-eq-26}
 \Omega=1,\qquad H=\mathcal H(L)=R,\qquad
 \operatorname{Gen}^{\#}(L)\simeq (R^5)^3\times R .
\end{equation}
For every legal triple \((a,b,c)\) the observation sends
\begin{equation}\label{ar-eq-27}
 (x,y,z,h)\longmapsto (a x,b y,c z,h)
\end{equation}
in these coordinates, and the full marked target genus has the same cardinality as
the source. More generally the same calculation for a connected reduced scalar
complex with diagonal adjoints and torsion-free \(H_1\) of rank \(b_1\) yields
\((\prod_c R^{|c|-1})\times R^{b_1}\) for the lattices~\eqref{ar-eq-25}. Torsion in
\(H_1\) would require the actual root-of-unity factors from Section~\ref{ar-sec-4}.

\subsection{Two explicit classes and the effect of forgetting markings}
\label{ar-sec-9-3}

Take \(p=5\), so \(R\) has order two. On the oriented edges \(I\to J,J\to K,I\to K\)
define \(b_e=1\) when the column coordinate crosses from \(5\) to \(0\), \(b_e=-1\)
for the reverse crossing, and zero otherwise. Every face satisfies
\(b_{ij}+b_{jk}=b_{ik}\). Along the bottom boundary traversed in increasing column
order its period is one. Put \(d_e=2^{b_e}\) and
\begin{equation}\label{p10-display-8-4}
 M_s(d)=\{x\in\mathbb Z^{E_s}:\ \bar x\in\mathbb F_5(\bar d_e)_{e\in E_s}\}.
\end{equation}
The bars denote reduction of \(5\)-adic units and the notation \(\mathbb F_5(\bar
d_e)_e\) means their one-dimensional linear span. Form the twisted triple by
substituting \(M_s(d)\) for \(M_s\) in~\eqref{ar-eq-25}. At prime five diagonal
multiplication by \(d_e\) is an exact comparison, since the edge scalars are a
cocycle. At all other primes the identity in the ambient rational edge spaces works.
The twists have the same individual edge projections and the same intersections with
each individual edge as the original lattice. Their three vertex orders coincide with
the original ones.

Choose a tree avoiding the seam, possible because the strip cut along that seam is
connected. Relative to this tree the twisted member is represented by identity vertex
coordinates and character \(2\bmod\{\pm1\}\), while the original has the trivial
character. Their holonomies differ, so no marked repetition identifies them. For this
support, every colour-preserving support permutation fixes the base lattice because
it merely permutes the edge coordinates at each site. This remains true at every
legal colour profile by simultaneous repetition. The associated action on
\(H_1=\mathbb Z\) is by \(+1\) or \(-1\), both trivial on \(R\). Consequently no
\emph{unmarked} legal amplification identifies these two classes either. Changing the
spanning tree can affect the chosen vertex coordinates before repetition. After an
even uniform repetition all vertex values are zero in every tree coordinate system,
and the topological distinction still persists.

Numerically~\eqref{ar-eq-26} yields \(2^{16}=65{,}536\) marked classes. An even
uniform repetition has exactly two image classes, with \(2^{15}=32{,}768\) marked
source classes over each. The two image classes remain distinct when forgetting all
support markings. These cardinalities follow directly from the structural theorem.

\subsection{Exact finite verification}\label{ar-sec-9-4}

For this finite model, unit Smith pivots for the two chain boundaries
give a primitive image of the second boundary and free first homology
of rank one. On each adjoint, the rank modulo \(101\) of the rational
equation matrix supplies a lower bound on its characteristic-zero rank.
Six integral projectors on disjoint nonempty supports give the matching
lower bound on the kernel dimension. The characteristic subsets are
tested against the residue lines; the two local lattice maps and their
inverses respect these lines and the cocycle equations intertwine
multiplication. Away from five, the transition matrices and their
inverses have denominators supported only at five. At five their
denominators are prime to five. The class counts follow from
\eqref{ar-eq-26}--\eqref{ar-eq-27} applied to this support and its scalar
residue groups; they do not rely on an enumeration of arbitrary tensors.

%% file: 09-section.tex
\section{A persistent arithmetic quotient and its realizations}
\label{flag-section}

We give a class of networks for which topology contributes an independent
arithmetic factor. In the rational split case this factor can be an
arbitrary finite abelian group. The examples have connected links and
intrinsic vertex blocks, even after amplification. The arithmetic factor
can remain nontrivial when the rational group of scalar characters is
trivial.

\subsection{Incidence flags and the scalar quotient}

Let $P$ be a finite connected pure two-dimensional simplicial complex.
Assume that every vertex link in $P$ is connected. Write $V,E,D$ for its
vertices, edges and triangles, and let $\Delta=\operatorname{sd}P$ be
the flag complex of its nonempty faces. The tensor has a term for
each $v\in e\subset t$. In this section a marking fixes the vertex
blocks and the coefficient centre, and the three tensor sites keep
their order. Set $R=H_1(P,\mathbb Z)=H_1(\Delta,\mathbb Z)$.

\begin{lemma}\label{flag-rigidity}
Over a central simple algebra $A$ over a number field $K$, with arbitrary
positive ranks $n_s$ for $s\in V\sqcup E\sqcup D$, the three rational
adjoint algebras are the products of $\operatorname{Mat}_{n_s}(A)$ over
the respective colours, with the convention of taking the opposite for
a right action. The blocks and the incidence flags are intrinsic up to
permutation. Over $\mathbb Q$ with $A=\mathbb Q$, the possible
permutations are exactly the rank-preserving automorphisms of $P$.
\end{lemma}
\begin{proof}
At the first adjoint, a component from $ve$ to $wf$ with $e\ne f$
vanishes by testing against $ft$ for a face containing $f$. The output
map similarly preserves $t$, since single products at $vt$ span its
matrix space. For $v\ne w$ in $t$, choose an edge of $t$ through $v$
missing $w$. Testing on that edge kills the output component from $vt$
to $wt$ and hence all corresponding input components. The argument
at the last adjoint uses the same single products with the roles
reversed. Its output map preserves $v$. For distinct faces $t,t'$
through $v$, one of the two edges of $t$ through $v$ is absent from
$t'$. This kills the off-diagonal component.

At the middle adjoint a comparison of the output coordinates forces
the first input map to preserve $v$, and the second to preserve $t$.
For distinct edges $e,f\subset t$, a vertex in $e\setminus f$
kills the component from $ft$ to $et$. Then an arbitrary face
containing $f$ kills any component from $ve$ to $vf$. These arguments
use the fact that rectangular matrix products separate each factor.
On a single flag the diagonal maps are multiplication by a matrix
at the corresponding vertex, by the elementary single-entry matrix
test. They agree along the corresponding link. These links are connected
by hypothesis for $V$, by the complete bipartite incidence of endpoints
and cofaces for $E$, and by the boundary of a triangle for $D$.
This proves the assertion on adjoints. Their central primitive
idempotents cut out the edge spaces, and nonzero products recover the
flags. Incidence-preserving permutations of the three colours come from
simplicial automorphisms of $P$, since the endpoint and vertex sets
determine each edge and face. Over $\mathbb Q$ the matrix sizes determine
the ranks, and the converse permutations act by relabelling.
\end{proof}

For an abelian multiplicative group $C$, orient edges by increasing
colour. Put $(d u)_{st}=u_s/u_t$. Restriction to cycles gives an
exact sequence
\begin{equation}\label{flag-cocycle}
 1\longrightarrow C\longrightarrow C^{V\sqcup E\sqcup D}
 \xrightarrow{d} Z^1(\Delta,C)
 \longrightarrow \operatorname{Hom}(R,C)\longrightarrow1.
\end{equation}
A maximal tree gives a multiplicative section $\ell$ of the last map,
natural in $C$. Normalize each tree label to one by vertex scalars.
Every remaining oriented edge represents its fundamental cycle, and
the relations on those cycles are exactly the triangle boundaries.
This proves exactness, including for torsion coefficients. The same
proof works for any connected triangle complex. The multiplicative
cohomology factor has a classical antecedent in incidence categories
\cite[Theorem~4 and p.~96]{Khripchenko}.

On our flag tensor a marked rational comparison acts on each block by
\begin{equation}\label{p10-display-9-1}
 x_{st}\longmapsto \ell(\chi)_{st}\,g_s x_{st}g_t^{-1},
 \qquad g_s\in\operatorname{GL}_{n_s}(A),\quad
 \chi\in\operatorname{Hom}(R,K^\times).
\end{equation}
Indeed, after correcting the induced inner automorphisms of the
adjoints, every remaining map is a central scalar on a rectangular
bimodule. The tensor law on each single flag gives precisely the
cocycle equation. The tree normalization absorbs the coboundary in
the vertex matrices, which now have only the common central kernel.
The statement also holds at finite places with the local centre
fixed and the vertex blocks fixed. In particular, the scalar quotient
is a factor of the marked group in tree coordinates. All vertex
matrices and any additional unmarked permutations still have to be
accounted for.

Let $B$ be the bipartite graph on $V\sqcup D$ with edges $vt$ for
$v\in t$. It is connected, and $H_1(B,\mathbb Z)\to R$ is onto.
Indeed every original edge path can be replaced by paths $v,t,w$
through arbitrary incident faces. The replacements are homotopic
relative endpoints inside those faces. The original one-skeleton
surjects on the first homology.

\subsection{The quotient for arbitrary glued lattices}

The following argument applies whenever the marked rational and local
groups have the preceding vertex and character presentation, with
a common scalar section at all ranks. Put $J_K=\mathbb A_{K,f}^\times$,
$\mathcal D=\operatorname{Hom}(R,J_K)$, and
$\mathcal D_0=\operatorname{Hom}(R,K^\times)$. For arbitrary compatible
full lattices let $\mathcal K$ be their lifted simultaneous adelic
stabilizer in the product of the vertex group with $\mathcal D$.
Define
\begin{equation}\label{p10-display-9-2}
 \mathcal H(L)=\mathcal D/
  \bigl(\mathcal D_0\operatorname{pr}_{\mathcal D}\mathcal K\bigr).
\end{equation}
The projection is the intrinsic scalar character on cycles. A tree
changes its section by vertex scalars and leaves this projection fixed.

\begin{proposition}\label{flag-general}
There is a canonical surjection from the marked genus to
$\mathcal H(L)$. This finite group is unchanged by every amplification
for which the lifted stabilizer factors as the replicated old
stabilizer times integral vertex corrections. The induced map on
$\mathcal H(L)$ is the identity. For arbitrary gluing this assertion
alone gives no product decomposition of the genus.
\end{proposition}
\begin{proof}
Project an adelic representative to its character. Rational comparison
and right multiplication by the stabilizer change it by the two
displayed denominator factors. Conversely every character gives a
representative by its scalar section. The stabilizer contains the
section of $\operatorname{Hom}(R,U)$ for a sufficiently small congruence
subgroup $U\subseteq\widehat O_K^\times$. Indeed the finitely many
edge scalars are products and inverses of character values, and
lattice stabilizers are open, with the standard integral lattices at
almost all places. For the free summands of $R$ this bounds the
quotient by a finite ray class group. For each finite cyclic summand,
all local values are roots of unity and hence units, leaving a
subquotient of the finite group $\widehat O_K^\times/U$.
Replication acts on an edge scalar by the same scalar on every copy.
The stated stabilizer factorization implies equality of character
projections, because the vertex corrections have trivial character.
This proves the permanence assertion.
\end{proof}

\subsection{The common output residue}

Fix a maximal order $O$ of $A$ and a finite place $\mathfrak p$ of $K$
where $A$ splits. Use the local identification
$O/\mathfrak p O\simeq\operatorname{Mat}_d(k)$ with
$k=O_K/\mathfrak p$ and $d=\deg A$. Take ranks $a$ on $V$, $c$ on
$D$, and arbitrary positive ranks $b_e$ on $E$. Define the input
lattices by the full $O$-matrices on $ve$ and the
$\mathfrak p O$-matrices on $et$. On the output take
\begin{equation}\label{flag-lattice}
 L_{VD}=\{(z_{vt})\in\textstyle\bigoplus_{vt}
 \operatorname{Mat}_{a,c}(O):\
 \overline z_{vt}=M\text{ for one common }
 M\in\operatorname{Mat}_{ad,cd}(k)\}.
\end{equation}
Each product vanishes modulo $\mathfrak p$, so the lattices are
compatible. All endpoint multiplicities constant on $V$ and on $D$,
with independent multiplicities at the middle vertices, act by
ordinary block replication, using the same copy indices in the
output congruences. Under the convention requiring the full
synchronized matrix units and recovery by first corners, these are
exactly the legal multiplicities. Indeed if two endpoint multiplicities
differ, the product of the matrix unit from the first copy to the
extra copy and its reverse, restricted to the common first corner,
is the projection onto the vertices carrying that extra copy.
Applied to a lift of a nonzero common residue, it retains some output
blocks and discards others, contrary to \eqref{flag-lattice}. The
two input lattices split over all middle vertices.

Write $U_{\mathfrak p}=\{u\in\widehat O_K^\times:
 \overline u_{\mathfrak p}=1\}$. Put
\begin{equation}\label{flag-ray}
 \mathcal H_{\mathfrak p}(R)=
 \frac{\operatorname{Hom}(R,J_K)}
 {\operatorname{Hom}(R,K^\times)
       \operatorname{Hom}(R,U_{\mathfrak p})}.
\end{equation}
The ordinary finite ray class group here is
$\operatorname{Cl}_{\mathfrak p}(K)=J_K/(K^\times U_{\mathfrak p})$,
with no infinite places in the modulus. For
$R\simeq\mathbb Z^b\oplus\bigoplus_l\mathbb Z/d_l$ one has
\begin{equation}\label{flag-torsion}
 \mathcal H_{\mathfrak p}(R)\simeq
 \operatorname{Cl}_{\mathfrak p}(K)^b\times
 \prod_l \mu_{d_l}(k)/\operatorname{red}_{\mathfrak p}\mu_{d_l}(K).
\end{equation}
Here $\mu_j$ denotes the group of $j$th roots of unity. For a torsion
generator, all finite local values are units, and every residue root
lifts at $\mathfrak p$ by lifting its prime-to-residue-characteristic
order. This proves the torsion formula. The splitting depends
on the presentation of $R$, while \eqref{flag-ray} does not.
In particular, taking characters into the ray class group after
quotienting scalars can change the answer. For $K=\mathbb Q$, $p=5$
and $R=\mathbb Z/2$, \eqref{flag-ray} is trivial whereas
$\operatorname{Hom}(R,\operatorname{Cl}_{5}(\mathbb Q))$ has order two.

\begin{theorem}[Persistent holonomy]\label{flag-main}
In tree coordinates the marked genus of \eqref{flag-lattice} is
\begin{equation}\label{flag-product}
 \mathcal V_{a,\mathbf b,c}\times\mathcal H_{\mathfrak p}(R),
\end{equation}
where $\mathcal V$ is the adelic double quotient for the vertex
matrices alone, using their full simultaneous lattice stabilizer.
Amplification at any legal format acts by the vertex rule on the
first factor and the identity on the second. The projection to
$\mathcal H_{\mathfrak p}(R)$ is independent of the tree.
For $A=K=\mathbb Q$ and an odd prime $p$, put
$C=\mathbb F_p^\times/\{\pm1\}$. Then
\begin{align}
 \mathcal V_{a,\mathbf b,c}
 &\simeq (C^V/\operatorname{diag}C)
      \times(C^D/\operatorname{diag}C),\label{flag-vertex}\\
 \mathcal H_p(R)&\simeq
 \operatorname{Hom}(R,\mathbb F_p^\times)/
 \operatorname{Hom}(R,\{\pm1\}),\label{flag-q}\\
 (x,y,h)&\longmapsto(r x,s y,h)
 \quad\text{for endpoint multipliers }r,s .
 \label{flag-law}
\end{align}
The middle multipliers are unrestricted. Thus the projection onto
the holonomy quotient is permanently retained, including when every
vertex class is killed.
\end{theorem}
\begin{proof}
Use the lifted product of the adelic vertex and character groups.
Write an element stabilizing the three sites as $(g,\chi)$ and put
$\lambda=\ell(\chi)$. Each edge projection of a site is a full
matrix lattice or a scalar multiple thereof. The edge maps preserve
the individual projections, so their linear determinants are local
units. At each finite place $w$, with normalized valuation $v_w$,
this gives
\begin{equation}\label{flag-determinant}
 v_w(\lambda_{st})+
 \frac{v_w(\operatorname{nrd}g_s)}{dn_s}-
 \frac{v_w(\operatorname{nrd}g_t)}{dn_t}=0 .
\end{equation}
Indeed after splitting the algebra the three determinant contributions
are $\lambda_{st}^{d^2n_sn_t}$, $(\operatorname{nrd}g_s)^{dn_t}$ and
$(\operatorname{nrd}g_t)^{-dn_s}$. Summing around a cycle kills the
vertex terms. Thus $\chi$ takes values in $\widehat O_K^\times$ and
all labels of its tree section are units.

At $\mathfrak p$, local Smith decompositions of $g_s,g_t$ then imply
that their elementary-divisor exponents are one common integer.
To see this, left and right integral units preserve the full matrix
lattice, so each difference between an exponent at $s$ and one at
$t$ must vanish. Connectedness gives the same exponent throughout.
Remove a common central power of the local uniformizer. Denote the
invertible reductions at $v,t$ by $A_v,D_t$. Preservation of the
output residue requires a single invertible linear operator $W$ with
\begin{equation}\label{flag-W}
 \overline\lambda_{vt} A_v M D_t^{-1}=W(M)
 \qquad\text{for every }v\in t\text{ and every matrix }M .
\end{equation}
Comparing any two incidences shows that all $A_v$ are proportional
to one matrix $A_*$ and all $D_t$ to one matrix $D_*$. Indeed
$P M=M Q$ for every rectangular $M$ forces $P,Q$ to be the same
scalar matrix in the respective sizes, by testing matrix units.
Consequently $\overline\lambda$ on $B$ is a coboundary, since a
constant on $V$-to-$D$ edges can also be absorbed at the $V$ end.
Surjectivity of $H_1(B)\to R$ gives $\overline\chi=1$.

Conversely any $\chi\in\operatorname{Hom}(R,U_{\mathfrak p})$ by itself
preserves the full inputs and the output congruences. Dividing out
this scalar action leaves a vertex stabilizer. Thus the lifted
stabilizer is a direct product in tree coordinates, and quotienting
first by the rational points and then by the stabilizer gives
\eqref{flag-product}. The rational and adelic common scalar kernels
are already accounted for in the vertex quotient. The character
labels are unchanged at every replication, proving the first part.
The same proof applies separately to each factor of a separable
algebra if the lattices are products of the displayed models, using
one split prime in each centre.

Take now $A=K=\mathbb Q$. At places other than $p$, the same Smith
argument describes the vertex stabilizer by common central scalars
times independent integral vertex units. At $p$ the character section
is trivial in the residue. Equation~\eqref{flag-W} and connectedness
of $B$ imply that the matrices $A_v$ are all equal and the matrices
$D_t$ are all equal. There are no restrictions on middle reductions.
Thus after common central scalars the stabilizer consists of all
integral vertex matrices congruent on each of $V,D$, with arbitrary
middle units. The common scalar ideles contribute no further quotient
because $\mathbb A_{\mathbb Q,f}^\times=\mathbb Q^\times\widehat{\mathbb Z}^\times$.

For completeness, a direct finite reduction computes each endpoint
factor of the double quotient. A tuple of adelic rank-$a$ lattices
admits rational bases, so choose representatives in
$\operatorname{GL}_a(\widehat{\mathbb Z})^V$. Quotient on the right
by the common-reduction subgroup and on the left by
$\operatorname{GL}_a(\mathbb Z)^V$. Reduction modulo $p$ turns the
right subgroup into the diagonal $\operatorname{GL}_a(\mathbb F_p)$.
The left group reduces independently to precisely the matrices of
determinant $\pm1$, since elementary matrices lift for $a\ge2$
and the assertion for $a=1$ is immediate. This proves the first
factor of \eqref{flag-vertex} by determinants. The $D$ calculation
is identical, and the middle factors are trivial. For the character
quotient, normalize all valuations of an idelic character by the
rational character $z\mapsto\prod_q q^{v_q(\chi(z))}$. Finitely many
primes suffice since $R$ is finitely generated. What remains is a
unit character, determined modulo $\operatorname{Hom}(R,U_p)$ by its
residue. Every residue character lifts by the multiplicative
Teichm\"uller section. Rational unit characters are exactly the
sign characters. This proves \eqref{flag-q}. Repeating a vertex
matrix takes the indicated power of its determinant, proving
\eqref{flag-law}.
\end{proof}

For any nonempty finite family of endpoint multipliers $(r_j,s_j)$
the common kernel is
\begin{equation}\label{p10-display-9-3}
 (C^V/\operatorname{diag} C)[\gcd_j r_j]\times
 (C^D/\operatorname{diag} C)[\gcd_j s_j]\times\{0\}.
\end{equation}
Any nonempty prescribed fibre is a coset of this group. Its
nonemptiness can be checked by requiring a common character and
solving the two simultaneous multiplication systems in the displayed
cyclic coordinates. For example, if both endpoint multipliers are
multiples of $|C|$, the image is canonically identified with the
whole group $\mathcal H_p(R)$ by holonomy, independently of the tree.

The vertex factors also have a familiar integral interpretation.
For scalar ranks the first adjoint order is
$\{(u_v)\in\mathbb Z^V:u_v\equiv u_{v'}\pmod p\}$, the last order
is the analogous ring for $D$, and the middle order is $\mathbb Z^E$.
The determinant calculation gives their respective Picard groups.
In the twisted output model
$\overline z_{vt}=\overline\lambda_{vt} M$ with all labels units
these orders are unchanged, because the labels commute with
multiplication and cancel from each preservation equation.
In a fixed tree section a pure character twist has trivial vertex
coordinates. This last assertion refers to that section. When both
endpoint ranks are divisible by $|C|$, replacing the section multiplies
the determinants by powers of those ranks and hence changes neither
endpoint class. At these ranks the pure twists exhibit information
invisible simultaneously to all vertex class maps, independently of
the choice of tree.

For $A=\mathbb Q$, the unmarked genus at each of these ranks is the
quotient by rank-preserving simplicial automorphisms of $P$.
Indeed all rational and local vertex permutations in
Lemma~\ref{flag-rigidity} preserve the reference lattices, so local
comparisons can be made marked by composition with a reference
permutation. Global comparisons then require one global permutation.
The action on the holonomy quotient is pullback by the inverse
automorphism on $R$. It can also shift the two vertex coordinates
if the tree is moved. Explicitly, write
$\gamma\ell(\chi)=d u\,\ell(\gamma\chi)$, with $u$ normalized at a
fixed root. Apply $\gamma$ to the vertex matrices and multiply the
new ones by $u_s$. The determinant classes change by
$a[u_v]$ and $c[u_t]$ respectively, after the vertex permutation.
This computes the full action, including any such shifts.
For an unmarked amplification the source permutations must induce
well-defined target classes. This is automatic for uniform
multipliers on each colour. Arbitrary middle multiplicities have
been asserted only for vertex-marked observations.

\subsection{A single extension for all endpoint ranks}
\label{out-extension}

In the rational common-residue model with $p$ odd one can encode all
ranks in one arithmetic extension with a permutation action.
Put $\Gamma=\operatorname{Aut}(P)$, $H=\mathcal H_p(R)$,
$U_V=C^V/\operatorname{diag}C$, $U_D=C^D/\operatorname{diag}C$ and
$U=U_V\oplus U_D$. We write the finite groups additively.
The map $\mathbb F_p^\times\to C$ and the inclusion of the graph
$B$ into $\Delta$ induce an injection
\begin{equation}\label{p10-display-9-4}
 j:H\hookrightarrow H^1(B,C).
\end{equation}
Indeed the kernel before taking \eqref{flag-q} is exactly the
sign-valued characters since $H_1(B,\mathbb Z)\to R$ is onto.
Use the orientations from $V$ to $D$. A constant edge assignment
is a coboundary. Define
\begin{equation}\label{out-word}
 \mathcal E=\{z\in C^{E(B)}:[z]\in j(H)\}/\operatorname{diag} C .
\end{equation}

\begin{proposition}\label{out-pushout}
The marked genus of the scalar model is canonically the middle
term of the $\Gamma$-equivariant exact sequence
\begin{equation}\label{out-exact}
 0\longrightarrow U\xrightarrow{i} \mathcal E\longrightarrow H
 \longrightarrow0,\qquad
 i(x,y)_{vt}=x_v-y_t .
\end{equation}
For positive endpoint ranks $a,c$ and arbitrary middle ranks
$\mathbf b$, the marked genus is the pushout of this sequence
along $D_{a,c}(x,y)=(ax,cy)$. Explicitly the middle term is
\begin{equation}\label{p10-display-9-5}
 \mathcal E_{a,c}=(\mathcal E\oplus U)/
   \{(i(u),-D_{a,c}u):u\in U\}.
\end{equation}
Use the subgroup of $\Gamma$ preserving $\mathbf b$ when forgetting
the labels. A marked amplification by endpoint multipliers $r,s$ acts by
$[z,u]\mapsto[z,D_{r,s}u]$.
\end{proposition}
\begin{proof}
Connectedness of $B$ implies that if $x_v-y_t$ is constant on every
incidence then $x$ and $y$ are separately constant. Thus $i$ is
injective. Its image is the group of graph coboundaries modulo the
constants, proving exactness.

At scalar ranks use the rational vertex and character factors to
normalize all finite valuations as in the proof of \eqref{flag-q}.
The transformed inputs equal the reference inputs. On the output
the common residue is multiplied by a unit at each incidence.
Take their classes in $C$ modulo a common value. Changing a rational
unit normalization only introduces signs. In tree coordinates the
resulting word is
\begin{equation}\label{p10-display-9-6}
 z_{vt}=x_v-y_t+[\ell(\chi)_{vt}],
\end{equation}
where the brackets on the right indicate reduction of units into
$C$. Its graph cohomology class is $j(h)$ for the character class
$h$. This formula and exactness give a bijection. It is independent
of the tree since changing the section moves a vertex coboundary
between the two terms of the formula. A permutation acts directly on
the output incidences.

At general ranks the tree coordinates still give abelian groups.
Changing the tree adds to the vertex coordinates the ranks times the
new vertex potentials, a homomorphism of $H$ into $U$. Thus these
group laws and the inclusions of the zero-character parts are
independent of the tree. Map $(z,u)$ to the amplification of $z$ from
scalar ranks plus the zero-character class $u$. This is equivariant
for the rank-preserving subgroup. It is onto since it is onto $H$
and contains the whole vertex kernel. An element of its kernel must
have $z=i(v)$, and then \eqref{flag-law} forces $u=-D_{a,c}v$.
This proves the pushout formula. Applying \eqref{flag-law} again
proves the assertion on further amplification.
\end{proof}

In particular, when both ranks are divisible by $|C|$ the pushout has
the canonical splitting $H\oplus U$. The scalar extension can fail to
split equivariantly, as Proposition~\ref{flag-affine} shows. The restriction
$[z]\in j(H)$ in \eqref{out-word} is essential. With $p=5$ and
$R=\mathbb Z/2$, a nonzero $C$-valued cohomology class on $\Delta$
fails to lift to an $\mathbb F_5^\times$-valued character.

For a direct test of \eqref{out-word}, first impose the square equations
\begin{equation}\label{p10-display-9-7}
 z_{vt}-z_{wt}=z_{vt'}-z_{wt'}
 \qquad(e=\{v,w\}\subset t,t').
\end{equation}
They are precisely the condition for extension to a $C$-valued
cocycle on $\Delta$. Indeed, choose values at $ve,we$ with the
common difference on the right. Then $z_{et}=z_{vt}-z_{ve}$ is
independent of the endpoint used. Finally test the resulting character
of $R$ for liftability to $\mathbb F_p^\times$. Free generators give
no further conditions. On a generator of a direct cyclic summand of
order $d$, the value must belong to the image of
$\mu_d(\mathbb F_p)$ in $C$, which also suffices. For the
annulus at $p=5$ there are six squares on eighteen binary coordinates
and no torsion test. This gives a direct check of the orbit counts
using only permutations of output incidences.

\subsection{An annulus and a torsion example}
\label{flag-models}
\begin{figure}[htbp]
\centering
\includegraphics[width=.77\textwidth]{figures/ATG-R7-Flag-Annulus.pdf}
\caption{The barycentric flag complex of the six-triangle annulus. The colours distinguish original vertices, edge barycentres and face barycentres. The inner circle represents a generator of first homology.}
\label{fig:annulus}
\end{figure}

For an integer $m\ge1$, take a triangle boundary with vertices
$v_0,v_1,v_2$ and another polygon with vertices
$u_0,\dots,u_{3m-1}$. Subscripts on $v$ are taken modulo three
and on $u$ modulo $3m$. Use the faces
\begin{equation}\label{flag-strip}
 \{u_i,u_{i+1},v_{i+1}\},\qquad
 \{u_i,v_i,v_{i+1}\},\qquad 0\le i<3m.
\end{equation}
These are ordinary simplicial faces. They triangulate the mapping
cylinder of the degree-$m$ covering of triangle boundaries. To check
the quotient description, begin with a triangulated polygonal strip
with $3m$ sectors and identify its lower vertices and edges by their
indices modulo three. Each triangle contains an upper vertex, and
no two different triangles acquire the same vertex set. The only
identified edges are the lower ones, since the two lower neighbours
of each fixed $u_i$ are distinct. Thus these identifications give
exactly the simplicial complex in \eqref{flag-strip}.

For $m=1$ the strip is an annulus $P_{\rm ann}$ with $(6,12,6)$
vertices, edges and faces. Its barycentric subdivision has $(24,60,36)$.
The circle on the $v_i$ represents its first homology generator.
For $p=5$ the marked class group of the common-residue model is
\begin{equation}\label{p10-display-9-8}
 (C_2)^5\times(C_2)^5\times C_2.
\end{equation}
The final $C_2$ survives every legal marked amplification.
It distinguishes the two pure character classes even without labels,
because all automorphisms act on the integral circle by a sign and
inversion on $C_2$ is trivial. The same two classes remain distinct
after any legal format, even if target isomorphisms may permute
vertices independently of the source.

For $m\ge2$, add a new vertex $w$ and the triangles
$\{w,u_i,u_{i+1}\}$ for all $i$ to obtain $P_m$. This is the mapping
cone of the degree-$m$ map. It is a finite pure simplicial complex
with first homology $\mathbb Z/m$. Indeed the cylinder retracts onto
the lower circle, and the attached disk kills $m$ times its generator.
All links are connected. At $v_j$ the link is the union, for
$i\equiv j\pmod 3$, of the paths
\begin{equation}\label{p10-display-9-9}
 v_{j-1},\,u_{i-1},\,u_i,\,v_{j+1}.
\end{equation}
The strip link at $u_i$ is the path
$u_{i-1},v_i,v_{i+1},u_{i+1}$, and the cone closes its endpoints
through $w$. The link of $w$ is the upper polygon. The same path
description without the cone verifies the link condition for the
annulus. For $m=3,p=7$, the quotient in \eqref{flag-q} is $C_3$
while $\operatorname{Hom}(R,\mathbb Q^\times)$ is trivial. Thus a
topological arithmetic class is possible without a nonidentity
rational scalar character.

We describe integral representatives. Give $v_j$ its index $j$,
and give $u_i$ the index $i\bmod3$. On strip edges use the pullback
of the additive cochain of the lower circle which is $1$ on
$v_2\to v_0$, $-1$ on the reverse edge, and zero elsewhere, including
collapsed edges. For the annulus take integer coefficients. For $P_m$
take coefficients modulo $m$ and set the cochain value on
$w\to u_i$ equal to $\lfloor i/3\rfloor$. The differences give the
correct values on the upper edges also when $i=3m-1$. Thus the
cochain is closed on every face. Choose an anchor vertex $a(s)$
in each nonempty face $s$ of $P$. On a flag edge $s\subset t$ use the
cochain from $a(s)$ to $a(t)$, with zero on equal anchors. This
gives a cocycle $\theta$ on $\Delta$, since three anchors of a flag
lie in a common simplex. Its value on the lower circle, represented
by paths through incident triangles, is one. The zero-labelled
edges span a connected subgraph. Indeed the lower path
$v_0,v_1,v_2$, the edges $u_i v_i$ and, if present, $wu_0$ have
value zero, and each face connects to its anchor by a zero edge.
Each original zero edge also gives a zero path through its
barycentre. Choose the section tree there.

For $(P_{\rm ann},5)$ and $(P_3,7)$ use the residue label
$h_{st}=2^{\theta_{st}}$. The element $2$ generates $\mathbb F_5^\times$
and has order three in $\mathbb F_7^\times$. Leave the inputs
unchanged, replacing the output condition by
$\overline z_{vt}=h_{vt}M$. Over $\mathbb Z_p$, lift the character
multiplicatively and act by the resulting edge units. At all other
primes both output lattices are full. This proves local equivalence.
At scalar ranks a concrete output basis is the vector
$(h_{vt}/h_{v_0t_0})_{vt}$ lifted with first entry one, together
with $p$ times every other coordinate vector. The tensor law on
the standard first input basis and $p$ times the second input basis
gives zero outside flags and $p$ times the corresponding output
coordinate on each flag. The character obstruction proves global
inequivalence. Its survival on forgetting labels follows for the
nonzero class versus the zero class, even if some automorphism
inverts a nonzero character.

\subsection{The pure-character stabilizer can depend on the tree}
\label{tree-stab}

Keep the flag annulus at $p=5$ and all scalar ranks. Use the same
inputs as in \eqref{flag-lattice}, but on the output impose only
\begin{equation}\label{p10-display-9-10}
 z_{v_0t}\equiv z_{v_2t}\pmod5,\qquad t=\{u_2,v_2,v_0\}.
\end{equation}
All other output coordinates are free. This is an integral model,
since every product is divisible by five. Each edge projection is
unchanged. The only nonsingleton vertex atom is $\{v_0,v_2\}$.
Indeed a first-colour projector preserves the congruence exactly
when it treats both vertices alike, and the two entries have the
same terminal vertex.

Identify a character with its value $\chi$ on the lower circle.
Choose a spanning tree among the zero-labelled edges above and the least anchor
$v_0$ for $t$. The normalized scalar labels at $v_0t$ and $v_2t$
are $1$ and $\chi$. By \eqref{flag-determinant}, every stabilizing
character is unit-valued. Here the adjoint radicals vanish.
Thus the pure-character stabilizer is
\begin{equation}\label{p10-display-9-11}
 W=\{\chi\in\widehat{\mathbb Z}^{\times}:\chi_5\equiv1\bmod5\}.
\end{equation}
Nevertheless every unit character stabilizes jointly with a vertex
correction. At five take $\chi_5^{-1}$ at $v_2$ and one elsewhere,
and at every other prime take all vertex matrices equal to one.
The two constrained entries now have the same multiplier modulo five.
Consequently
\begin{equation}\label{p10-display-9-12}
 \operatorname{pr}_{\mathcal D}\mathcal K
 =\widehat{\mathbb Z}^{\times},\qquad
 \mathcal D/(\mathcal D_0W)\simeq C_2,\qquad
 \mathcal H(L)=1 .
\end{equation}
The two constrained edges form a path, so another spanning tree can
contain both. In that tree both scalar labels are identically one.
Its pure-character stabilizer is the whole unit group and even the
auxiliary quotient is trivial. The full character projection has
not changed.

One can check the resulting observation directly. After normalizing
valuations, only the character residue and the ratio of the two
vertex residues contribute, each in
$C=\mathbb F_5^\times/\{\pm1\}$. Every other vertex class is trivial
by the independent integral units. A stabilizing pair satisfies
$\overline g_{v_0}=\overline\chi\,\overline g_{v_2}$, up to the
common scalar removed above. Thus its effective translation on
$C\oplus C$ is the diagonal $C$, and the marked genus has two
classes. Doubling the atom $\{v_0,v_2\}$ replaces the vertex ratio
by its square on determinants and multiplies the vertex translation
by two. Indeed the two reduced matrices must now satisfy the same
displayed equality as matrices, by testing all output columns.
The residual action translates only the character factor.
The full marked target genus still has two classes, while the image
of this doubling is a singleton.

\subsection{An obstruction to equivariant splitting on the annulus}
\label{flag-sync}

Even on the annulus the character projection can fail to have a
permutation-equivariant section. The obstruction already occurs at
$p=5$ and scalar ranks. We give both a short proof and a small
count of joint fibres. Identify $C$ with $\mathbb F_2$ by sending
the class of $2$ to one. Set
$U_V=\mathbb F_2^V/\langle{\bf1}\rangle$ and similarly define $U_D$.
Write a marked class as $(x,y,h)\in U_V\times U_D\times\mathbb F_2$.
For an automorphism $\gamma$ of the annulus, choose the potential
$u_\gamma$ on the flag vertices satisfying
\begin{equation}\label{p10-display-9-13}
 d u_\gamma=\gamma\theta-\theta\pmod2.
\end{equation}
It exists because the integral circle automorphisms act by signs
on homology. It is unique modulo constants. At ranks $a,c$ the
induced action is
\begin{equation}\label{p10-display-9-14}
 (x,y,h)\longmapsto
 (\gamma x+a h[u_\gamma|_V],\
  \gamma y+c h[u_\gamma|_D],\ h).
\end{equation}
Indeed the tree section chosen above represents the nonzero character
by $\theta$ reduced modulo two. A subsequent integral normalization
of signs has no effect in $C$.

\begin{proposition}\label{flag-affine}
The marked character projection at scalar ranks has no section
equivariant under all simplicial permutations, even as a map of sets.
The two formats with endpoint multipliers $(1,2)$ and $(2,1)$ and
middle multipliers one recover every marked class jointly. On
unmarked classes they have $89$ joint images from $226$ source classes.
\end{proposition}
\begin{proof}
The involution $\gamma$ interchanging $v_1,v_2$ and $u_0,u_2$ fixes
$v_0,u_1$. On the path $v_0,v_1,u_1$ the cochain has sum zero,
and on its transform $v_0,v_2,u_1$ it has sum $-1$.
Here and below the edges in such a path are subdivided at their
barycentres. Thus $u_\gamma$ takes different values at the two
fixed vertices. A fixed point over $h=1$ would require
$x-\gamma x=u_\gamma|_V$ modulo a constant. The left side is zero
at both fixed vertices. This proves the first assertion.

Marked recovery follows from \eqref{flag-law}. To see the unmarked
failure directly, use $h=0$, take $x$ the singleton of $v_0$, and
let $y$ be the singleton of a face. Whether this face contains
$v_0$ is invariant under a simultaneous relabelling. Neither
singleton can be changed into the complement of a singleton by a
permutation since the two cardinalities differ. Each observation
discards one endpoint, and automorphisms are transitive on the faces.
Thus incidence is lost in the two separate unmarked observations.

For the count, the graph of the annulus is the octahedral graph with
opposite pairs $\{v_i,u_{i+1}\}$. The two missing triangular faces
are the boundary circles. The automorphism group consists of all
$S_3$ permutations of the three opposite pairs preserving the circles,
together with their products with the antipodal interchange $\iota$.
Indeed these maps preserve all six other triangular faces, and any
automorphism must preserve the two boundary circles as a pair.
For each $h$ the following table gives the number $N_h$ of fixed
classes in either endpoint factor at scalar ranks. A transposition
of pairs is denoted by $\sigma$ and a three-cycle by $\rho$.
\begin{equation}\label{p10-display-9-15}
\begin{array}{c|rrrrrr}
 \gamma & 1&\sigma&\rho&\iota&\iota\sigma&\iota\rho\\ \hline
 \text{multiplicity} &1&3&2&1&3&2\\
 N_0&32&8&2&8&8&2\\
 N_1&32&0&2&0&8&0
\end{array}
\end{equation}
Here is a direct way to check the entries. On either endpoint set
let $q$ be the number of cycles. Each constant $b\in\mathbb F_2$
contributes $2^{q-1}$ fixed classes exactly when
$\sum_{z\in C'}h u_\gamma(z)=|C'|b$ for every permutation cycle
$C'$. This follows by solving successively on each cycle and dividing
by the common constant. To evaluate $u_\gamma$ one may take its
value at $v_0$ to be zero and sum $\gamma\theta-\theta$ along the
lower path $v_0,v_1,v_2$, the edges $v_i u_i$, and the incidence
of each face with its least vertex in the order $v_0,v_1,v_2,
u_0,u_1,u_2$. This gives the displayed table.
Burnside's formula applied to $N_h^2$ gives $124$ orbits at $h=0$
and $102$ at $h=1$. Applied to $N_h$ it gives $8$ and $5$ orbits
respectively in each endpoint factor. All pairs of these endpoint
orbits with common $h$ occur, and at each observation the unused
endpoint has rank two and zero class, which is fixed by the group.
The joint image therefore has $8^2+5^2=89$ elements.
\end{proof}
The finite distribution of the joint fibres can also be obtained by
enumerating the binary output-incidence words satisfying the six square
relations (modulo a constant) and taking the indicated permutation orbits.
It is
\begin{equation}\label{p10-display-9-16}
\begin{array}{c|rrrrrr}
\text{fibre size}&1&2&3&4&6&12\\
\text{number of fibres}&28&29&8&17&6&1.
\end{array}
\end{equation}
The two totals are \(89\) fibres and \(226\) source classes. This
calculation records the finite example; the proposition above establishes
the orbit mechanism independently.

\subsection{Realization of finite abelian groups}
\label{flag-realization}

\begin{theorem}\label{flag-universal}
Every finite abelian group $G$ occurs as the persistent holonomy
quotient of a connected rational scalar network with finite first
homology. The complex may be chosen with no unmarked vertex
permutations. In such a network one proper rectangular amplification
has image canonically identified by holonomy with that quotient,
with every vertex class killed. Every further legal amplification
is injective on that image.
\end{theorem}
\begin{proof}
Write $G\simeq\bigoplus_i\mathbb Z/n_i$, with $n_i\ge2$ in the
nontrivial case. Form $P$ from the complexes $P_{2n_i}$ by
identifying one chosen closed triangle in each with a single common
triangle, using disjoint remaining vertices. No additional simplex
identifications arise since the intersection contains exactly the
common triangle and its faces. At a shared vertex the links are
joined along the common link edge, so remain connected.
Mayer--Vietoris for each successive union along a contractible
triangle gives
\begin{equation}\label{p10-display-9-17}
 R=\bigoplus_i\mathbb Z/(2n_i).
\end{equation}
Let $M=2\operatorname{lcm}_i n_i$. There is an odd prime
$p\equiv1\pmod M$. Indeed $\Phi_M(M)>1$ for the $M$th cyclotomic
polynomial, since $M\ge4$ and each complex primitive root is at
distance at least $M-1$ from $M$. Any prime divisor $p$ is coprime
to $M$ because $\Phi_M(0)=1$. The polynomial $X^M-1$ is separable
modulo $p$, so the reductions of its distinct cyclotomic factors
have no common root. The residue of $M$ therefore has order exactly
$M$ modulo $p$, as claimed. For each factor of $R$ the group of
$2n_i$th roots in $\mathbb F_p^\times$ has order $2n_i$, whereas the
rational roots are precisely $\{\pm1\}$. It follows from
\eqref{flag-torsion} that $\mathcal H_p(R)\simeq G$.

We can remove every simplicial automorphism without changing the
homology or link conditions. For each original edge $e=\{v,z\}$
choose one orientation $(v,z)$ and a distinct nonnegative integer
$i_e$. At $e$ add disjoint branches with lengths in
\begin{equation}\label{p10-display-9-18}
 B_e=\{1,2\}\cup
 \{3+j:j\ge0,\ \lfloor i_e/2^j\rfloor\equiv1\pmod2\}.
\end{equation}
The length-$j$ branch uses fresh vertices $q_1,\ldots,q_j$ and triangles
\begin{equation}\label{p10-display-9-19}
 \{v,z,q_1\},\qquad \{v,q_l,q_{l+1}\}\quad(1\le l<j).
\end{equation}
Each step glues a triangle along an existing edge, with one new
vertex. It preserves the homotopy type and joins one link edge at
each old endpoint, while the new vertex has a connected link.
The degree of an edge is the number of incident triangles.
All new edges have degree at most two. The original edges each have
degree at least three since two branches were always added. Thus the
old edge set and its endpoint set are intrinsic. After removing the
old vertices the branches are path components. Their sets of old
neighbours recover the unordered attachment edges, and the numbers
of vertices in these components recover the sets $B_e$. These sets
distinguish all original edges, which must therefore be fixed
individually. Every original vertex is fixed as the intersection of
two original edges. Every branch is fixed setwise by its attachment
edge and length. The first vertex is the unique one adjacent
to $z$ in that branch, fixing the path pointwise. Thus the resulting
complex has trivial simplicial automorphism group. The three
coloured flags have no further block permutations by
Lemma~\ref{flag-rigidity}.

Now use the output congruence \eqref{flag-lattice} at scalar ranks.
Take endpoint multipliers equal to $p-1$ and middle multipliers one.
Equation~\eqref{flag-law} annihilates the two vertex factors and
leaves the entire holonomy quotient fixed. It follows that the
projection restricts to a bijection from the image onto the
holonomy quotient. Its survival under all further legal observations
also proves injectivity on that image. The trivial group is realized
by starting with a single closed triangle as $P$, adding the same
rigidifying branches and taking $p=5$. Its first homology is zero.
\end{proof}

\subsection{Residue partitions and torsion from simultaneous gluing}
\label{part-section}

We now let the congruences vary while retaining the same flag network.
Write $\Delta_0=V\sqcup E\sqcup D$ and denote the edge set by $\Delta_1$.
Partition the edges into blocks $\Pi$, each contained in one of the
three sites. Generate an equivalence relation on vertices by identifying
the initial vertices of edges in each block, and separately their
terminal vertices. Call its classes $\alpha$ and take rank $n_\alpha$
on each class. Use $O,\mathfrak p,k$ as in \eqref{flag-lattice}.
In each site take the full arrays over $O$ subject to equality of
residues inside each block. Multiply the second input lattice as a
whole by $\mathfrak p$. The product belongs to the output lattice
since every output residue vanishes. The legal multiplicities are
precisely the profiles constant on each $\alpha$. Indeed the first
corner of a threshold projection must preserve a nonzero common
residue supported on any chosen block, after dividing the second
input locally by a uniformizer. Conversely these profiles
repeat the congruences block by block.

Put $M=k^\times$. Identify $M^\Pi$ with the subgroup of assignments
constant within each block. The following map is independent of the
tree, since a change of tree multiplies its section by a vertex coboundary.
\begin{equation}\label{part-rho}
 \rho_\Pi:\operatorname{Hom}(R,M)\longrightarrow
 Q_\Pi(M)=M^{\Delta_1}/\bigl(dM^{\Delta_0}\cdot M^\Pi\bigr),
 \qquad \eta\longmapsto[\ell(\eta)] .
\end{equation}
Write $\mathcal H_\Pi$ for the permanent quotient of this lattice.

\begin{theorem}[Residue partitions]\label{part-main}
For every indicated rank and every central simple coefficient algebra
split at $\mathfrak p$, there is a natural exact sequence
\begin{equation}\label{part-sequence}
 1\longrightarrow
 \frac{\operatorname{im}\rho_\Pi}
 {\rho_\Pi(\operatorname{red}_{\mathfrak p}
             \operatorname{Hom}(R,O_K^\times))}
 \longrightarrow\mathcal H_\Pi
 \longrightarrow\operatorname{Hom}(R/R_{\rm tor},
                                    \operatorname{Cl}(K))
 \longrightarrow1 .
\end{equation}
Coarsening the partition gives a surjection on these permanent groups
from the coarser to the finer partition.

For $A=K=\mathbb Q$ and odd $p$, write the following groups additively.
Set
\begin{equation}\label{p10-display-9-20}
 H_0=\operatorname{Hom}(R,M)/\operatorname{Hom}(R,\{\pm1\}),\qquad
 Y=\bigoplus_\alpha (C^\alpha/\operatorname{diag} C),\quad
 C=M/\{\pm1\}.
\end{equation}
Define $J_\Pi\subset H_0\oplus Y$ as the image of all pairs
$(\eta,b)\in\operatorname{Hom}(R,M)\times M^{\Delta_0}$ satisfying
$\ell(\eta)\,db\in M^\Pi$. Let $D_n$ fix $H_0$ and multiply each
$\alpha$-coordinate by $n_\alpha$. In these tree coordinates
\begin{equation}\label{part-diagram}
 \operatorname{Gen}^{\#}(L_n)\simeq (H_0\oplus Y)/D_n J_\Pi,\qquad
 [x]_n\longmapsto[D_m x]_{mn}
\end{equation}
for every legal amplification $m$. Thus the joint kernel for a family
$\mathcal F$ is
\begin{equation}\label{p10-display-9-21}\bigl(\bigcap_{m\in\mathcal F}D_m^{-1}(D_{mn}J_\Pi)\bigr)/D_nJ_\Pi.\end{equation}
Every nonempty fibre is its translate.
\end{theorem}
\begin{proof}
All edge projections are the full lattice or a fixed ideal multiple.
The determinant computation \eqref{flag-determinant} forces every
stabilizing character to be unit-valued. At $\mathfrak p$ the same
Smith argument as before allows a simultaneous central normalization
to integral units. Write $A_s$ for the reductions of the resulting
vertex matrices. On each block the operators
$X\mapsto\ell(\bar\chi)_{st} A_s X A_t^{-1}$ must coincide.
Comparison of two incidences in the block forces their two initial
matrices to be proportional, and likewise their terminal matrices,
by the rectangular matrix-unit test in \eqref{flag-W}. Proportionality
is transitive, including at a vertex used on both sides in different
sites. Hence $A_s=b_s A_\alpha$ with $b_s\in M$ for $s\in\alpha$.
The remaining condition is exactly $\ell(\bar\chi)\,db\in M^\Pi$.

Conversely if this condition holds, lift the $b_s$ as central units
at $\mathfrak p$ and use identity vertex matrices elsewhere.
These matrices together with the given unit character preserve all
three lattices, including the scaled second input. Thus the character
projection of the full stabilizer is precisely
\begin{equation}\label{p10-display-9-22}
 \{\chi\in\operatorname{Hom}(R,\widehat O_K^\times):
                       \rho_\Pi(\bar\chi)=1\}.
\end{equation}
Taking valuations and then ideal classes gives the last arrow
of \eqref{part-sequence}. It is onto because $R/R_{\rm tor}$ is free,
so the values on a basis may be lifted to ideles. For a character
with principal ideal values, lift the principal ideals on the same
basis to elements of $K^\times$ and divide them out. What remains
is a unit character, unique modulo global unit characters.
Every residue character lifts multiplicatively at $\mathfrak p$,
giving exactly the kernel in \eqref{part-sequence}.
The block constants for a coarser partition form a smaller group,
which proves the surjection.

Over $\mathbb Q$ first normalize vertex lattices by rational bases
and character valuations by rational characters. In comparing two
such integral representatives the stabilizer has unit character,
and its vertex matrices are integral units up to a common scalar
idele by the Smith argument at every prime. Remove this common idele
using a rational scalar and a common unit. The remaining rational
comparison has integral unimodular vertex matrices and sign
characters. Quotient on the right first by vertex units with a
common reduction on each $\alpha$, and by unit characters with
trivial residue. The determinant computation of
\eqref{flag-vertex} now gives $H_0\oplus Y$. The residual action
computed above is precisely translation by $D_nJ_\Pi$, since
$\det(b_s A_\alpha)=b_s^{n_\alpha}\det A_\alpha$.
Every listed translation occurs by lifting the scalars, and all the
other factors have already been removed. Repetition on determinants
and the unchanged character give \eqref{part-diagram}. Taking inverse
images of the zero class proves the joint kernel formula.
\end{proof}

Use additive notation to form the integer matrix
\begin{equation}\label{p10-display-9-23}
 B_\Pi:\mathbb Z^{\Delta_0}\oplus\mathbb Z^\Pi
             \longrightarrow\mathbb Z^{\Delta_1},\qquad
 (u,c)\longmapsto (u_s-u_t+c_{[st]})_{st}.
\end{equation}
Here $[st]$ denotes the block containing $st$. Right exactness of
tensor product gives $Q_\Pi(M)=(\operatorname{coker}B_\Pi)
\otimes_{\mathbb Z}M$. Signed three-entry presentation matrices have
combinatorial precedents. For instance, on one bipartite site,
changing the signs of the terminal columns makes the rows incidence
triples of initial vertex, terminal vertex and block. For a proper
edge colouring these give partial Latin square relations, as in
\cite{CavenaghWanless}. With generators written as rows and relations
as columns, their relation-matrix convention is the transpose of
this one, up to those sign changes. Our obstruction uses the image of actual
simplicial characters in this cokernel, modulo global unit characters.
The additional simultaneous solutions defining $J_\Pi$ determine
the transformations in \eqref{part-diagram}.

\begin{theorem}\label{part-free}
Every finite abelian group occurs as $\mathcal H_\Pi$ over $\mathbb Q$
with $R$ free, with no support permutations, and with each block
a matching. One can require $\ker B_\Pi^{\top}=0$ over
$\mathbb Z$. Thus no nonzero integral cycle annihilating all the block
constants is needed for the permanent obstruction.
\end{theorem}
\begin{proof}
For $n\ge2$ take a triangulated annulus with $N=2n$ sectors, both
rows indexed modulo $N$, and the two faces of \eqref{flag-strip}
in each sector with these new indices. Its lower circle generates
first homology, and its links are the same paths as in the annulus
above. Put
\begin{equation}\label{p10-display-9-24}
 t_i=\{u_i,v_i,v_{i+1}\},\quad
 a_i=(v_i,t_i),\quad b_i=(v_{i+1},t_i).
\end{equation}
Group the $a_i$ for $0\le i<n$ into one block and those for
$n\le i<2n$ into another. Do the same separately for the $b_i$.
All other edges, including both inputs, are singletons. Each block
is a matching.

Over $\mathbb Z$, columns for singletons remove those rows completely.
The remaining edges form a cycle $v_i,t_i,v_{i+1}$ in succession,
homotopic to the lower circle. Its traversal has signs positive on
$a_i$ and negative on $b_i$.
Modulo vertex coboundaries an assignment is determined exactly by
its signed sum on this cycle, by tree normalization. The four block
constants contribute $n,n,-n,-n$ on their respective generators.
Consequently $\operatorname{coker}B_\Pi=\mathbb Z/n$ and
$\ker B_\Pi^{\top}=0$. Over $M$ the signed product can be
arbitrary for a simplicial character because this cycle generates
$R$. Hence $\rho_\Pi$ is onto $M/M^n$.
In particular, already for the three-sector annulus, grouping all
three $a_i$ together and all three $b_i$ together gives
$\operatorname{coker}B_\Pi=\mathbb Z/3$ by the two contributions
$3,-3$. At $p=7$ the cubes are exactly the signs, so
$\mathcal H_\Pi=C_3$.

For a prescribed direct sum of cyclic groups of orders $n_i\ge2$,
use one such annulus per summand and identify their closed triangles
$\{u_0,u_1,v_1\}$, with all other vertices disjoint. The link and
Mayer--Vietoris arguments of Theorem~\ref{flag-universal} apply,
now giving free first homology with the lower circles as a basis.
The displayed output cycles meet only at $v_1$. After singleton
elimination their graph is a wedge of circles, and the same signed
sums identify the integral cokernel with
$\bigoplus_i\mathbb Z/n_i$. All periods are simultaneously realized.
The rigidifying branches of Theorem~\ref{flag-universal} preserve
this computation when every additional incidence is a singleton.
Choose $p\equiv1\bmod 2\operatorname{lcm}_i n_i$ as in that theorem.
Each $M/M^{n_i}$ has order $n_i$ and the signs are $n_i$th powers.
Equation~\eqref{part-sequence} now gives precisely the prescribed
group. For the trivial group take a rigidified triangle and singleton
blocks throughout. In all cases the absence of permutations persists
at every rank. Repeating all vertices $p-1$ times in
\eqref{part-diagram} also identifies the image with this permanent
quotient.
\end{proof}

\subsection{Equal vertex orders and different marked recovery}
\label{pair-section}

A swap of two output entries can change joint recovery even with
all vertex orders, the character projection, and the lattice indices
held fixed. In this example both observations retain the markings.

\begin{proposition}\label{pair-comparison}
On the three-sector flag annulus at $p=7$ there are two residue
partitions with the same block sizes, edge projections, intersections
with individual edges, vertex adjoint orders, legal profiles, and
permanent character quotient. The two observations with endpoint
multipliers $(1,3)$ and $(3,1)$ and middle multipliers one recover all
marked classes for one partition. For the other partition each
nonempty joint fibre has three elements.
\end{proposition}
\begin{proof}
Use scalar ranks and leave both inputs in singleton blocks, scaling
the second by seven as above. Let $g=\{u_0,u_1,v_1\}$ and
$t=\{u_0,v_0,v_1\}$. Split the eighteen output incidences into
$S$ and its complement, where
\begin{equation}\label{p10-display-9-25}
 S=\{(w,f):w=v_0\ \text{or}\ f=g\}.
\end{equation}
For the other split use
$S'=(S\setminus\{(v_0,t)\})\cup\{(v_1,t)\}$.
In both splits the blocks have sizes six and twelve, so the output
index is $7^{16}$. Each output projection is $\mathbb Z$, and each
intersection with an individual output coordinate is $7\mathbb Z$.
Every endpoint lies in at least one block. Both blocks contain an
edge starting at $v_1$, and both contain an edge ending at $t$.
Hence the vertex equivalence classes on $V,D$ are the whole colours.
In either endpoint order integrality of each coordinate follows from
the individual projections. Preserving the residue equalities then
requires and suffices that all coordinates of that colour be congruent
modulo seven. The middle order is $\mathbb Z^E$.

Let $M=\mathbb F_7^\times$ and identify
$C=M/\{\pm1\}\simeq\mathbb F_3$ additively. Put
$U_V=C^V/\operatorname{diag}C$ and $U_D=C^D/\operatorname{diag}C$.
In the stabilizer test
of Theorem~\ref{part-main} the allowed output assignment takes the
form $a z^{\mathbf1_S}$, or $a z^{\mathbf1_{S'}}$, with $a,z\in M$.
On the bipartite graph $B$, $\mathbf1_S$ is the integral coboundary
of the potential equal to $1$ at $v_0$, $-1$ at $g$ and zero elsewhere.
Indeed $v_0\notin g$. Thus the assignment for $S$ is a coboundary.
It forces $\eta=1$ since $H_1(B)\to R$ is onto. Conversely all $a,z$
occur, and connectedness of $B$ determines the endpoint potentials
up to a common scalar. With $e_{v_0},e_g$ the singleton classes,
\begin{equation}\label{p10-display-9-26}
 J_{\Pi(S)}=\{(0,z' e_{v_0},-z'e_g):z'\in\mathbb F_3\}
 \subset H_0\oplus U_V\oplus U_D .
\end{equation}
For $S'$ take the square $v_1,g,u_0,t,v_1$. It bounds in $\Delta$
by coning with the edge $\{v_1,u_0\}$. Its signed sum on
$\mathbf1_{S'}$ is $1-1+0-1=-1$. Hence a cocycle assignment requires
$z=1$. Again $\eta=1$, and now the endpoint potentials are constant
on each colour. Thus $J_{\Pi(S')}=0$.
In both cases the full character projection consists of the unit
characters trivial modulo seven. The pure-character stabilizer is
the same group, in every tree.

Here $H_0=\mathbb F_3$ and $U_V,U_D$ each have dimension five.
For $S'$ the two observations jointly retain these three coordinates
by \eqref{part-diagram}. For $S$ they retain only
\begin{equation}\label{p10-display-9-27}
 (h,\ x\bmod\langle e_{v_0}\rangle,\
       y\bmod\langle e_g\rangle).
\end{equation}
The joint kernel is the sum of the two singleton lines modulo the
one line $J_{\Pi(S)}$, hence has order three. The marked source sizes
are $3^{11}$ for $S'$ and $3^{10}$ for $S$, with joint image sizes
$3^{11}$ and $3^9$ respectively. This compares two different reference
lattices. It shows why the simultaneous translations in the vertex
coordinates are needed even when the complete character projection
has already been computed.
\end{proof}

%% file: 10-section.tex
\section{The one-triangle specialization}
\label{sec:baseline-specializations}

We identify the specialization of our constructions to a single triangle
with the arithmetic configuration of \cite{LiuLiuP9}. Its principal theorems
cover the common stabilizer and three normalized rectangular observations;
its scalar unit sequence and projective Hom model are also recovered below.
We include the specialized derivations to make the relation transparent,
not as new claims about the one-triangle problem.

\subsection{The noncommutative one-triangle diagram}

For one triangle and a simple coefficient algebra the reduced support
has three vertices. A separable coefficient product gives one such
triangle for each simple factor, with the same three colours.
Every link is connected, the three rational adjoints have zero radical, and
$H_1=0$. Thus $H$ and $\mathcal H(T)$ are trivial. The three actual
integral adjoints are
\begin{equation}\label{p10-display-10-1}
\begin{split}
 E_1&=\{a:aL_{12}\subseteq L_{12},\ aL_{13}\subseteq L_{13}\},\\
 E_2&=\{a:L_{12}a\subseteq L_{12},\ aL_{23}\subseteq L_{23}\},\\
 E_3&=\{a:L_{23}a\subseteq L_{23},\ L_{13}a\subseteq L_{13}\}.
\end{split}
\end{equation}
If the coefficient algebra is simple, there is one integral block per
colour. Every positive rectangular profile is legal. For a separable
coefficient product, the ordinary rectangular operation uses one
multiplicity per colour and repeats all coefficient factors together;
it is always legal even when the order glues those factors.

Put $S_i=E_i\otimes\mathbb Q$ and
\begin{equation}\label{p10-display-10-2}
 X_i=S_i^\times\backslash(S_i\otimes\mathbb A_f)^\times/
                   \widehat E_i^\times,\qquad
 B_i=\frac{(Z(S_i)\otimes\mathbb A_f)^\times}
 {\operatorname{nrd}(S_i^\times)\operatorname{nrd}(\widehat E_i^\times)}.
\end{equation}
If several integral blocks are repeated together, take their product
in these formulae. The observation at $(m_1,m_2,m_3)$ retains $X_i$
for $m_i=1$ and replaces it by $B_i$ with map $m_i\nu_i$ otherwise.
The common stabilizer acts with norm translations $m_i\delta_i$.
This identifies the source, every target, every arrow on coarse
classes, and every joint fibre with the one-triangle configuration of \cite{LiuLiuP9}.
The semilinear arithmetic extension is the same actual extension
because the stabilizer and its rational comparison arrows are the
same, not merely isomorphic finite permutation images.

One may also recover the reduction to three normalized observations
directly. Choose $e\ge2$ congruent to $1$ modulo the exponents of all
$B_i$. Let $q_i$ replace only the $i$th coordinate $X_i$ by $B_i$
using $\nu_i$. This is the observation with multiplicity $e$ at $i$
and $1$ elsewhere. Every proper rectangular observation has some
$m_i>1$ and factors through $q_i$: multiply its $i$th norm by $m_i$
and apply the indicated transformations at the other coordinates.
Conversely each $q_i$ is a proper observation. Hence equality under
all proper observations is exactly equality under these three.
Their joint obstruction remains an orbit relation; it need not be
the kernel of a homomorphism of groups.

\subsection{Commutative multiplication and determinant data}

For a commutative separable coefficient algebra every rank-one norm
map is bijective. In the one-triangle case write
$B=\prod_i B_i$ and let $N\subseteq B$ be the common translation
image. The whole diagram is
\begin{equation}\label{eq:special-determinant}
 B/N\longrightarrow B/P_mN,
 \qquad b+N\longmapsto P_mb+P_mN,
 \qquad P_m(b_i)=(m_ib_i).
\end{equation}
Thus the embedded subgroup and its three coordinate factors, rather
than the abstract quotient $B/N$ alone, are the determinant
configuration for scalar composition. If $T_m=\prod_i B_i[m_i]$, the joint kernel for
a finite observation family is exactly
\begin{equation}\label{p10-display-10-3}
           \frac{\bigcap_m(N+T_m)}{N}.
\end{equation}
Indeed $P_mb\in P_mN$ is equivalent to $b\in N+\ker P_m$.
Every nonempty fibre is a coset of the displayed group, and complete
recovery is equivalent to its vanishing. This also explains why
independent coordinate gcd tests can miss the common-twist condition.

At scalar ranks put $k=A^\times$, $D=(A\otimes\mathbb A_f)^\times$,
$R_{ij}=(L_{ij}:L_{ij})$ and $U_{ij}=\widehat R_{ij}^{\times}$.
Let
\begin{equation}\label{p10-display-10-4}
 D_0=\{(a,b,c)\in D^3:ab=c\},\quad
 k_0=D_0\cap k^3,\quad
 U_0=D_0\cap\prod_{ij}U_{ij}.
\end{equation}
The vertex ratio map $(g_1,g_2,g_3)\mapsto
(g_1/g_2,g_2/g_3,g_1/g_3)$ is onto $D_0$ with common scalar kernel.
Its rational and stabilizer images are $k_0$ and $U_0$ respectively.
Consequently the compatible multiplication class group is
$D_0/(k_0U_0)$, including for noninvertible lattices.

To exhibit the linked unit obstruction put
$U_*=U_{12}U_{23}U_{13}$ and
\begin{equation}\label{p10-display-10-5}
 \mathcal B=\ker\left(
 \prod_{ij}D/(kU_{ij})\longrightarrow D/(kU_*),\quad
 (a,b,c)\longmapsto ab/c\right).
\end{equation}
There is an exact sequence
\begin{equation}\label{p10-display-10-6}
 1\longrightarrow
 \frac{k\cap U_*}{R_{12}^{\times}R_{23}^{\times}R_{13}^{\times}}
 \longrightarrow D_0/(k_0U_0)
 \longrightarrow\mathcal B\longrightarrow1.
\end{equation}
For surjectivity, the defining defect in $kU_*$ can be removed by
three local units and one rational scalar. For the kernel, choose
rational representatives of the three individual classes; their
multiplicative defect lies in $k\cap U_*$, and changing the choices
modifies it by exactly the three rational lattice unit groups.
These two constructions are inverse. This recovers the class and
linked-unit mechanism of \cite[Section~6.9, Proposition~6.3]{LiuLiuP9} without an invertibility hypothesis.

\subsection{Projective composition and the common-twist diagram}

Let $A$ be a number field with maximal order $O$, and consider Hom
lattices between projective vertex modules of ranks $n_i$.
Locally all are free. A triple preserving the three Hom lattices
differs from three integral vertex matrices by one common central
scalar, as follows by testing matrix entries and their inverses.
The common scalar ideal class has determinant contribution $n_i z$
at vertex $i$. For $C=\operatorname{Cl}(O)$ the diagram is therefore
\begin{equation}\label{p10-display-10-7}
 C^3/t_n(C)\longrightarrow C^3/t_{n\odot m}(C),
 \qquad [x_i]\longmapsto[m_ix_i],\qquad
 t_n(z)=(n_iz)_i.
\end{equation}
This recovers the projective Hom diagram in \cite[Section~6.10]{LiuLiuP9}, with the
same specified coordinates, not only an abstract identification of class sets.

For example let $g_i=\gcd_m m_i$, $h_i=n_ig_i$, and
$\lambda_{ij}=\gcd_m\operatorname{lcm}(n_im_i,n_jm_j)$.
The residual common-twist quotient after removing coordinate-minimum
torsion is
\begin{equation}\label{p10-display-10-8}
 \frac{\{(z_i)\in C^3:z_i-z_j\in C[\lambda_{ij}]
                                      \text{ for all }i,j\}}
 {\operatorname{diag}C+\bigoplus_i C[h_i]}.
\end{equation}
On a primary component the relevant torsion subgroups form a chain.
The cosets $z_i+C[n_im_i]$ have a common point exactly when their
pairwise intersections are nonempty, which proves the numerator.
Changing a decomposition changes $z_i$ by $C[h_i]$, and a common
original twist changes all three coordinates diagonally, proving the
denominator. The degree-zero graph filtration and its interval decomposition, as well
as the support numbers for a prescribed observation family, are attached
to this same common-twist diagram.
Their numerical formulas are not asserted for arbitrary networks:
the latter may have nonabelian norm fibres, coupled integral blocks
and a permanently retained character quotient.

\subsection{Why a single abelian group is insufficient in general}

The arithmetic genus in the general theorem is an orbit set of
norm covers with one common stabilizer action. Rank-one definite
quaternion orders can have nontrivial norm fibres, including unequal
fibres; replacing these sets by their norm groups loses information
\cite{SmertnigVoight}. The present configuration retains them exactly
as in the one-triangle problem.

The split annulus gives a self-contained obstruction even without
noncommutative coefficients. Proposition~\ref{flag-affine} gives an
unmarked joint observation with $226$ source classes and $89$ image
classes. If every nonempty fibre had the same cardinality, $89$ would
divide $226$, which it does not. Consequently no choices of finite
group structures on its source and targets can turn this observation
into a group homomorphism, and no torsor description by one fixed
kernel can have these fibres. The complete invariant must retain
the comparison orbits. The flag models also obstruct use of only
vertex data: their character coordinate is independent of all vertex
classes and is retained by every legal amplification.

This is not an impossibility claim about encoding finite sets into
groups with extra structure. It identifies exactly which proposed
simplifications of the complete descent diagram fail. Where all
effective norm fibres are single orbits and the remaining action is
translation, the abelian model is valid; coherent arithmetic arrows
still require their actual automorphism extensions.

%% file: 11-section.tex
\section*{Acknowledgements}
The authors gratefully acknowledge the assistance of OpenAI ChatGPT Pro
and Codex in mathematical exploration, proof review and manuscript preparation.